%% file: ends.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs,mathrsfs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Liouville signs in factorizations of quadratic values},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\K}{\mathbb K}
\newcommand{\T}{\mathbb T}
\newcommand{\OO}{\mathcal O}
\newcommand{\Nm}{\mathrm N}
\newcommand{\ii}{\mathrm i}
\newcommand{\ra}{\mathfrak a}
\newcommand{\rb}{\mathfrak b}
\newcommand{\rd}{\mathfrak d}
\newcommand{\rp}{\mathfrak p}
\newcommand{\rv}{\mathfrak v}
\newcommand{\ry}{\mathfrak y}
\newcommand{\rr}{\mathfrak r}
\newcommand{\ind}{\mathbf 1}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ph}{\varphi}
\newcommand{\eul}{\gamma_{\mathrm E}}
\newcommand{\e}{\mathrm e}
\newcommand{\HH}{\mathcal H}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}

\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}

\newcommand{\ang}{\operatorname{ang}}
\newcommand{\rate}{I_0}
\newcommand{\ent}{h}
\newcommand{\Rfour}{R}
\newcommand{\etaop}{\eta_0}
\newcommand{\low}{B_{\mathrm{lo}}}

\newcommand{\mix}[1]{c_X(#1)}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ExpX}{\E_X}

\newcommand{\hs}{\widehat}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\parts}{\mathscr P}
\newcommand{\bD}{\mathbf D}
\newcommand{\bR}{\mathbf R}
\newcommand{\bT}{\mathbf T}

\newcommand{\suppsum}{\mathscr K}
\newcommand{\wwt}{\mathcal W_X}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cF}{\mathcal F}

\newcommand{\dist}{\operatorname{dist}}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Liouville signs in factorizations of quadratic values\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $\lambda$ be the Liouville function. We prove that
$\lambda(n^2+1)$ takes each sign with limiting frequency
$1/2$ on the following set of integers $n\ge3$. Write
$L_n=\log n$ and $\eta=10^{-5}$. Require $n^2+1$
to have a divisor in
$(n,n\exp(L_n^{-0.005})]$ and at least
$1.45(1-\eta)\log L_n$ distinct prime factors above
$\exp(L_n^\eta)$. We give an asymptotic formula for
the size of this set. On it, the log of the minimum
positive value of $\log(d/n)$, for $d\mid n^2+1$,
is asymptotically normal after centring and scaling.
We also obtain a Poisson--Dirichlet law for the prime
factor sizes, conditioned on an equal partition.

We work with fixed integral quadratics of positive
leading coefficient and nonsquare discriminant.
We first count factorizations with multiplicity.
In one such count, with $L=\log X$ and $U=L^{0.53}$,
take $X<n\le2X$, $dr=P(n)$,
$Xe^{-2U}<d\le Xe^{-U}$ and $r$ free of primes
up to $e^U$. The signs of $d,r$ are asymptotically
independent fair signs in total variation with the
prime factorizations of both integers up to
$\exp(L^{0.66})$ and of their product up to $X^{o(1)}$.
We determine when two separate tests of large prime
factors can be added. If $n$ itself is known, a
different prediction problem has a Gaussian transition.

An angular estimate allows the prime sum to depend
on its cofactor. To count each argument once, we
compare the masses at neighbouring prime counts.
We then control the reciprocal multiplicity by counting
also the assignments of primes that miss the divisor
interval.
\end{abstract}

\subsect{Two ways of sampling}
If $P(n)=dr$ with $d$ near $n$, a single argument $n$
may give many triples. For a uniform triple, an argument
with ten choices is ten times as likely as an argument
with one. The sign of $\lambda(P(n))$ is constant over
all those choices. There is no reason a priori that
the two ways of sampling should give the same answer
even to the question of which sign occurs more often.

Our examples have a second source of bias. Among
uniform arguments $n$ near $X$, the usual number of
distinct prime factors of $n^2+1$ above
$\exp(L^{\eta})$ is about $(1-\eta)\log L$.
Among triples in the experiment of the abstract
with exponent $\eta$ it is about twice as large.
We change the centre of this count before removing
the multiplicity. Both selections of arguments in
the abstract have density zero. The ordinary mean
of $\lambda(n^2+1)$ remains outside the conclusions
of this paper.

\subsect{What the count tells us about the sign}
To see a distinction within the first example, work
on $X<n\le2X$ and use $L=\log X$ throughout the
two conditions. Suppose we know the prime factors of
$n^2+1$ up to $\exp(L^\eta)$, with multiplicity.
If the number of distinct larger primes is given
exactly at the least permitted value, the sign
is determined with probability tending to one.
If we know only the stated lower bound, the best
probability of predicting the sign tends to $29/49$.
It stays the same even if we also see every prime
factor up to $\exp(L^{0.99})$. In this case the
uncertainty comes from the parity of the excess
above the lower bound. We will determine its law
jointly with the visible prime factors.

\clearpage
\tableofcontents
\par\bigskip
\noindent\textbf{Guide to the main statements.}
Section~\ref{sec:signs} specifies the experiment on
factorizations and the small prime factors that can
be retained. Section~\ref{sec:reading} contrasts
two separate observations with one joint observation.
Section~\ref{sec:distinct} counts each argument once.
See Corollary~\ref{cor:predict} for prediction from
small factors, Theorem~\ref{th:distance} for the nearest divisor
and Corollary~\ref{cor:fixedset} for a fixed set.
For prediction given the entire value of $n$, see
Theorem~\ref{th:known} and Corollary~\ref{cor:erase}.
Section~\ref{sec:previous} describes the proof
on the example of two values of $n^2+1$.
\clearpage
\input{signs}
\par\Needspace{6.5\baselineskip}
\input{reading}
\par\Needspace{6.5\baselineskip}
\input{distinct}
\par\Needspace{6.5\baselineskip}
\input{previous}
\par\Needspace{6.5\baselineskip}
\input{matrices}
\par\Needspace{6.5\baselineskip}
\input{records}
\par\Needspace{6.5\baselineskip}
\input{unsigned}
\par\Needspace{6.5\baselineskip}
\input{hidden}
\par\Needspace{6.5\baselineskip}
\input{centres}
\par\Needspace{6.5\baselineskip}
\input{density}
\par\Needspace{6.5\baselineskip}
\input{duality}
\par\Needspace{6.5\baselineskip}
\input{sectors}
\par\Needspace{6.5\baselineskip}
\input{progressions}
\par\Needspace{6.5\baselineskip}
\input{residue}
\par\Needspace{6.5\baselineskip}
\input{common}
\par\Needspace{6.5\baselineskip}
\input{module}
\par\Needspace{6.5\baselineskip}
\input{spread}
\par\Needspace{6.5\baselineskip}
\input{application}
\par\Needspace{6.5\baselineskip}
\input{precision}
\par\Needspace{6.5\baselineskip}
\input{tilt}
\par\Needspace{6.5\baselineskip}
\input{counted}
\par\Needspace{6.5\baselineskip}
\input{incidences}
\par\Needspace{6.5\baselineskip}
\input{halves}
\par\Needspace{6.5\baselineskip}
\input{positions}
\par\Needspace{6.5\baselineskip}
\input{multiplicity}
\par\Needspace{6.5\baselineskip}
\input{windows}
\par\Needspace{6.5\baselineskip}
\input{resolution}
\par\Needspace{6.5\baselineskip}
\input{nearest}
\par\Needspace{6.5\baselineskip}
\input{marks}
\input{references}

\end{document}

%% file: signs.tex
\section{Two signs on the same integer}\label{sec:signs}

If $n^2+1=dr$, moving a prime from $d$ to $r$ changes both
Liouville signs. One could try to balance the four possible
pairs of signs by making many such moves. For example, among
the four choices
\[
  21^2+1=442=1\cdot442=2\cdot221=13\cdot34=26\cdot17
\]
each divisor on the left has sign opposite to that of
its partner. The moves can balance the two signs of
the left divisor perfectly. They give no example with
equal signs, since $\lambda(442)=-1$.

Here $\lambda(m)=(-1)^{\Omega(m)}$ and $\Omega$ counts
prime factors with multiplicity. For a fixed $n$, the
product of the two signs is fixed. How much of the
factorization can we prescribe and still get all four pairs
of signs in equal proportions, on varying $n$? We consider
divisors close to the square root on a logarithmic scale,
with no small prime in one of them. The estimates below
allow the observer to know every small prime of both
divisors, even across a range with a growing number of
prime factors on average.

Fix throughout
\[
 P(n)=An^2+Bn+C\in\Z[n],\qquad A>0,\quad
      \Delta=B^2-4AC\ \text{not a square}.
\]
Take natural logarithms and write
\[
 L=\log X,\qquad \ell=\log L,\qquad U=L^\eta,\qquad
                  T=L/\ell^4 .
\]
Use fixed intervals $J\subset[1,2]$, $I\subset\R$ of
positive finite lengths and fixed $\delta>0$.
For $X$ large we give equal probability to the triples
of positive integers in
\begin{equation}\label{eq:triples}
 \cA_X=\{(n,d,r): n\in XJ,\ dr=P(n),\
      u_d\in I,\ P^-(r)>y\},\qquad
         u_d=\frac{\log(X/d)}U,\quad y=e^{\delta U}.
\end{equation}
We use $P^-(1)=\infty$ for the least prime factor.
There is no selection rule between different factorizations
at the same $n$. Write $\ExpX$ for expectation on these triples.

For $m\ge1$ put
\[
   m_{\le v}=\prod_{p\le v}p^{v_p(m)},\qquad
            m_{>v}=m/m_{\le v}.
\]
A list is encoded by the product with all exponents retained.
Take $z\ge y$ such that
\begin{equation}\label{eq:separate}
 \frac{(\log4)\log(L/\log z)-\log(L/U)}{\sqrt\ell}
                                     \longrightarrow+\infty .
\end{equation}
For $z=\exp(L^\alpha)$ the upper condition on $\alpha$ is
$\alpha<1-(1-\eta)/\log4$. For example, with $\eta=0.53$
one may take $\alpha=0.66$. The observation
\begin{equation}\label{eq:small}
              S_X=(P(n)_{\le Z},r_{\le z}),\qquad
                     Z\ge z,\quad\log Z=o(L)
\end{equation}
gives both lists separately up to $z$, by division.
Between $z$ and $Z$ it gives the primes with their total
multiplicities.

\subsect{The local probabilities}
Write $\rho(m)=\#\{t\bmod m:P(t)\equiv0\bmod m\}$.
In the model take $D_0,R_0$ supported on primes up to $Z$.
Use independent draws between primes. For $p\le y$ set
$v_p(R_0)=0$ and use
\begin{equation}\label{eq:qpi}
     \Prob(v_p(D_0)=j)=q_{p,j}=a_{p,j}-a_{p,j+1},\qquad
           a_{p,j}=\rho(p^j)/p^j,\quad j\ge0 .
\end{equation}
Thus $a_{p,0}=1$, and this is the valuation
of $P$ at a uniform $p$-adic argument. For $y<p\le Z$
give the two exponents independent Poisson distributions
of mean $\rho(p)/p$. Write
\[
        S_0=(D_0R_0,(R_0)_{\le z}).
\]
Put $\Rfour=\log4$ and $\ent(t)=-t\log t-(1-t)\log(1-t)$.
Let $\etaop$ be the unique root in $(0,1)$ of
\begin{equation}\label{eq:eta}
        (2-\etaop)\ent\left(\frac{1-\etaop/\Rfour}{2-\etaop}\right)=1,
          \qquad 0.53015<\etaop<0.53016 .
\end{equation}
We derive this range in Section~\ref{sec:application}.

\begin{thm}\label{th:small}
Let $0<\eta<\etaop$. Then, with $\eul$ Euler's constant,
\begin{equation}\label{eq:mass}
       |\cA_X|\sim X e^{-\eul}|I|\,|J|/\delta .
\end{equation}
For two independent uniform signs $\sigma,\tau$, also
independent of $S_0$, the laws of
\begin{equation}\label{eq:tv}
              (S_X,\lambda(d),\lambda(r))
            \quad\text{and}\quad (S_0,\sigma,\tau)
\end{equation}
are at distance $o(1)$ in total variation.
\end{thm}

We use the sum of absolute differences for the norm of
a signed measure on a discrete space. In particular, with
$s$ running over pairs of integers, for any $a,b\in\{-1,1\}$
the theorem gives
\[
   \sum_s\left|\Prob_X(S_X=s,\lambda(d)=a,\lambda(r)=b)
                   -\tfrac14\Prob_X(S_X=s)\right|=o(1).
\]
Here $\Prob_X$ is the probability on \eqref{eq:triples}.
The observer may choose a new rule on the entire discrete
space at each $X$. The best success probability for predicting
the pair is $1/4+o(1)$, and for predicting $\lambda(P(n))$
it is $1/2+o(1)$. These are averages over the observations.

\begin{prop}\label{prop:one}
For every $0<\eta<1$, \eqref{eq:mass} holds and the law of
$(d_{\le Z},r_{\le Z})$ is within $o(1)$ in total variation
of the law of $(D_0,R_0)$. This unsigned assertion needs
only $Z\ge y$ and $\log Z=o(L)$. Under \eqref{eq:separate},
for either $b=d$ or $b=r$,
\begin{equation}\label{eq:own}
          \sup_{|G|\le1}\abs{\ExpX G(n,r_{\le z},r_{>\exp(T)})\lambda(b)}=o(1).
\end{equation}
\end{prop}

Since $n$ gives $P(n)_{\le Z}$, this proves two of the
three sign estimates needed in Theorem~\ref{th:small}.
In Section~\ref{sec:hidden} we show what happens
in \eqref{eq:own} when \eqref{eq:separate} fails.
The third estimate needed is
\begin{equation}\label{eq:product}
                 \sup_{|G|\le1}
                  \abs{\ExpX G(S_X)\lambda(P(n))}=o(1).
\end{equation}
The argument with a prime moved from one factor to the other
starts the proof of \eqref{eq:product} by changing the range
of $r$. We then compare two values $P(n),P(n+kr)$ on the
same progression.

\subsect{Square factors and distinct arguments}
Theorem~\ref{th:small} also allows the M\"obius values
$\mu(d),\mu(r),\mu(P(n))$ to be appended in \eqref{eq:tv}.
In the model append $\sigma Q_0,\tau,\sigma\tau Q_0$,
where $Q_0$ indicates that $(D_0)_{\le y}$ is squarefree.
In fact the triples with a repeated prime above $y$
have probability $o(1)$, as shown in Section~\ref{sec:unsigned}.

The number of distinct $n$ in $\cA_X$ is $o(X)$. To see
why, count distinct primes of $P(n)$ with
$y<p\le\exp(T)$. In the model of Proposition~\ref{prop:one}
with $Z=\exp(T)$, the mean is $2(1-\eta)\ell+o(\ell)$
and the variance is $O(\ell)$, by the prime number theorem
in fixed progressions. For a uniform $n$ on $XJ$ the mean
is $(1-\eta)\ell+o(\ell)$ and the variance is again $O(\ell)$.
Indeed one can count one and two prime divisors by
congruences with total rounding error $X^{o(1)}$ before
normalization. Put a threshold halfway between the leading
terms. There are $o(X)$ triples at or below it by the proposition,
and $o(X)$ arguments above it by the second calculation.
The estimate \eqref{eq:product} therefore concerns a distribution
with multiplicities supported on a sparse set of arguments.
We give a conditional application to the ordinary average
in Section~\ref{sec:application}. Section~\ref{sec:distinct}
gives unconditional results on sets of distinct arguments.

%% file: reading.tex
\section{Separate tests of the large prime factors}\label{sec:reading}

Suppose now that one person sees all the prime factors
of $d$ above $W$ and another sees those of $r$ above $W$.
They each send one bit to someone who knows $S_X$ and
wants to predict $\lambda(P(n))$. The bits may be any
functions of the respective large parts. We will see
that it matters whether the two lists are put together
before the messages are chosen.

Write $m^+=m_{>W}$ and suppose
\begin{equation}\label{eq:gap}
              T\le\log Z\le\log W=o(L).
\end{equation}
For a probability on large parts, choose an integral ideal
$\ra$ in the quadratic field $\K=\mathbb Q(\sqrt\Delta)$
uniformly among primitive ideals with
$X<\Nm\ra\le2X$. Here $\Nm$ denotes the absolute norm
and primitive means that no $(p)$ divides the ideal.
When $p$ splits, all prime factors over $p$ must come
from at most one of the two prime ideals. Define
\[
             \nu_X=\operatorname{law}((\Nm\ra)^+),\qquad
                   \mix{A_1}=\int A_1\dd\nu_X .
\]
This reference depends on the field. Its use for both factors
comes from a calculation at the good primes, independently of
the behaviour at the fixed small primes of $P$.

\begin{thm}\label{th:ends}
Let $0<\eta<\etaop$ and $Z\ge z\ge y$. Under
\eqref{eq:separate} and \eqref{eq:gap} the following
formula holds uniformly for complex functions
$|\Phi|,|A_1|,|B_1|\le1$ if and only if
$\log W/\log Z\to\infty$.
\begin{equation}\label{eq:ends}
 \begin{split}
 \ExpX \Phi(S_X,\lambda(d),\lambda(r)) A_1(d^+)B_1(r^+)
        &=\E\Phi(S_0,\sigma,\tau)\,\mix{A_1}\mix{B_1}+o(1).
 \end{split}
\end{equation}
\end{thm}

For instance one may take $\log Z=L/\ell^4$ and
$\log W=L/\ell^3$. The theorem also applies with fewer
observations by ignoring some of the data. In particular
one can observe the small prime factors only up to $z$
and put the lower cutoff for the large factors at any
fixed positive power of $X$.

Suppose $\log W/\log Z\to\infty$.
To apply \eqref{eq:ends} to the two messages, let $A_1,B_1$
be the indicators of one pair of letters and multiply the
decoder's proposed sign, a function of $S_X$ for those
letters, by $\lambda(d)\lambda(r)$. The right hand main
term vanishes. Summing over the pairs of letters shows
that the optimal success probability is $1/2+o(1)$
even for any two fixed finite alphabets. Each sender
uses only the indicated large part. The decoder sees the
small data without any restriction on their size.

\subsect{How much has to be hidden?}
The choice of two bits
$\lambda(d^+),\lambda(r^+)$ gives the signed correlation
\begin{equation}\label{eq:necessary}
 \ExpX\lambda(P(n))\lambda(P(n)_{\le Z})\lambda(d^+)\lambda(r^+)
                        =(\log Z/\log W)^4+o(1).
\end{equation}
Indeed this is the mean sign of the part supported on
$Z<p\le W$. By Proposition~\ref{prop:one} at cutoff $W$,
its value is
\[
       \prod_{Z<p\le W}\exp(-4\rho(p)/p)+o(1).
\]
Each of two Poisson exponents gives one factor
$\exp(-2\rho(p)/p)$. Summing over the split primes gives
\eqref{eq:necessary}, proving necessity in
Theorem~\ref{th:ends}. Sufficiency will be proved
in Section~\ref{sec:application}.

\subsect{The two lists together}
Here is a different prediction rule, allowed to see the
two large parts in full. It can ignore all the small data.

\begin{prop}\label{prop:reconstruction}
Under \eqref{eq:gap}, for every $0<\eta<1$, there is an
integer-valued function $n_X$ such that
\[
                      \Prob_X(n_X(d^+r^+)=n)=1-o(1).
\]
\end{prop}
\begin{proof}
Put $b=d^+r^+$. By Proposition~\ref{prop:one} up to $W$,
the remaining part of $P(n)$ is $\le X^{1/4}$ with
probability $1-o(1)$. Indeed the expected logarithm
in the model is $O_P(\log W)$, so apply Markov's inequality
there and transfer the event.
Take the least argument in $XJ$ giving the observed $b$
with remaining part this small, or zero if none exists.

Two distinct candidates satisfy
$P(n)=bm$, $P(n')=bm'$ with $m,m'\le X^{1/4}$
and $m\ne m'$ by monotonicity. Thus, for
$u=2An+B$, $v=2An'+B$,
\begin{equation}\label{eq:pell}
            (m'u)^2-mm'v^2=m'(m'-m)\Delta\ne0 .
\end{equation}
For fixed $m,m'$ this gives at most $X^{o(1)}$ pairs
uniformly. If $mm'$ is a square, factor the left side in
$\Z$. Otherwise the ideals generated by
$m'u+\sqrt{mm'}v$ in the real quadratic field
$\mathbb Q(\sqrt{mm'})$ have a given absolute norm
$N=|m'(m'-m)\Delta|$. There are at most
$\sum_{s\mid N}1$ ideals of that norm by prime
decomposition. On a given ideal, two generators differ by a
unit. Both embeddings are polynomially bounded with nonzero
integer product, so the logarithms of their absolute values
are $O_P(\log X)$. The logarithmic spacing for units,
apart from sign, is bounded below uniformly by the integer
trace and norm $\pm1$. This gives $O_P(\log X)$ generators
per ideal. Use the elementary divisor bound.

There are consequently at most $X^{1/2+o(1)}$ pairs of
candidates, even after allowing the $X^{o(1)}$ admissible
divisors for each argument. The mass formula gives the result.
\end{proof}

Thus a joint function of the two large parts can predict
the product sign with probability tending to one.
In particular the uniformity in \eqref{eq:ends} cannot
be replaced by total variation in all the data.

\subsect{A fixed power of small primes}
For $\alpha>0$ let $R_1(\alpha)$ be the probability that
the largest term in
\[
                1-U_1,\quad U_1(1-U_2),\quad
                     U_1U_2(1-U_3),\quad\ldots
\]
is at most $\alpha$, for independent uniform variables
on $(0,1)$. The ranked sequence has the Poisson--Dirichlet
law of parameter one. This probability is positive.
Indeed a fixed finite set of initial choices can leave
a remainder below $\alpha$ with all initial terms below
$\alpha$, on an open set. The largest term has no atom,
since the maximum is attained and each term is atomless.

\begin{cor}\label{cor:smooth}
Let $0<\eta<\etaop$. For every fixed $\alpha>0$,
\[
           \Prob_X(P^+(P(n))\le X^\alpha)\to R_1(\alpha)^2,
\]
where $P^+$ is the largest prime factor. Theorem~\ref{th:small}
holds with the same model for \eqref{eq:tv} conditionally
on this event. Conversely, for $Z\ge z$, the condition
$\log Z=o(L)$ is necessary for \eqref{eq:product}.
\end{cor}
\begin{proof}
Enlarge the small cutoff in Theorem~\ref{th:small} to
at least $\exp(T)$, retaining the notation $Z$.
Choose $\log W=\sqrt{L\log Z}$. Use \eqref{eq:ends} with
the indicators of having no prime above $X^\alpha$
in each of the large parts. For the ideal law, these
indicators have mean tending to $R_1(\alpha)$ by the
ideal calculation of \cite[Section 16]{Roots} without a
count restriction. More explicitly, there the logarithms of
the prime factors divided by $L$ have the Poisson--Dirichlet
limit for integral ideals. Restriction to primitive ideals
follows by summing $\mu(q)$ over $(q)\mid\ra$. The tail
$q>Q$ costs $O(X/Q)$ by counting ideals up to $2X/q^2$,
and for fixed $q$ changing scale by $q^2$ preserves
the limit by continuity. The factor $1/\zeta(2)$
cancels on normalization. Dividing by the limiting
probability proves the conditional assertion.

If $Z\ge X^\alpha$ on a subsequence, observe
$s=P(n)_{\le X^\alpha}$ and use the test
$\lambda(s)\ind_{s\ge c_1 X^2}$ with $c_1>0$ a lower
bound for $P(n)/X^2$ on $XJ$. A missing prime gives
$s\ll_P X^{2-\alpha}$. Hence the test detects the smooth
event exactly for large $X$, and its correlation with
the product sign tends to $R_1(\alpha)^2$.
\end{proof}

%% file: distinct.tex
\section{Counting distinct arguments}\label{sec:distinct}

Suppose that $P(n)$ has a divisor very close to the
square root. How many times does $n$ enter the count?
We will determine a limiting law for this multiplicity
in \eqref{eq:triples} and use it to count $n$ once.
We can then change the interval for the divisor and
even remove the condition on the least prime of its
partner.

We use the number of large primes in the whole value,
\[
   k_n=\omega_{>y}(P(n))=\#\{p>y:p\mid P(n)\},
    \qquad H_s=\log y=\delta U,\qquad
                   \Lambda=\log(L/H_s).
\]
Thus $\Lambda=(1-\eta)\ell-\log\delta$.
The position of a prime is $(\log p)/L$. For $m\ge1$
write $\parts(m)$ for the decreasing list of its
prime positions with multiplicity, continued by zeros.
Lists below are in $\ell^1$.

\subsect{A random partition and a constant}
For $\nu>0$ the law $\PD(\nu)$ is obtained by ranking
the lengths
\[
  1-V_1,\quad V_1(1-V_2),\quad V_1 V_2(1-V_3),\quad\ldots
\]
where the $V_i$ are independent with density
$\nu v^{\nu-1}$ on $(0,1)$. Write $\bT_\nu$ for
twice a list of law $\PD(\nu)$. For any summable
nonnegative list $\mathbf t$ put
\[
   \suppsum(\mathbf t)=
        \left\{\sum_{i\ge1} b_i t_i:b_i\in\{0,1\}\right\},
       \qquad q_\nu=\Prob(1\in\suppsum(\bT_\nu)).
\]
The support is compact. In particular $q_\nu$ asks
for an exact partition into two groups of equal mass.
We will prove $0<q_\nu<1-2^{-\nu}$ for $\nu>1/\log2$.
A point of $\bT_\nu$ larger than one precludes the
partition. Several smaller points can also prevent it.

\subsect{The range of counts}
Take constants $0<\eta<1$, $1/\log2<\nu\le2$. Put
\[
             D_\nu=\eta+\nu(1-\eta),\qquad
       B_\nu=\eta+(2-\nu+\nu\log\nu)(1-\eta).
\]
Our sufficient condition is that for some $0<u<1/2$
\begin{equation}\label{eq:admissible}
     D_\nu \ent(u)>1,\qquad
     D_\nu\{\ent(u)+(1-u)\Rfour\}-B_\nu>1.
\end{equation}
As before $\Rfour=\log4$ and $\ent$ is the entropy
in \eqref{eq:eta}. The first inequality measures the
number of choices available in a single factorization.
The second concerns choices in a pair of factorizations
through a common divisor. For $\nu=2$ these conditions
hold throughout $0<\eta<\etaop$. For $\nu=1.45$ and
$\eta=10^{-5}$ one can take $u=0.45835$.

\subsect{Which prime factors can be retained?}
At a prescribed count, observing more primes
changes the problem. If all primes above $y$
occur once and their number is $m$, then
\[
           \lambda(P(n))=(-1)^m\lambda(P(n)_{\le y}).
\]
Thus we can recover the product sign by keeping
the \emph{whole} part up to $y$ in an unsigned
count. In fact we can keep a longer list.

Fix $\eta<\zeta<1$ and put
\[
   Z_\zeta=\exp(L^\zeta),\qquad
                   \Psi_X=\sum_{y<p\le X}\frac{\rho(p)}p .
\]
Let $S_y$ have the independent valuations of
\eqref{eq:qpi} up to $y$. Independently choose $m$
primes $p_1,\ldots,p_m$ with replacement, with
probabilities $\rho(p)/(p\Psi_X)$ on $y<p\le X$.
Write
\begin{equation}\label{eq:mtrial}
       S_{m,\zeta}=S_y\prod_{i:\,p_i\le Z_\zeta}p_i,
                \qquad \epsilon_m=(-1)^m\lambda(S_y).
\end{equation}
Only the primes up to $Z_\zeta$ are used in the
observation. The upper endpoint $X$ in the sampling
law supplies the normalization $\Psi_X\sim\Lambda$.
In particular we do not use these draws to model
individual primes of size comparable to $X$.

\begin{thm}\label{th:distinct}
Assume \eqref{eq:admissible}. For $m\ge0$ write
$p_m(\Lambda)=e^{-\Lambda}\Lambda^m/m!$. Let $M_n$
be the number of triples with first entry $n$ in
\eqref{eq:triples}. Set
\[
                \cE_m=\{n\in XJ:k_n=m,\ M_n>0\}.
\]
Uniformly for integers $|m-\nu\Lambda|\le C_0\sqrt\ell$
with any fixed $C_0$,
\begin{equation}\label{eq:count}
   |\cE_m|\sim X|J|
       \frac{(2e^{-\eul})^{\nu-1}}{\Gamma(\nu)}q_\nu\,p_m(\Lambda).
\end{equation}
For $n$ uniform on $\cE_m$ the sign $\lambda(P(n))$
is asymptotically fair. The law of $\parts(P(n))$
converges to that of $\bT_\nu$ conditional on
$1\in\suppsum(\bT_\nu)$, independently of the sign.

More precisely, for every fixed bounded continuous
function $F$ of the ranked list, we have
\begin{multline}\label{eq:disttest}
 \frac1{|\cE_m|}\sum_{n\in\cE_m}
     G(P(n)_{\le Z_\zeta},\lambda(P(n)))F(\parts(P(n)))\\
  =\E G(S_{m,\zeta},\epsilon_m)\,
       \E[F(\bT_\nu)\mid 1\in\suppsum(\bT_\nu)]+o(1)
\end{multline}
uniformly for $|G|\le1$ and the indicated $m$.
Thus for the two discrete observations we have
convergence in total variation to the model
with $m$ draws.

The following changes are allowed, also together.
\begin{itemize}
\item Replace $k_n=m$ by $k_n\ge m$, multiplying
the right hand side of \eqref{eq:count} by
$\nu/(\nu-1)$. In \eqref{eq:disttest} replace
$\epsilon_m$ by $(-1)^{H}\epsilon_m$, independently
drawing
\[
             \Prob(H=h)=(1-\nu^{-1})\nu^{-h}
                                   \qquad(h=0,1,\ldots).
\]
One may also include the excess $k_n-m$ in the
test $G$, with reference variable $H$.
\item In place of $M_n>0$ require one or finitely
many divisor conditions. In each, require some divisor
$d$ of $P(n)$ such that
\begin{equation}\label{eq:newwindow}
 \log(X/d)\in z_X+g(n/X)+W' I',\quad z_X=o(L),\quad
                W'=o(L),\quad 2^m W'/L\to\infty
\end{equation}
with $W'>0$, $g\in C^1([1,2])$ and a
fixed bounded interval $I'$ of positive length.
One may impose or omit $P^-(P(n)/d)>y$ separately
in each condition. The divisors may be different.
\end{itemize}
\end{thm}

For instance $W'=U$ is always allowed since
$\nu\log2>1$. The conditions in \eqref{eq:newwindow}
give the same counts because the corresponding sets
have small symmetric differences at this scale. This
also explains the absence of $|I|$ in \eqref{eq:count}.
The test in \eqref{eq:disttest} can include
the squarefree restriction up to $y$. Larger prime
squares are negligible by \eqref{eq:div}--\eqref{eq:square}
below. Thus on the squarefree values the two signs
of M\"obius are equidistributed as well, provided
there is no fixed prime square divisor of all values.
Indeed the limiting squarefree proportion is
$\prod_p(1-\rho(p^2)/p^2)>0$ in this case. Under
this restriction the exponents at $p\le y$ in the
model remain independent, with the probability of
one at each good prime in that range equal to $\rho(p)/p+O(p^{-2})$. Their
sum has asymptotically fair parity by Mertens' theorem.

\begin{cor}\label{cor:predict}
For the arguments of Theorem~\ref{th:distinct},
suppose we see only $P(n)_{\le Y_1}$ with
$1\le Y_1\le Z_\zeta$. Put
$r_X=\min(1,\log Y_1/\log y)$.
The best probability of predicting $\lambda(P(n))$,
uniformly in $Y_1$, is
\begin{equation}\label{eq:predictn}
 \begin{cases}
    \tfrac12(1+r_X^2)+o(1)&\text{for } k_n=m,\\[2pt]
    \tfrac12\big(1+\tfrac{\nu-1}{\nu+1}r_X^2\big)+o(1)
                                    &\text{for } k_n\ge m .
 \end{cases}
\end{equation}
In the second line the excess is unknown. The rule
$(-1)^m\lambda(P(n)_{\le\min(y,Y_1)})$ attains both
bounds up to $o(1)$.
\end{cor}

\begin{proof}
For $Y_1\le y$ the independent part on $Y_1<p\le y$
in \eqref{eq:mtrial} has mean sign
\[
     \prod_{Y_1<p\le y}\sum_{i\ge0}(-1)^i q_{p,i}
                                  =r_X^2+o(1).
\]
For $Y_1\to\infty$ use the factors
$1-2\rho(p)/p+O(p^{-2})$ and \eqref{eq:mertens}.
For bounded $Y_1$ the tail alone forces the mean
to tend to zero. This also proves fairness of the
sign in the theorem. Above $y$ the extra data
supply no further information about $\epsilon_m$
in the model. In the second line multiply the
conditional mean by $\E(-1)^H=(\nu-1)/(\nu+1)$.
For a sign of conditional mean $b$ the best
conditional success probability is $(1+|b|)/2$.
Use total variation to transfer both the upper
bound and the rule.
\end{proof}

For instance, take $\nu=1.45$, $\eta=10^{-5}$.
Seeing the primes up to $y$, with their exponents,
gives success probabilities tending to one
and $29/49$ respectively. Even knowing the primes
up to $\exp(L^{0.99})$ gives the same limits.

\subsect{How far is the nearest divisor?}
The number $2^m$ counts assignments of the large
primes, apart from repetitions. If we keep the
restriction on the least prime of $r$, all the
small primes must go to $d$. When we drop this
restriction, the number of small primes matters too.

Write
\[
  w_d=\log(X/d),\qquad s_X(n)=z_X+g(n/X),\qquad
                  l_n=\omega(P(n)_{\le y})
\]
with $\omega$ counting distinct prime factors. For
$\epsilon\in\{1,-1\}$ let $D^\epsilon(n)$ be the
smallest \emph{positive} value of
$\epsilon(w_d-s_X(n))$ over all $d\mid P(n)$.
Both minima exist for large $X$ by taking $d=1$
and $d=P(n)$. Let $\mathcal N_0$ denote the standard
normal distribution function.

\begin{thm}\label{th:distance}
Take the hypotheses and range of $m$ in
Theorem~\ref{th:distinct}, and $z_X,g,I'$ as in
\eqref{eq:newwindow}. In this theorem $0<W'=o(L)$
is arbitrary.

\smallskip\noindent
\emph{With $P^-(r)>y$.}
The number of arguments $n\in XJ$ at level $k_n=m$
with some $dr=P(n)$ satisfying
$w_d\in s_X(n)+W'I'$ and $P^-(r)>y$ is asymptotic
to $|\cE_m|$ if and only if $2^mW'/L\to\infty$.
Along any sequence on which this ratio stays
bounded, the limsup of the count divided by $|\cE_m|$
is strictly less than one. If the ratio tends to zero
the count is $o(|\cE_m|)$. The same conclusions hold
for either sign separately with comparison mass
$|\cE_m|/2$.

\smallskip\noindent
\emph{Without a restriction on $r$.}
For $n$ uniform on $\cE_m$, with $\tau_2$ the
number of divisors, both choices of $\epsilon$ satisfy
\begin{equation}\label{eq:distance}
    \log D^\epsilon(n)
    = \log L-\omega(P(n))\log2+O_{\mathbb P}(1)
    = \log\frac{L}{\tau_2(P(n))}+O_{\mathbb P}(1).
\end{equation}
The errors are tight. For every fixed $C_1>0$
and each $\varsigma=\pm1$,
\begin{equation}\label{eq:disttail}
  \liminf_X\Prob_{n\in\cE_m}\left(
   \lambda(P(n))=\varsigma,\quad
   \min_{d\mid P(n)} |w_d-s_X(n)|>
                   C_1 L\,2^{-\omega(P(n))}\right)>0 .
\end{equation}
In particular consider
\begin{equation}\label{eq:gaussD}
  \frac{\log D^\epsilon(n)-\log L+(m+\eta\ell)\log2}
                   {\sqrt{\eta\ell}\log2}
       =-\frac{l_n-\eta\ell}{\sqrt{\eta\ell}}+o_{\mathbb P}(1).
\end{equation}
For any fixed finite number of choices of side and
centre these variables converge jointly to the
\emph{same} standard normal variable. It is independent
in the limit of the sign and of the ranked list
in Theorem~\ref{th:distinct}.

More explicitly, for either $\varsigma=\pm1$ we have
\begin{align}
  &\#\{n\in XJ:k_n=m,\ \lambda(P(n))=\varsigma,\
                \exists\,d\mid P(n),\ w_d\in s_X(n)+W'I'\}
                                                    \notag\\
  &\hspace{35mm}
          =\frac{|\cE_m|}2\{\mathcal N_0(t_X)+o(1)\},
       \quad t_X=\frac{\log(W'/L)+(m+\eta\ell)\log2}
                           {\sqrt{\eta\ell}\log2}.
                                                    \label{eq:dwin}
\end{align}
For any fixed finite intersection use the minimum
of the $t_X$ in \eqref{eq:dwin}. The assertions hold
also with $k_n\ge m$ throughout, changing the
reference set $\cE_m$ accordingly.
\end{thm}

Thus the fluctuation in \eqref{eq:gaussD} can be
read from the count of small primes alone. Its
independence of the sign concerns the normalized
variable in the limit. On squarefree values knowing
the exact total count gives the sign.

\begin{cor}\label{cor:fixedset}
For $n\ge3$ let $L_n=\log n$, $\eta=10^{-5}$,
$\nu=1.45$, $m_n=\lceil\nu(1-\eta)\log L_n\rceil$.
Form the fixed set $\cF$ of integers $n$ for which
\begin{equation}\label{eq:set}
 \omega_{>\exp(L_n^\eta)}(n^2+1)\ge m_n,\qquad
           \exists\,d\mid n^2+1,\quad n<d\le n\exp(L_n^{-0.005}).
\end{equation}
With $\Lambda_t=(1-\eta)\log\log t$ and
$m_t=\lceil\nu\Lambda_t\rceil$, for $\varsigma=\pm1$,
\begin{equation}\label{eq:fixedset}
   \#\{n\in\cF:n\le X,\ \lambda(n^2+1)=\varsigma\}
        \sim \frac{\nu(2e^{-\eul})^{\nu-1}q_\nu}
                      {2(\nu-1)\Gamma(\nu)}
                       \int_3^X p_{m_t}(\Lambda_t)\dd t .
\end{equation}
The same formula holds with the divisor condition
replaced by the existence of positive integers $d,r$
with $n^2+1=dr$, $1\le r/d\le1+L_n^{-0.005}$.

For fixed $t\in\R$ replace $L_n^{-0.005}$ in either
condition by
\begin{equation}\label{eq:atwidth}
        L_n^{-\kappa_*}2^{t\sqrt{\eta\log L_n}},\qquad
         \kappa_*=(\eta+\nu(1-\eta))\log2-1
                       =0.0050602926\ldots .
\end{equation}
Then multiply the right hand side of
\eqref{eq:fixedset} by $\mathcal N_0(t)$. In
particular at $t=0$ half the original count remains,
for each sign. Equivalently, on $\cF\cap[3,X]$
the variable
\[
  \frac{\log\min_{d\mid n^2+1,\ d>n}\log(d/n)+\kappa_*\log L_n}
                      {(\log2)\sqrt{\eta\log L_n}}
\]
converges in law to a standard normal, independently
of $\lambda(n^2+1)$.
\end{cor}

\begin{proof}[Deduction from the two theorems]
On $X<n\le2X$ freeze $L_n^\eta$ at $L^\eta$. By
counting roots modulo primes in the intervening range
and \eqref{eq:mertens}, the cost is $O(X/L)+X^{o(1)}$.
The threshold $m_n$ takes at most two values on
intervals. Both theorems apply there
with an error $o(Xp_{m_X}(\Lambda_X))$ also for
varying endpoints, by enclosing them in a fixed fine
mesh and using the positive counts on its cells.
Across one cell the Poisson mass at a fixed such
level changes by a factor $1+o(1)$ as its argument
varies from $\Lambda_X$ to $\Lambda_{2X}$.

Here $\nu(1-\eta)\log2-1>0.00505$. Take in
\eqref{eq:newwindow} the shift $g(t)=-\log t$,
$z_X=0$, $W'=L^{-0.005}$. The first divisor condition
is enclosed between the tests for $I'=[-1/2,0)$ and
$[-2,0)$. For the ratio $r/d$, the interval for
$\log(X/d)$ starts at $-\log(n/X)+O(X^{-2})$ and
has length $(1/2+o(1))W'$. Use $[1/8,1/4]$ and
$[-1,1]$. The inner and outer conditions have the
same asymptotic formula, for each sign. In
\eqref{eq:atwidth} also freeze the width at $n=X$
in these inner and outer tests. The width varies
by a factor $1+o(1)$ across the interval, and
\eqref{eq:dwin} has $t_X=t+o(1)$ even after
the constant changes of width and either rounding.
The squeeze therefore gives the stated multiplier
for this case as well. This proves
\eqref{eq:fixedset} on the dyadic interval.
By Stirling,
\[
      p_{m_X}(\Lambda_X)\asymp L^{-\xi_0}/\sqrt\ell,\qquad
       \xi_0=(1-\eta)(1-\nu+\nu\log\nu)=0.088766269\ldots .
\]
Thus the dyadic errors sum to little $o$ of the
integral, first summing above $\sqrt X$ and using
the trivial bound below it. Finally the window in
\eqref{eq:atwidth} is eventually contained in the
original window for every fixed $t$, since
$\kappa_*>0.005$. Dividing the two counts gives
the assertion on convergence in law.
\end{proof}

%% file: previous.tex
\section{From one value to two columns}\label{sec:previous}

\subsect{Earlier estimates}
For $P(n)=n^2+1$ the ordinary cancellation problem appears in
Cassaigne, Ferenczi, Mauduit, Rivat and S\'ark\"ozy
\cite[Conjecture 2]{CFMRS}. See Ter\"av\"ainen \cite{Ter}
for signs of Liouville at polynomial arguments. Grimmelt,
Merikoski, Pandey and Pascadi \cite[Theorem 1.3]{GMPP}
obtain cancellation for $\mu(n^2+h)$ on average over $h$,
with the absolute value inside that average. For values
up to $x$ they give this conclusion for $h\le H$
with $H=x^{1/2-o(1)}$. Here the quadratic is fixed. The positive lower density
of each Liouville sign for the full sequence in
\cite[Theorem 1.1]{Quad} and the equidistribution on
particular sparse sets in \cite[Theorems 1.1--1.3]{Roots}
concern distinct arguments. In the latter work one can
retain the entire list of eligible roots in one of the
selections, or test a prime factor of fixed rank. In
\cite[Theorem 1.2]{Roots} the entropy of assignment
with the two prescribed counts is strictly below
one in units of $\ell$. An example there and the
smoothness result of \cite{Roots} give a lower bound
$X/L^{0.088753}$ for each sign on another selection.
The exponent in Corollary~\ref{cor:fixedset} is
slightly larger. In Theorem~\ref{th:distinct} we
prescribe a count on the \emph{product} and allow
many competing assignments. We obtain the asymptotic
for this selection, including its constant and a
conditional law of the whole ranked list.

One can see the relation of the two exponents without
rounding them. Put $\rate(t)=1-t+t\log t$ and
$u_1=\nu(1-u)$, $v_1=\nu u$. Then
\[
  \rate(u_1)+\rate(v_1)
              =\rate(\nu)+1-\nu\ent(u).
\]
In \cite[Theorem 1.2]{Roots} one requires
$\nu\ent(u)<1$ and
$u_1\log4>1+\rate(u_1)+\rate(v_1)$ to leave room
for the length of a progression. In the formal limit
$\eta=0$ of \eqref{eq:admissible} the second inequality
is the same and the first goes the other way.
The crossing solves
\[
          \nu\ent(u)=1,\qquad \nu(1-u)\log4=1+\rate(\nu).
\]
Near $\nu=1.45$ this gives $\nu$ about $1.44996049$ and $\rate(\nu)$ about
$0.08875248$. We still require $\eta>0$.

Our starting point for this measure is
\cite[Theorem 1.5]{Rigidity}. That theorem gives
\eqref{eq:product} with a test of $r_{\le z}$ alone for
$z=\exp(O(U))$ and $\eta<0.4861383053\ldots$, using the estimate on progressions
of \cite[Proposition 7.1]{Bands}. In the same work
\cite[Theorem 1.2]{Rigidity} compares two lists and the
mean signs under a hypothesis on bilinear divisibility
tests. In Theorems~\ref{th:small} and \ref{th:ends}
we keep all the small prime factors of the product
unconditionally on the triples. The signs in those theorems
are among the variables that are shown to be independent.

\subsect{Locating a divisor}
For ordinary integers, Tenenbaum \cite[pp.~165--167]{Tenenbaum87}
asks about the number of divisors in an interval given
that there is at least one. Ford \cite[Theorem 1]{Ford}
determines the order of the number of integers with a
divisor in a given interval. For at least a prescribed
number in a dyadic interval see Ford, Gabdullin and
Pratt \cite[Theorem 1.1]{FGap}. The question of a
divisor in a dyadic interval given the number of prime
factors was studied by de la Bret\`eche and Tenenbaum
\cite{DBTLoc}. For ordinary integers Haddad
\cite[Theorem 1]{Haddad} gives a Poisson--Dirichlet
approximation yielding an asymptotic when the ratio of
the endpoints tends to infinity. For polynomial values
at arguments up to $x$, Ford and Qian \cite[Theorem 1]{FQ}
allow a lower endpoint up to $x^{1-\delta'}$, for fixed
$\delta'>0$. Our lower endpoints have order $X^{1+o(1)}$.
We prescribe a count of primes above a growing threshold
and the ratio of the endpoints may tend to one.

The position of the interval matters. For the problem
of finding several divisors \emph{somewhere} close to
one another for almost all integers, see Ford, Green and
Koukoulopoulos \cite[Theorem 6]{FGK}, Hou and Zhao
\cite[Theorem 2]{HZ} and Mao and Song
\cite[Theorem 1.2]{MaoSong}. In Theorem~\ref{th:distance}
the centre is prescribed in advance. A relevant
comparison for the change from sampling a representation
to sampling an object admitting one is Burnette
\cite[Theorem B and Section 3.7]{Burnette} for invariant
sets of permutations under the Ewens law.

\subsect{The two ends of a factorization}
For the comparison of small prime factors with independent
draws see, in particular, Gorodetsky \cite[Theorem 2.3 and
Corollary 2.5]{Goro} for sieve sequences including
polynomial values. For ordinary integers Ford
\cite[Theorem 4 and its motivation]{FPois} discusses
the binomial law for the number of prime factors
in a set given the total number, and proves tail
bounds. In \eqref{eq:mtrial} the number of draws
retained above $y$ is binomial. Theorem~\ref{th:distinct}
also gives the law of their individual prime labels
in total variation on the selected quadratic values.
In our counting argument an occurrence may concern any of
several directions of an integral matrix. The directions
to be tested in a second step can themselves depend on the
first list. At the other end, the relation between the
scale-invariant Poisson process and the Poisson--Dirichlet
law is described by Arratia, Barbour and Tavar\'e \cite{ABT}.
For prediction using separate functions of parts of
several affine forms, see \cite[Section 1]{Erasure}.
The two parts in the present question divide a single
quadratic value. The deterministic constraint
\eqref{eq:pell} applies directly to their product.

\subsect{What happens to a progression?}
A divisor $r$ of $P(n)$ puts $n$ on a progression
modulo $r$. We will first move prime factors so that
$r$ is of size $X/K$, with $K$ a small power of $L$.
There are then order $K$ terms per root. Squaring a sum
over one root gives two arguments $n,n+kr$ and two
quotients $d,e$. Put
\[
             M=2d+k(2An+B).
\]
Since $e=d+k(2An+B)+Ak^2r$, we have
$M^2=4de+k^2\Delta$.

Return to $n=21$, this time with $r=17$ and $k=3$.
For $P(n)=n^2+1$ the arguments are $21,72$ and
\[
                   d=2\cdot13,\quad e=5\cdot61,\quad M=178.
\]
Exchange $2$ and $5$ between the quotients, holding $M,k$
fixed. The new pair $65,122$ gives
\[
           n'=\frac{178-2\cdot65}{6}=8,\qquad
           r'=\frac{65+122-178}9=1 .
\]
In fact $8^2+1=65$ and $11^2+1=122$. The sign of $de$
is unchanged. But the test of whether $2$ divides the
first quotient has changed. If we exchange $13$ and $5$
instead, we get $10,793$. Now $(178-20)/6$ is not integral.
The exchange is still recorded by the form
$10x^2+46xy+53y^2$ on the vectors $(1,0),(2,3)$.
The second vector is twice the first modulo $3$.
The ratio $5/13$ is $2$ modulo $3$, whereas $5/2$
in the first exchange was $1$.

The proof has to handle both changes. To average the
prescribed multiple of one vector modulo $k$, we compare
two assignments of a list of primes. If the assignments
differ on an unobserved prime, its residue gives cancellation
in the variance. If every change is visible, the test
may have used all those residues. We then need an estimate
for the probability that the two products are close in
size as well. A second comparison, this time preserving
the multiple, replaces the condition on the common modulus
by a mean over a list independent of the two quotients.

\subsect{The prime that is removed}
After the first comparison we can sum on pairs of
vectors by Fourier expansion in their angular difference.
We use the method of Matom\"aki and Radziwi\l\l\
\cite[Section 5 and Lemma 12]{MR}. For the angular
setting see J\"arviniemi and Ter\"av\"ainen
\cite[Theorem 2.1 and Lemmas 2.2, 3.2]{JT} for Gaussian
integers and \cite[Sections 10--12]{Roots} for quadratic
fields. A typical removal writes an ideal as $\rp\rd$,
with $\rp$ prime. The factor involving the observed
list now has the form $\phi(p s)$, with $p=\Nm\rp$
and $s$ the observed part of $\Nm\rd$. This need not
split into a function of $p$ and a function of $s$.
Our smallness condition on the prime sum will be a
mean square over $\rd$. A positive matrix indexed by
two removed primes allows us to use this condition.
Its entries need to be nearly constant after smoothing
at angular scale $1/X$. To estimate the variance we
retain the local law of two columns even at the primes
dividing their determinant.

\subsect{Order of proof}
Sections~\ref{sec:matrices}--\ref{sec:hidden}
give the counting measure and prove Proposition~\ref{prop:one}
and the prediction theorem for known $n$.
Section~\ref{sec:centres} identifies the common reference
for the large factors. Sections~\ref{sec:density}--\ref{sec:sectors}
prove the angular estimates. Sections~\ref{sec:progressions}--%
\ref{sec:module} transfer them to roots of polynomial
congruences. Sections~\ref{sec:spread} and \ref{sec:application}
move the original factorizations to the scale of these
progressions. All assertions of uniformity allow the tests
to depend on $X$. The field, the intervals, and the
positive constants in the hypotheses are fixed.

Sections~\ref{sec:precision}--\ref{sec:incidences}
return to these estimates with a weight on the
number of prime factors. The extra accuracy needed
for an individual count enters first in the inversion
of lists, then in the variance with two copies of a
common modulus. Comparing two nearby counts will
let us keep all primes up to the sieve threshold
and recover the product sign from them. Sections~\ref{sec:halves} and
\ref{sec:positions} study a random partition and its
finite approximations. The probability that a sum
lies in a short interval estimates the number of
factorizations of a given value. The reciprocal of
that probability requires a separate argument in
Section~\ref{sec:multiplicity}. In
Section~\ref{sec:windows} we finish the proof of
Theorem~\ref{th:distinct}.
Sections~\ref{sec:resolution}--\ref{sec:marks}
prove Theorem~\ref{th:distance}. The small primes
enter again in estimating the distance to the nearest
divisor. For the converse we mark some of the positions
and show that a hit in the narrow interval would force
all marked primes to go to the same factor.

%% file: matrices.tex
\section{Counting the matrices}\label{sec:matrices}

\subsect{Arithmetic conventions}
Call a prime good if $p>5$ and $p\nmid 2A\Delta$.
At such primes $\rho(p^j)=1+\chi(p)$ for $j\ge1$,
where $\chi$ is the quadratic character of $\K$. For
each remaining prime $\rho(p^j)\ll_P1$, by completing
the square. We use Mertens' theorem and the prime
number theorem in fixed progressions, as well as the
Siegel--Walfisz theorem when the modulus is bounded
by a fixed power of the logarithm, as in \cite{IK}.
For example, with $p$ restricted to good split primes
in the sum on the left,
\begin{equation}\label{eq:mertens}
 \sum_{\log p\in (v,w]}\frac2{p+1}
          =\log(w/v)+O_{N,P}(v^{-N})\qquad (2\le v<w)
\end{equation}
for every fixed $N$. With a factor $p^{\ii\xi}$ one
integrates $e^{\ii\xi t}\dd t/t$ over the same interval.
The latter estimate with the same error holds for
$|\xi|\le v^{C_1}$ for every fixed $C_1$, by partial
summation with a larger $N$.

Write $\tau_2$ for the divisor function. We will use
\begin{align}
 \sum_{n\in XJ}\tau_2(P(n))^h&\ll_{h,P} X L^{O_h(1)},\label{eq:div}\\
 \#\{n\in XJ:\exists p>v,\ p^2\mid P(n)\}
            &\ll_P X/v+X^{2/3}\log X\qquad(v\ge2).\label{eq:square}
\end{align}
For \eqref{eq:div}, group the prime factors of $m=P(n)$
with multiplicities into a bounded number of products
at most $X^{1/2}$ and a bounded number of individual
larger primes. Indeed close each successive product
when the next factor would give an excess. Every
two successive closed products of the small primes
have product above $X^{1/2}$. By submultiplicativity
one can bound $\tau_2(m)^h$ by a constant times a fixed
power of the largest divisor count of these products.
Sum over all possible divisors up to $X^{1/2}$ using
$\rho(d)\ll_P\tau_2(d)$ and an Euler product.
For \eqref{eq:square} count the progressions up to
$p\le X^{2/3}$, then write $P(n)=m p^2$ with
$m\ll_P X^{2/3}$. For each $m$ the equation
$(2An+B)^2-4Am p^2=\Delta$ has $O_P(\log X)$
solutions in range by the argument of
Proposition~\ref{prop:reconstruction}.
In particular we can discard any repeated prime of
$P(n)$ above $\exp(L^\epsilon)$ at the cost of any
negative power of $L$, even with a fixed power of
$L\tau_2(P(n))$ as a weight.

\subsect{Two columns}
We spell out the counting input so that we can vary
the precision of the local tests. Use one integral
form $Q$ from each proper class of discriminant
$\Delta$, including imprimitive forms and taking
positive forms in the definite case. Put
$[v,w]_Q=Q(v+w)-Q(v)-Q(w)$. The list is finite.
For $dr=P(n)$ the form $[d,2An+B,Ar]$ gives a unique
orbit under proper automorphisms of a basis $(v,z_1)$
in one of these classes with
\begin{equation}\label{eq:basis}
 \det(v,z_1)=1,\quad Q(v)=d,\quad Q(z_1)=Ar,\quad
                       [v,z_1]_Q=2An+B.
\end{equation}
Conversely require $A\mid Q(z_1)$ and
$[v,z_1]_Q\equiv B\bmod 2A$ and impose the real ranges.
See \cite[Section 3]{Roots}. Henceforth fixed congruences
may include these two.

For a prescribed nonzero determinant $k$ use a primitive
first column and write the two columns as $(a,c),(u,b)$
in coordinates. Take $a\asymp\sqrt Y$, $|c|\ll\sqrt Y$,
$|u|\ll Z_1/\sqrt Y$, $1\le Y\le Z_1$. For any interval
in each of $a,c,u$ and any one class of determinant $k$
with primitive first column modulo $q\le Z_1$, the measure
and error are
\begin{equation}\label{eq:box}
 \frac{\dd a\dd c\dd u}{a\,\zeta(2)J_0(q)},\qquad
 J_0(q)=q^3\prod_{p\mid q}(1-p^{-2}),\qquad
 O_\epsilon(|k|^{1/2}Z_1^{1+\epsilon}Y^{-1/4})
\end{equation}
by \cite[Lemma 2.1]{Quad}. There are $J_0(q)$ admissible
classes. A rotation of the coordinates chooses a positive
pivot and a reflection handles a negative determinant,
with a corresponding change of the form. In particular
the local measure of the classes is the independent product
at primes of the following laws. The first column $v$ is
uniform primitive over $\Z_p$. Complete it to a basis
$(v,z_1)$ of determinant one. The second column is
$kz_1+uv$ with the coefficient of $v$ uniform in $\Z_p$.
We impose any primitivity condition on the second column
by a further indicator.

\subsect{The continuous density}
For \eqref{eq:basis} fix $r\asymp R'$, where
$R'=X\exp(O(U))$, and $n/X$ in a fixed positive compact
interval. Take a single period for $v$ under the
automorphisms, with a choice of component in real
signature. In that signature $z_1$ is on the same
component by positivity of the polar product. For the
measure in \eqref{eq:box} put
\[
  Y=X^2/R',\qquad Z_1=\max(X,Y),\qquad
      \xi=v/\sqrt Y,\qquad h=u/(a\sqrt{R'/Y}).
\]
Since $z_1=(u/a)v+(0,1/a)$, we have
\[
    t=n/X=hQ(\xi)/A+O_P(X^{-1}),\qquad
    s=r/R'=h^2Q(\xi)/A+O_P(X^{-1}).
\]
Here $Q(\xi),h$ are in fixed compact subsets of
$(0,\infty)$. Up to constants the measure is
$X\dd\xi_1\dd\xi_2\dd h$. Integrated over a period
the first two differentials give a constant times
$\dd Q(\xi)$, by homogeneity. The leading Jacobian
of $(t,s)$ in $(Q(\xi),h)$ is $s/A$.
Thus after summation over the fixed classes there is a
constant density, to be identified below, times
\begin{equation}\label{eq:vol}
              X\dd t\dd\log r=X\dd t\dd x,\qquad
               x=U-\log(r/\sqrt{P(n)}),
\end{equation}
where we use positive measures regardless of orientation.
At fixed $n$, $|\dd x|=U|\dd u_d|$ and
$u_d=1-x/U+O_P(1/U)$.

Here and below the limiting volumes may be used for
a bounded number of interval cuts in $t,x$ on a box.
For $r\asymp X/K$, $1\le K\le L^{O(1)}$, we may also
cut $(n+kr)/X$ in an interval, $|k|\ll K$, using
the basis of determinant one. To justify this, use a grid
of side $X^{-1/100}$ in $a/\sqrt Y,c/\sqrt Y,u/\sqrt{R'}$
as in \cite[Lemma 4.2]{Roots} and \cite[Section 3]{Bands}.
The boundary volume is $O_P(X^{99/100})$ by the bounded
changes above, using $(t,s)$ for the last cut. The
matrix errors per residue total
$O_\epsilon(X^{3/100} Z_1^{1+\epsilon}Y^{-1/4})$.
Both have a power saving.

We also use \eqref{eq:box} on two columns on the same
scale $\sqrt Y$, $X^{4/5}\le Y=Z_1\le X^{6/5}$,
$0<|k|\le\exp(O(\ell^4))$, in fixed lattice coordinates.
The normalized vectors are bounded with a pivot bounded
away from zero on the first. The same grid costs
$O(YX^{-1/100})$ for boundaries and
$O_\epsilon(X^{3/100}|k|^{1/2}Y^{3/4+\epsilon})$
per class. One can cut both norms divided by $Y$
in intervals in a fixed positive compact, and take a
period and a pivot sector for the first vector.
The first norm has a gradient bounded away from zero.
For the second, its derivative in the free coordinate
$u/\sqrt Y$ is bounded away from zero on these ranges,
since the second vector after rescaling differs by
$O(|k|/Y)$ from a multiple of the first. Fixed smooth
weights with bounded first derivatives have the same
grid error. In upper bounds we can use full coordinate
boxes. With just one primitive vector the factor in
the density is $1/\zeta(2)$ and the local law is uniform
primitive. In a prescribed primitive class this follows
by M\"obius inversion away from $q$, with total error
$O(\sqrt Y\log(2Y))$ from boundaries and the series tail.

\subsect{Directions}
In a basis, a given primitive direction gives a uniform
primitive column locally. At a good split prime
\begin{equation}\label{eq:column}
             \Prob(p^j\mid Q(v))=\frac{2}{(p+1)p^{j-1}}\quad(j\ge1).
\end{equation}
Indeed there are two simple projective zeros. At a good
inert prime there is none. For the fixed remaining primes
a valuation at least $j$ has probability $O_P(p^{-j})$,
also after imposing a fixed compatible residue. Use
the two primitive charts and the bounded numbers of
roots of either polynomial at that prime. Two distinct
directions modulo $p$ have uniform ordered distinct
images on the projective line, by the transitive action
of $\SL_2(\mathbb F_p)$ on ordered distinct pairs.
Thus the probability of two zeros at a good split
prime is $2/(p(p+1))$. For two such directions the
probability of a single factor $p$ in the product is
\begin{equation}\label{eq:gp}
                  g_p=4/p+O(p^{-2}).
\end{equation}
Given a single factor, its assignment to the two
directions is fair by exchange symmetry, using units
to adjust determinants. These facts apply in particular
to $v,v+kz_1$ at $p\nmid k$.

%% file: records.tex
\section{Lists of local observations}\label{sec:records}

Here is the comparison we need for a cutoff with no
rate in $\log Z=o(L)$. We give the error also for
a finite approximation. Later we will use a product of
two such approximations in a second moment. Approximating
the original test in each summand of that moment by
an unspecified $o(1)$ would give an insufficient estimate.

\subsect{The initial observations}
Consider a box or one of the regions of
Section~\ref{sec:matrices}. Let $S$ denote the upper
scale of its mass before local conditions, $X$ for
\eqref{eq:vol} on one dyadic interval of $r$, and $Y$
for equal scales. The model integrates the continuous
measure and uses the independent local matrices of
\eqref{eq:box}, or the primitive local columns in the
one-vector case.

The initial cutoff $B_0$, truncation depth $b$
and error $\epsilon_0$ are specified in the table.
\begin{equation}\label{eq:prec}
\begin{array}{c|c|c|c}
 B_0&b&\text{determinant and modulus}
        &\epsilon_0\\ \hline
 e^T &\lceil\ell^2\rceil& L^{O(1)}&L^{-N}\ \text{for each fixed }N\\
 \low=\exp(L/\ell^{13})&\lceil\ell^5\rceil
               &\exp(O(\ell^4))&\exp(-2\ell^4).
\end{array}
\end{equation}
The determinant here is that of the matrices being counted,
so in the first case it may simply be one. Read a forced
congruence, including if needed the full multiple of the
first column given by the second modulo the determinant.
At primes dividing the forced modulus or determinant one
may always lift and read the local record. Elsewhere up to
$B_0$, take a bounded number of events per prime with total
probability $O(1/p)$, called activation. On activation read
the prime and a local record. We use tests modulo $p^2$
and also valuations from the primitive columns or directions
of Section~\ref{sec:matrices}. For the first row allow
valuation readings to arbitrary depth up to $\exp(L^c)$,
for fixed $c<1$, and for the second up to $B_0$. When
we use the second column's valuation tail at $p\mid k$
we include its primitivity at $p$. One can perform a second
stage on the inactive primes with choices depending on the
first list, again with activation of unconditional local
probability $O(1/p)$ for each choice. The same local matrices
are used in the two stages.

\begin{lem}\label{lem:compare}
For tests of the initial observations bounded by a fixed
power of $L$, the difference between the count and model
is $O(S\epsilon_0)$. Real cuts as above may depend on the
retained records, with $X^{o(1)}$ cuts allowed.

After these observations suppose $B_0<p\le Z$ and at
each of these primes choose an activation event modulo
$p^2$ of probability $O(1/p)$ and read any part of that
residue on activation. All these choices can depend on the
initial observations. Suppose $0\le U_0\le L^{C_2}$ on
the initial data and the model mass with this weight is at
most $S A_0$. For every test of modulus at most one of
all observations, the error with weight $U_0$ is
\begin{equation}\label{eq:compare}
                   o(S A_0)+O(S\epsilon_0).
\end{equation}
If only the initial observations are needed take the
last list empty. Choices using independent randomness
are also allowed.
\end{lem}

\begin{proof}
For the initial part, prescribe the active lists and
expand the exclusions of additional activations by
inclusion-exclusion, as in \cite[Lemma 5.1]{Roots}.
Cut each active count and each exclusion at depth $b$.
For one stage the cost of more than $b$ entries is
bounded using the count of subsets of $b$ activations.
After prescription of a list, the error for inactivity
is bounded by the count of $b$ additional activations.
The local sum is at most
\[
             \exp(O(\ell))(C_3\ell)^b/b!.
\]
Indeed the total activation mass is $O(\ell)$, and
prescriptions of all other entries can be summed by an
Euler product. For the second stage fix the first list,
use its choices on the remaining primes, and exclude
the union of the two activations there. On a prime
prescribed for the second list include the inactivity
at the first stage. For an excessive second list bound
by the $b$-subsets after prescribing the first list,
dropping any further exclusions. This gives the same
estimate with different constants. Forced primes cost
only their total mass in these bounds. Valuation tails
beyond $b$ cost $O_P(\sum_p p^{-b})$ up to the same
harmless $\exp(O(\ell))$ factor, by imposing a single
power condition. The normalized primitive marginal on
the second column at a prime of the determinant is the
usual one, by transitivity, and its mass before normalization
is at most one.

All the errors just bounded by positive counts are
handled by the same class estimates as the retained sums.
In the first row of \eqref{eq:prec} the moduli, number of
terms and number of possible liftings are each bounded by
\[
           \exp(O(bT+b^2 L^c+b\ell+b\log b))=X^{o(1)}
\]
and in the second by $\exp(O(b^2\log B_0+b\ell^4+b\log b))$,
again $X^{o(1)}$. This includes the forced lifts.
Thus all class and grid errors are absorbed. For the
remainders take a supremum of the test on the entire
box before estimating the positive counts. The number
of real cuts occurs only in errors with a power saving.
Both local tail estimates still suffice if multiplied
by any fixed power of $L$.

\subsect{A finite expansion}
If $Z>B_0$ choose any $\vartheta\to\infty$ with
$\vartheta\le L/\log Z$. Partition the upper primes
according to
\[
       2^{-i-1}\log Z<\log p\le2^{-i}\log Z,\qquad
             b_i=\lceil 2^{i/2}\sqrt\vartheta\rceil,\quad i\ge0.
\]
Let $S'$ be the upper list with its records, $S'_i$ the
sublist in the $i$th interval. For fixed initial data
and a test $F$ of the upper list put
\begin{equation}\label{eq:expansion}
 F^\#(S')=
 \sum_{\substack{R'\subset S'\\ |R'_i|\le b_i\ \forall i}}
   \ \sum_{J'\subset R'}(-1)^{|R'|-|J'|} F(J').
\end{equation}
The prime identities are retained in every sublist.
By inversion this is exact on lists with all
$|S'_i|\le b_i$. The product of required primes in each
term is at most
\begin{equation}\label{eq:budget}
        \exp\left(\sum_i b_i2^{-i}\log Z\right)
                   \le\exp(O(\sqrt\vartheta\log Z))=X^{o(1)}.
\end{equation}
This remains true on adding one to each $b_i$, taking
fixed powers and requiring the squares of all positions.
There are $X^{o(1)}$ prescriptions including the residues,
by summation over the products in \eqref{eq:budget}.
In estimates of the initial remainders, sum the absolute
coefficients of the expansion times the upper local
masses first. They give a factor at most
$\prod_{B_0<p\le Z}(1+C_4/p)=\ell^{O(1)}$ by the
Chinese remainder theorem. As a result, for $F^\#$
the error is still $O(S\epsilon_0)$. This applies to
any fixed product of such expansions, also on different
columns, by grouping positions in their union and using
the same estimate. The tests in the products may depend
on the initial data. This estimate needs no approximation
of a real upper list by a model upper list.

\subsect{The remainder on actual matrices}
For $|F|\le1$ write
\[
  \cM(S')=\prod_i\left(1+3^{b_i+1}
                             \binom{|S'_i|}{b_i+1}\right).
\]
On a good interval the inversion in that variable is
the identity. On an interval with $k'>b_i$ positions
its operator norm on bounded functions is at most
\[
       \sum_{j=0}^{b_i}2^j\binom{k'}j
                  \le3^{b_i+1}\binom{k'}{b_i+1},
\]
by completing each subset to size $b_i+1$. Thus
$|F^\#|\le\cM$ and $|F-F^\#|\le2(\cM-1)$.
For every fixed integer $q\ge1$ the conditional
expectation in the model satisfies
\begin{equation}\label{eq:major}
       \E(\cM^q-1)\le
             \prod_i(1+C_q^{b_i+1}/(b_i+1)!)-1=o(1).
\end{equation}
Indeed each interval has bounded activation mass.
In the expansion of a power, a nonempty union on that
interval has between $b_i+1$ and $q(b_i+1)$ positions
and there are at most $2^q$ choices of memberships
at each position. The factorial tails are summable
uniformly by the growth of $b_i$.

Crucially this positive expansion itself obeys
\eqref{eq:budget} with the allowed modifications.
The count of $U_0(\cM^q-1)$ on actual matrices therefore
has the same upper bound $o(S A_0)+O(S\epsilon_0)$.
Applying it with $q=1$ proves \eqref{eq:compare}.
\end{proof}

For the primitive directions with the valuation tails
above, a repeated factor at $p>B_0$ can be discarded
in \eqref{eq:compare} by summing $O(1/p^2)$, one
congruence at a time. Thus the lists may give complete
exponents there as well. If the expansion itself is
used for greater precision, we first specify the value
of the local record on a repetition. We then apply
\eqref{eq:expansion} to that test, treating any cost
of the initial change separately.

The upper expansion and \eqref{eq:major} are also
available for ordinary sums on integral ideals. For
example the number of ideals up to norm $2Y$ divisible
by a given $\rd$ is $O_\K(Y/\Nm\rd)$. For simultaneous
low conditions use the ordinary count of all ideals
up to a bound $t$, with error $O_\K(\sqrt t+1)$,
on the prescribed multiples and proceed as in the
first part of the proof. The ideal count itself follows
by using one lattice sector per narrow class, without
a primitivity condition. For divisibility by a rational
prime of the norm the local probability is $2/p-1/p^2$
at a split prime, $1/p^2$ at an inert prime and $1/p$
at a ramified prime.

%% file: unsigned.tex
\section{The mass and the unsigned law}\label{sec:unsigned}

We first prove the counting assertions of
Proposition~\ref{prop:one}. In this and the next section
we take $0<\eta<1$.

\subsect{Calibrating the basis count}
Define
\[
           H_p=\sum_{i\ge0}a_{p,i},\qquad
           C_P=\prod_p(1-1/p)H_p
\]
with the product taken in order of increasing primes.
For any fixed finite set $\cP_0$ of primes,
\begin{equation}\label{eq:calibrate}
  \sum_{\substack{m\le t\\p\nmid m\ (p\in\cP_0)}}\rho(m)
            = C_P t\prod_{p\in\cP_0} H_p^{-1}+o_{\cP_0}(t).
\end{equation}
Indeed, away from a fixed set the Dirichlet series
is $\zeta(s)L(s,\chi)/\zeta(2s)$. The changes in Euler
factors have absolutely convergent series at every
positive real argument, by the prime power bounds and
the geometric factors for primitive ideals. Count
integral ideals and convolve with the coefficients of
$1/\zeta(2s)$ and the fixed corrections. The prime
number theorem with fixed character gives the ordered
product for the constant, which is positive.

Take all factorizations with $u_d\in[1,2]$, for a moment
without the condition on $P^-(r)$. Direct counting of
$n\in XJ$ modulo $d$ gives, by \eqref{eq:calibrate},
\[
  \sum_{Xe^{-2U}\le d\le Xe^{-U}}\left(X|J|\rho(d)/d+
                                         O(\rho(d))\right)
                    =(C_P+o(1))X|J|U .
\]
The total rounding error is $O_P(Xe^{-U})$.
More generally impose $v_p(d)=i_p$, $v_p(r)=j_p$
for $p\in\cP_0$, the exponents now fixed. Write
$d=d'\prod_{p\in\cP_0}p^{i_p}$ with $d'$ coprime to this
set. Count $n$ such that $d'\mid P(n)$ and
$v_p(P(n))=i_p+j_p$. The total rounding error has
the same bound with a constant depending on these data.
The answer divided by $X|J|U$ now tends to
\begin{equation}\label{eq:pairlaw}
                    C_P\prod_{p\in\cP_0}\frac{q_{p,i_p+j_p}}{H_p}.
\end{equation}
The normalization is exact since
$\sum_{m\ge0}(m+1)q_{p,m}=H_p$.

This identifies the constant in \eqref{eq:vol} as
$C_P$ and the local valuation law before sieving as
\eqref{eq:pairlaw} divided by $C_P$. To justify the
identification for a growing list, the basis count
has only finitely many fixed classes. Outside a fixed
set of primes the local laws of the two valuations are
identical for all these classes. At a good split prime
one can use the two primitive linear factors of the
form over $\Z_p$ as coordinates. They take the two
columns to a matrix of fixed unit determinant. A unit
rescaling of a row brings it to determinant one without
changing the valuations. At an inert prime both are
zero. Thus these primes are independent of one another
and of all the fixed primes even after mixing the
classes. Formula \eqref{eq:pairlaw} with one prime at
a time identifies the common laws, and with the full
fixed set identifies their remaining joint law. All
these are identities for the local measures, obtained
by taking limits for fixed data. Their use for a growing
list relies on the error estimates of Lemma~\ref{lem:compare}.

\subsect{Imposing the sieve}
At $p\le y$ the condition $p\nmid r$ has probability
$1/H_p$ and leaves the $d$-exponent with law $q_{p,i}$.
Thus the sieve has probability
\[
              \prod_{p\le y}H_p^{-1}
                    \sim \frac{e^{-\eul}}{C_P\log y}
\]
by Mertens' theorem. In the first row of \eqref{eq:prec}
the whole sieve is among the initial observations.
For each fixed class its probability is $O_P(1/U)$,
allowing zero. Apply \eqref{eq:compare} with the sieve
as initial weight. On a dyadic interval of $r$ the error
is $o(X/U)+O_N(X L^{-N})$ for an arbitrary bounded
test of the two lists up to $Z$. There are $O(U+1)$
such intervals. Use the valuation reading up to
$\exp(L^c)$ for some $\eta<c<1$ and discard repetitions
beyond this cutoff, in the model by the local bounds
and on integers by \eqref{eq:div}--\eqref{eq:square}.
In fact these last two estimates remove repetitions
above $y$ as well.

At fixed $n/X$ the length in $\log r$ is $U|I|$.
We obtain \eqref{eq:mass} and the product law just
calculated, with error $o(1)$ in total variation
after normalization. At each prime above $y$ the
probabilities of $(0,0),(1,0),(0,1)$ show that the
local law differs from two independent Poisson
variables of mean $\rho(p)/p$ by $O(1/p^2)$
in total variation. These errors sum to $o(1)$.

We record the precision in the real variable that
will be useful below. In tests of the lists and
\begin{equation}\label{eq:realw}
                         w=\log(X/d)
\end{equation}
we may take $w$ uniform on $UI$ independently of
the lists if the tests are bounded by one and have
at most $L^{O(1)}$ steps in $w$ per list. This follows
by using the corresponding cuts in the proof of
Lemma~\ref{lem:compare}, imposing the same complexity
bound on each sublist of \eqref{eq:expansion}. Single
endpoints are allowed. There is of course no claim
of total variation in a continuous variable.

\subsect{Moving primes in a group}
Here is another use of the counting measure. It will
allow us to sum absolute values of differences under
a change of the range of $r$. Fix a set of primes up to
$e^T$. For a given $n$ redistribute those occurring
exactly once in $P(n)$ freely between $d$ and $r$,
holding the two remaining parts fixed. Call the list
$S$, and use $D\subset S$ for the primes assigned to
$r$. With $t_D=\sum_{p\in D}\log p$ we have
$x=v_0-t_D$ in \eqref{eq:vol}, where $v_0$ is fixed
in the group. Suppose the summands that vary are
$F_D(x)$ and $|F_D|\le A_D$. Write
\[
 F_*(v_0)=2^{-|S|}\sum_D F_D(v_0-t_D),\qquad
 A_*(v_0)=2^{-|S|}\sum_D A_D(v_0-t_D).
\]
To each assignment give the nonnegative weight
\begin{equation}\label{eq:charge}
             A_D(x)\frac{|F_*(x+t_D)|}{A_*(x+t_D)}
                           \qquad(0/0=0).
\end{equation}
Their sum is the absolute value of the group sum.
This is the counting device of \cite[Section 3]{Bands}.
We can first remove an invariant factor by an upper
bound in absolute value. When the remaining data are
among the initial observations, apply the first row
of \eqref{eq:prec} to \eqref{eq:charge}. Integrate
over $x$ and translate to $v_0$. Under the local model,
given $S$, the assignment is uniform. The average of
$A_D(v_0-t_D)$ cancels the denominator. The result
is bounded by a constant times
$X\E\|F_*\|_1$, with any invariant local majorants
included in the expectation and the counting error
added. We extend the integrals of positive weights
to the whole real line when convenient.

In our use, the individual weights are supported on
$|x|\ll U$ and are at most a fixed power of
$L\tau_2(P(n))$. First cut the invariant size $|S|$
at $C_5\ell$. The part discarded is negligible to any
required negative power of $L$ for large fixed $C_5$,
by \eqref{eq:div} and the corresponding product
moments. The remaining weights we use are $L^{O(1)}$
and have only $L^{O(1)}$ translations. Replace smooth
functions by steps of mesh $L^{-C_6}$ before forming
the ratio. The error is paid on the original sum and
on the integral by the triangle inequality, taking
$C_6$ sufficiently large. This gives admissible step
tests without any regularity assumption on a quotient
with a small denominator.

%% file: hidden.tex
\section{When the argument is known}\label{sec:hidden}

How much does \eqref{eq:own} owe to the choice of
$z$? Knowing $n$ gives all the primes of $P(n)$. Only
their assignment can still be in doubt. There is a
transition where the chance of determining the whole
divisor is asymptotically one half, and the chance
of predicting its sign is three quarters.

For this section take any
\[
   \delta U\le a<b=o(L),\qquad R_0=\log(b/a)\longrightarrow\infty .
\]
Let $S_1,S_2$ be the sets of primes of $P(n)$ with
logarithms respectively in $(\delta U,a]$ and $(a,b]$.
Put
\[
 \begin{split}
      O_0&=(n,r_{>\exp(b)}),\qquad E=r_{\le\exp(a)},\qquad O=(O_0,E),\\
      k&=|S_2|,\quad q=|S_1|,\quad h_0=k\log 2-\log(b/U),\\
      \xi&=\frac{\log(b/U)-(\log4)R_0}{(\log2)\sqrt{2R_0}} .
 \end{split}
\]
Given $O_0$, assign the primes of $S_1$ to $r$ or
$d$ by independent fair coins. Put all copies of a
prime together if necessary. Let $E_0$ be the product
assigned to $r$ in this draw, and take an independent
uniform sign $\tau$. Write $\mathcal N_0$ for the
standard normal distribution function, and
$d_{\TV}$ for the supremum of probability differences
over events, half the norm of the difference of laws.

\begin{thm}\label{th:known}
For every $0<\eta<1$, let $M$ be the number of triples
compatible with $O$. Then
\begin{align}
  \log M &= (h_0)_++O_{\Prob}(1), \label{eq:multiplicity}\\
  \Prob_X(M=1) &=\mathcal N_0(\xi)+o(1),\qquad
  \sup_{\hs r}\Prob_X(\hs r(O)=r)=\mathcal N_0(\xi)+o(1),\label{eq:recover}\\
  \sup_{\hs\sigma}\Prob_X(\hs\sigma(O)=\lambda(r))
            &=\tfrac12(1+\mathcal N_0(\xi))+o(1).\label{eq:predict}
\end{align}
The suprema are over functions of the indicated
observations. The same prediction formula holds
for $\lambda(d)$. Moreover,
\begin{align}
 d_{\TV}((O_0,E),(O_0,E_0))
                   &=\mathcal N_0(\xi)+o(1),\label{eq:erase}\\
 d_{\TV}((O_0,E,\lambda(r)),(O_0,E_0,\tau))
                   &=\mathcal N_0(\xi)+o(1).\label{eq:fresh}
\end{align}
In the last formula one can include $\lambda(d)$
with reference sign $\lambda(P(n))\tau$.
\end{thm}

For $b=T$, $a=L^\alpha$ and $\eta<\alpha<1$, the
normal distribution function tends to zero below
$\alpha_*=1-(1-\eta)/\log4$, to one above it and
to $1/2$ at equality. For $b=T$ and $a=\log z$
satisfying \eqref{eq:separate}, $\xi\to-\infty$.
Indeed changing $L$ to $T$ in the two logarithms of
the numerator costs $O(\log\ell)$, and $R_0\asymp\ell$
in this case. Thus \eqref{eq:fresh} completes the
proof of Proposition~\ref{prop:one}. This transition
uses $n$ among the data. It does not impose a
necessary condition on the smaller observation
in Theorem~\ref{th:small}.

\begin{proof}
\subsect{An exact count of the choices}
Discard repetitions above $y$ at cost $o(1)$.
For a subset $D$ write $t_D=\sum_{p\in D}\log p$.
If $H\subset S_2$ is the part in $r$, put
$v=w-t_H$ with $w$ from \eqref{eq:realw}.
The possible assignments of $S_2$ at fixed $O$
are exactly
\begin{equation}\label{eq:other}
               H'\subset S_2,\qquad v+t_{H'}\in UI .
\end{equation}
All have the same probability. Thus $M$ is the number
of these choices and the absolute conditional bias
$|\ExpX(\lambda(r)\mid O)|$ is the modulus of their
signed count with signs $(-1)^{|H'|}$, divided by $M$.

We may compute bounded tests of these two statistics
in the following model. Take independent indicators
of the primes in the lists with probabilities $g_p$
of \eqref{eq:gp} at good split primes and zero at
inert primes, and assign each active prime by a fair
coin. Take $w$ independent and uniform on $UI$.
Indeed Section~\ref{sec:unsigned} gives just this
comparison, ignoring a total error $o(1)$ for repeated
primes. Truncate the sizes at $C_7\ell$ for a large
constant, at cost $o(1)$ by the local law. Then
\eqref{eq:other} uses at most $L^{O(1)}$ cuts per
list, as required for \eqref{eq:realw}. We work in
the model until the transfer of the bounded tests.
In particular
\begin{equation}\label{eq:ksize}
       \E k=2R_0+o(1),\qquad
                   \E\sum_{p\in S_2}\log p\ll b.
\end{equation}

Given $S_2$, the density of $v$ is
$M(v)/(2^k|I|U)$, with $M(v)$ the count in
\eqref{eq:other}. The support has length at most
$|I|U+\sum_{p\in S_2}\log p$. Thus
\begin{equation}\label{eq:mlower}
                         \E(e^{h_0}/M)\ll1 .
\end{equation}

\subsect{The largest prime whose assignment changes}
For the opposite bound, partition $(a,b]$ by
$(be^{-j-1},be^{-j}]$, $0\le j\le R_0$, intersected
with the original interval. Fix $1/\log2<\kappa<2$.
With probability at least $1-C_8 e^{-c_8 B_1}$, the
number of positions in intervals strictly preceding
$j$ is at least $\kappa j-B_1$ for every $j$, for
any $B_1\ge0$. This count has mean $2j+O(1)$. Apply
the exponential moment with exponent $-t$ where
$t>0$ is small enough that $2(1-e^{-t})>\kappa t$,
and sum over $j$. Denote the simultaneous event by
$\cG$.

A different feasible choice must change a largest
prime $p$, say in interval $j$. With $p$ removed,
the condition on preceding intervals is unchanged.
There are at most $2^{k-1-\kappa j+B_1}$ choices of
other changes, allowing even primes larger than $p$
within the current interval. For each such choice
and either direction of the change at $p$,
\eqref{eq:other} restricts $\log p$ to an interval
of length $O_I(U)$ after the other assignments and
$w$ have been fixed. The sum of $g_p$ there is
$O_I(U e^j/b)$ by summing on intervals of length one.

For clarity, we first sum over a distinguished active
$p$ with its factor $g_p$ and then average over the
other primes. The law of the other list is the full
law conditioned on absence of $p$. For positive upper
bounds insert the absence indicator, divide by
$1-g_p\ge1/2$, and then drop the indicator. Thus
one list serves for the whole sum over $p$ in each
interval, with $k$ in the bound equal to one plus
the size of this list. Weight by $2^{-k}$ before
summing. We get
\begin{equation}\label{eq:mupper}
   \E\big[(M-1)2^{-k}\ind_{\cG}\big]
    \ll 2^{B_1}\frac Ub\sum_{j\ge0}e^{(1-\kappa\log2)j}
    \ll 2^{B_1}U/b .
\end{equation}
Choose $B_1=s/(2\log 2)$. Markov's inequality gives
$\Prob(M-1\ge e^{h_0+s})\ll e^{-c_9s}$ for $s\ge1$.
Together with \eqref{eq:mlower} this proves
\eqref{eq:multiplicity}, even with exponential tails
in the model. In particular
\begin{equation}\label{eq:onetwo}
   \Prob(M>1,\ h_0\le-s)+\E(\ind_{h_0\ge s}/M)\ll e^{-c_{10}s}.
\end{equation}

\subsect{The signed count}
Set $f=\ind_{UI}/(|I|U)$ and put
\[
        g_\pm(v)=2^{-k}\sum_{H'\subset S_2}
                         (\pm1)^{|H'|} f(v+t_{H'}).
\]
Since $v$ has density $g_+$, the expected absolute
bias given the list is $\|g_-\|_1$. With the Fourier
convention $e^{-\ii uv}$ we have
\begin{equation}\label{eq:fourierpm}
   \E\,2^k|\hs g_\pm(u)|^2
       =|\hs f(u)|^2\prod_{a<\log p\le b}
                                  (1\pm g_p\cos(u\log p)).
\end{equation}
For $|u|\le L^{20}$ the logarithm of the product is
at most $\pm 2\int_a^b\cos(ut)\dd t/t+O(1)$
by \eqref{eq:mertens} and $a\ge\delta L^\eta$.
Split at $1/|u|$ and integrate by parts on the tail.
The product is bounded in the minus case, and
$\ll(1+1/(a|u|))^2$ in the plus case. For larger
frequencies use the bound $O(L^2)$ and
$|\hs f(u)|\ll 1/(U|u|)$. Plancherel gives
$\E\,2^k\|g_-\|_2^2\ll 1/U$. Applying Cauchy twice,
\begin{equation}\label{eq:biasupper}
  \left(\E\ind_{h_0\ge s}\|g_-\|_1\right)^2
    \le \E\left[\ind_{h_0\ge s}2^{-k}
        \left(|I|U+\sum_{p\in S_2}\log p\right)\right]
       \E\,2^k\|g_-\|_2^2\ll e^{-s}.
\end{equation}
Here the moment estimates were made in the model.
Only probabilities and averages of conditional biases
transfer back to the original measure, with error $o(1)$.
These are tests bounded by one, using \eqref{eq:onetwo}
with an indicator of a collision when bounding recovery
errors. The law of $k$
is within $o(1)$ in total variation of Poisson with
mean $2R_0$, by comparing each indicator with a Poisson
variable and summing the errors $O(g_p^2)$.
By the central limit theorem with uniform convergence
of distribution functions,
$\Prob_X(h_0<0)=\mathcal N_0(\xi)+o(1)$ and
$\Prob_X(|h_0|\le s)=o(1)$ for fixed $s$.
The best conditional recovery probability is $1/M$.
The best conditional sign probability is half of
one plus the absolute bias. Use \eqref{eq:onetwo}
and \eqref{eq:biasupper}, then let $s\to\infty$,
to obtain \eqref{eq:recover}--\eqref{eq:predict}.
The sign of $d$ differs by the known $\lambda(P(n))$.

\subsect{Redrawing the early assignments}
To prove \eqref{eq:erase} from below, apply
\eqref{eq:multiplicity} to $(\delta U,b]$. The number
$M_0$ of choices at fixed $O_0$ satisfies
\[
                   \log M_0=h_0+q\log2+O_{\Prob}(1).
\]
Here the expression without the error tends to
$+\infty$ in probability. Its model mean is
$(\log4-1)\log(b/U)+O(1)$ and its model variance is
$O(\log(b/U))$. If there are no repeated primes,
at most $M_0$ of the $2^q$ equally likely draws for
$E_0$ can be compatible with $O_0$. On $h_0\le-s$
their probability, averaged with this indicator,
becomes arbitrarily small as $s$ grows after $X$.
In the real law $E$ is always compatible. This gives
the lower bound $\mathcal N_0(\xi)-o(1)$ already
in \eqref{eq:erase}.

For the upper bound in \eqref{eq:fresh} the contribution
from $h_0<s$ is at most $\Prob_X(h_0<s)$, since the
marginals in $O_0$ agree. On $h_0\ge s$, replacing
the sign by a fresh sign conditionally on $O$ costs
$O(e^{-s/2})+o(1)$ by \eqref{eq:biasupper}. It
remains to redraw the assignments on $S_1$.

Write $D\subset S_1$ for the part in $r$. Now
$v_0=w-t_D-t_H$ is fixed by $O_0$. A new pair $D',H'$
is feasible precisely for $v_0+t_{D'}+t_{H'}\in UI$.
Consequently the distance between the conditional
law of $D$ and the uniform law is a bounded test
of our two lists, their assignments and $w$, again
with at most $L^{O(1)}$ cuts after truncation. Transfer
this distance to the model. There, given the lists,
the density of $v_0$ for fixed $D$ is $g_+(\cdot+t_D)$
and the unconditional one is
$\bar g=2^{-q}\sum_{D'}g_+(\cdot+t_{D'})$. Hence the
average conditional distance on $h_0\ge s$ in the
model is
\[
     \tfrac12\E\left[\ind_{h_0\ge s}2^{-q}
                   \sum_D\|g_+(\cdot+t_D)-\bar g\|_1\right].
\]
The ratio giving the conditional probability has
cancelled against its marginal density.

By averaging and translating it suffices to bound the
corresponding difference $g_+(\cdot+t)-g_+$ with
$t=t_D-t_{D'}$, where $D,D'$ are drawn independently
given $S_1$. This shift is independent of $S_2$ and
$\E t^2\ll a^2$ by summation of $(\log p)^2/p$.
Thus $\E|e^{\ii ut}-1|^2\ll\min(1,a^2u^2)$
cancels the singularity in the plus case of
\eqref{eq:fourierpm}. We obtain
$\E\,2^k\|g_+(\cdot+t)-g_+\|_2^2\ll1/U$.
The support has measure at most twice the bound used
in \eqref{eq:biasupper}, even for a large shift.
Cauchy gives $O(e^{-s/2})$ for the distance on
$h_0\ge s$ in the model. Taking $s\to\infty$ after
$X$ proves the two variation formulas.
\end{proof}

\begin{cor}\label{cor:erase}
For $0<\eta<1$, in the experiment on triples,
\begin{equation}\label{eq:allM}
    \log M_n=k_n\log2-\Lambda+O_\Prob(1),\qquad
    \frac{\log M_n-(\Rfour-1)\Lambda}{(\log2)\sqrt{2\Lambda}}
                              \ \Longrightarrow\ N(0,1).
\end{equation}
For $0<\eta<\etaop$ the normal limit holds also
conditional on either sign of each factor.
If $a\ge\delta U$, $a=o(L)$, put
\[
    R_a=\log(L/a),\qquad
       \xi_a=\frac{\Lambda-\Rfour R_a}{(\log2)\sqrt{2R_a}} .
\]
Then each of
\[
       d_{\TV}((n,E),(n,E_0)),\qquad
       d_{\TV}((n,E,\lambda(r)),(n,E_0,\tau))
\]
equals $\mathcal N_0(\xi_a)+o(1)$.
\end{cor}

\begin{proof}
With $b=L/\ell^{1/3}$, Proposition~\ref{prop:one}
gives a count up to $e^b$ above $y$ at distance $o(1)$
in variation from $\Pois(2\log(b/(\delta U)))$.
At most $O_P(\ell^{1/3})$ positions remain, with
a constant depending on $P$. Thus
$(k_n-2\Lambda)/\sqrt{2\Lambda}$ has the standard
normal limit. By Theorem~\ref{th:small} this is still
true conditionally on any pair of signs in its range.

To prove tightness of the error in \eqref{eq:allM},
test any diverging bound $s_X\le\ell^{1/3}$, now
with $b=L/\sqrt{s_X}$, $a=\delta U$.
For given $n$ there are $\exp(O_P(\sqrt{s_X}))$
possible values of $r_{>\exp(b)}$. Each has
conditional probability $M/M_n$ for its value of
$M$ in Theorem~\ref{th:known}. The chance that
$\log(M_n/M)>s_X/3$ tends to zero by summing
these probabilities. In \eqref{eq:multiplicity}
we can drop the positive part with probability
tending to one by the count limit just proved.
The changes in the count and logarithm are
$O_P(\sqrt{s_X}+\log s_X)$. This proves tightness
and hence the normal limits.

For the variation bounds take $b=L/R_a^{1/3}$.
Forgetting the large part in \eqref{eq:erase} and
\eqref{eq:fresh} gives the required upper bounds,
since the two Gaussian probabilities differ by $o(1)$.
Indeed the logarithms in the numerator change by
$O(1+\log R_a)$, and the denominator by a factor
$1+o(1)$. For the reverse bound the probability
that the fresh $E_0$ is possible at $n$ is at most
$\min(1,M_n/2^q)$ in the absence of repetitions.
By the local count up to $e^b$ and \eqref{eq:allM},
\[
    \Prob_X(\log(M_n/2^q)\le-s)=\mathcal N_0(\xi_a)+o(1)
\]
for each fixed $s$. Here the count in $(e^a,e^b]$
has the Poisson approximation, with at most
$O_P(R_a^{1/3})$ further positions.
Test incompatibility, of probability zero for $E$,
and let $s\to\infty$.
\end{proof}

%% file: centres.tex
\section{A common law for the large parts}\label{sec:centres}

From now on use
\begin{equation}\label{eq:scales}
          T\le\log Z=o(\log W),\qquad \log W=o(L).
\end{equation}
For statements without a large-part test one may
enlarge $Z$ to at least $\exp(T)$ and take
$\log W=\sqrt{L\log Z}$. We will need to subtract
the mean of a function of $m^+$ before making estimates
at nonzero angular frequencies. The same mean will
occur at the end for the modulus of a progression.

Let $a_\K(m)$ count primitive integral ideals of norm
$m$, and take $w=a_\K$ or $w=\rho$. Both functions
are multiplicative, bounded on prime powers and
identical at powers of good primes. Write $C_w$ for
the mean value. For the local integer $S$ take
independent exponents at $p\le Z$ with laws
\begin{equation}\label{eq:wn}
      \Prob(v_p(S)=j)=\frac{w(p^j)p^{-j}}
                              {\sum_{i\ge0}w(p^i)p^{-i}}
\end{equation}
and zero exponents elsewhere. Suppose a nonnegative
weight $M\le L^{C_9}$ depends only on the part up to
$\exp(L^c)$ for a fixed $c<1$, and that
\begin{equation}\label{eq:wM}
           \E M(S)\ll1,\qquad
                \E M(S)\log S\ll\log Z .
\end{equation}
In particular it may include coprimality to a fixed
integer.

\begin{lem}\label{lem:centre}
If $|\log(Y/X)|\ll\ell$, $1\le u\le2$, $j\in\{0,1\}$
and $|G|\le1$, then, uniformly,
\begin{multline}\label{eq:centre}
   \frac1Y\sum_{Y<m\le uY}w(m)M(m)\lambda(m)^j
                            G(m_{\le Z},m^+)\\
          =\ind_{j=0} C_w(u-1)\E[M(S)G(S,H)]+o(1),
                      \qquad H\sim\nu_X
\end{multline}
where $S,H$ are independent.
\end{lem}

\begin{proof}
\subsect{First keep only the small part}
For fixed $\epsilon>0$ and $\epsilon\log W\le\log V\le2L$
we claim that for $|F|\le1$,
\begin{equation}\label{eq:localmean}
   \frac1V\sum_{V<m\le uV}w(m)M(m)\lambda(m)^j F(m_{\le Z})
    =\ind_{j=0} C_w(u-1)\E[M(S)F(S)]+o(1).
\end{equation}
We include the proof since a fixed logarithmic loss
against a function of $\log W/\log Z$ could be too large.

The summatory function of $a_\K$ up to $t$ is
$C_{a_\K}t+O_\K(\sqrt t\log(2t))$, by removing
integer multiples from the ideal count. That of
$a_\K\lambda$ is $O_{\K,N}(t(\log(2t))^{-N})$ for
every fixed $N$. Indeed the Dirichlet series differs
from $1/(\zeta(s)L(s,\chi))$ by a factor absolutely
convergent at $3/4$, by matching the first terms at
good primes. For the reciprocal use the fixed-character
prime number theorem in M\"obius form for $\mu$ and
$\mu\chi$ and split their convolution at $\sqrt t$.
The same estimates with the changed constant hold
for $w$ by modification at a fixed set of primes.

Above $B_0=\low$ we can ignore repetitions at cost
$o(1)$ in \eqref{eq:localmean}. Indeed
$w(mp^i)\le2w(m)$ at good primes, so use the
summatory bound and $L^{C_9}\sum_{p>B_0}p^{-2}=o(1)$.
Use \eqref{eq:expansion} for $B_0<p\le Z$, recording
presence, with $\vartheta=\log W/\log Z$.
A prescribed set has product $d\le W^{o(1)}$.
Its coefficient, a function of the part up to $B_0$,
has modulus at most $2^{\omega_0(d)}$, where
$\omega_0$ counts distinct prime factors. The same
bounds with a fixed base in place of two apply to
the positive expansion of $\cM-1$.
We evaluate both expansions by convolution.

For each term use the common Dirichlet series of
$a_\K(m)\lambda(m)^j$, multiplying by the necessary
correction series at primes up to $B_0$ and at
prescribed upper primes. The first correction can
include arbitrary linked coefficients of the low
integers. At $\sigma=1-\ell^4/\log W$ and at one,
the reciprocal of each local factor of the common
series has absolutely summed coefficients of cost
$1+O(p^{-\sigma})$ at $\sigma$, and $1+O(1/p)$ at
one. Indeed the factor at a split prime is
$(1+x)/(1-x)$, $x=(-1)^j p^{-s}$, at an inert
prime it is one, and at a ramified prime $1+x$.
The new low series is bounded absolutely by its
coefficient bound times the unweighted product for
$w$. The total low cost apart from the base to the
power $\omega_0(d)$ is $L^{O(1)}$, since
$B_0^{1-\sigma}=1+o(1)$. Each upper prime required
gives cost $O(p^{-\sigma})$. In total at one the
upper cost is $\ell^{O(1)}$ by the product of
$1+C_{10}/p$. At $\sigma$ one can first sum all
additional powers at each required prime, paying
$O(1)$ times $p^{-\sigma}$ there, and use
$d^{1-\sigma}=\exp(o(\ell^4))$.

The total harmonic norm of the corrections on indices
above $\sqrt V$ is therefore $O_N(L^{-N})$, by the
factor $V^{-(1-\sigma)/2}$. Below this cutoff apply
the two original summatory estimates at $V$ divided
by the index, using $\log V\gg_\epsilon L/\ell^4$.
For $j=0$ the main term is the model expectation
of the expanded test times $C_w(u-1)$, by evaluation
at one and division by each unrestricted factor.
For $j=1$ the result is $o(1)$. The positive error
$2M(\cM-1)$ uses the calculation with $j=0$ and
has mean $o(1)$ by \eqref{eq:wM} and \eqref{eq:major},
since its upper part is independent of the low weight
in the model. This proves \eqref{eq:localmean}.

\subsect{A residual sum without large primes}
We need the bounds
\begin{equation}\label{eq:roughbasic}
     \sum_{\substack{t<m\le2t\\P^-(m)>W}}w(m)\ll t/\log W
          \quad(t\ge W),\qquad
     \sum_{m\le t}\frac{w(m)M(m)}m\ll\log t
          \quad(t\ge W^\alpha)
\end{equation}
for fixed $\alpha>0$. For the first, insert
$\log m\ge\log t$, expand using exact prime powers
and sum over these powers first at a given cofactor.
Use $\sum_{p^i\le v}i(\log p)w(p^i)\ll v$ and the
cofactor harmonic product $O(\log t/\log W)$.
For the second bound sum over integers supported on
primes up to $t$. The unrestricted product is
$O(\log t)$ and the mean of $M$ in it is bounded
by \eqref{eq:wM}, since $t$ exceeds the primes
in the weight. The constant may be taken independent
of $\alpha$ for $X$ sufficiently large depending on it.

For fixed $0<\epsilon<1<D_1$ restrict
$\epsilon\log W\le\log V\le D_1\log W$ and put
\[
           J_1(V)=\sum_{\substack{b\le V\\P^-(b)>W}}
                                        \mu(b)w(b)/b .
\]
Under the extra restriction $P^+(m)\le W$ the
left side of \eqref{eq:localmean} equals
\begin{equation}\label{eq:residual}
       \ind_{j=0} C_w(u-1)\E[M(S)F(S)]J_1(V)+o(1).
\end{equation}
Expand the restriction by M\"obius inversion. The
number of terms per integer is at most $2^{D_1+2}$.
A repetition above $W$ costs $o(1)$ even after
separating the divisor $b$ and cofactor multiplicatively,
since $w(b)w(m/b)\le 2^{D_1+2}w(m)$ here.
Up to $b\le V^{1-\epsilon'}$, $0<\epsilon'<1/2$
fixed, apply \eqref{eq:localmean} at $V/b$.
The sum of $w(b)/b$ over these rough integers is
$O_{D_1}(1)$. For the other $b$, sum at each cofactor
$v\le 2V^{\epsilon'}$. By \eqref{eq:roughbasic} the
normalized cost is
\[
             \ll\frac1{\log W}\sum_{v\le2V^{\epsilon'}}
                            \frac{w(v)M(v)}v
             \ll_{D_1}\epsilon'+o(1).
\]
If $V/v<W$, count $b>1$ in $(W,2W]$ when
$2V/v>W$ and use zero otherwise.
Restoring the missing tail in $J_1(V)$ costs
$O_{D_1}(\epsilon'+1/\log W)$ by dyadic subdivision.
Let $\epsilon'\downarrow0$. The same subdivision gives
\begin{equation}\label{eq:jslow}
       |J_1(V)-J_1(V')|\ll (1+|\log(V/V')|)/\log W.
\end{equation}

\subsect{Fixing the large part}
Write $m=bv$, $b=m^+$. First keep
\begin{equation}\label{eq:centralb}
                       X/W^{D_1}\le b\le X/W^\epsilon .
\end{equation}
The normalized cost of dropping the rest, also with
$M$, is $O(\epsilon+1/D_1)+o(1)$. For
$v\le W^{2\epsilon}$ sum on $b$ using both bounds in
\eqref{eq:roughbasic}. For $v>W^{D_1/2}$ the part
$m_{\le Z}>W^{D_1/4}$ costs $o(1)$ by
\eqref{eq:localmean} and \eqref{eq:wM}.
In $Z<p\le W$ discard repetitions as before.
The sum of the logarithms of these divisors, with
weights $wM$ and divided by $Y$, is $O(\log W)$.
To see this extract $p$, use $w(pv')\le2w(v')$
and apply \eqref{eq:localmean} at $Y/p$, since $M$
is unchanged. Markov's inequality gives the claimed
bound, using $\log(Y/X)=O(\ell)=o(\log W)$.

For fixed $b$ in \eqref{eq:centralb} with $P^-(b)>W$
apply \eqref{eq:residual} at $Y/b$ to $F(s)=G(s,b)$,
with margins $\epsilon/2,2D_1$. The sum of $w(b)/b$
here is $O_{D_1}(1)$ by \eqref{eq:roughbasic}.
This proves the assertion for $j=1$. For $j=0$
replace $J_1(Y/b)$ by $J_1(X/b)$ using \eqref{eq:jslow}.
Every prime of $b$ is good, so $w(b)=a_\K(b)$
and $J_1$ is the same for the two weights. Apply
\eqref{eq:residual} also to the definition of $\nu_X$,
using $w=a_\K$, $M=F=1$ and the interval $(X,2X]$.
For each such $b$ we recover the same mass
$a_\K(b)J_1(X/b)/b$ up to errors whose absolute
sum is $o(1)$. Thus \eqref{eq:centre} follows on
\eqref{eq:centralb}. Let $\epsilon\downarrow0$ and
$D_1\to\infty$ to finish.
\end{proof}

We will use two types of coefficients of a single
integer. For any function $|A_1|\le1$ set
\begin{equation}\label{eq:coeff}
        f_1(m)=\lambda(m)A_1(m^+)
        \qquad\text{or}\qquad
        f_1(m)=A_1(m^+)-\mix{A_1}.
\end{equation}
The lemma gives mean $o(1)$ for either type with
$wM$ times an arbitrary bounded function of $m_{\le Z}$,
uniformly under the hypotheses of the lemma.

%% file: density.tex
\section{Angular densities with complete lists}\label{sec:density}

The next three sections concern ideals in a fixed
quadratic field. The desired cancellation will be
on an interval of order $X$ angular frequencies at
norm of order $X L^\beta$. The number of ideals
per angular interval of length $1/X$ is then only
a power of $L$ on average. We begin with a variance
estimate for a list of small prime ideal factors.
This estimate also applies after making the primes
in some intervals more or less frequent.

\subsect{Weights on counts}
Fix a finite family of disjoint ranges $\cB_i$ of
good split primes specified by
\[
  C_i L^{a_i}<\log p\le C'_i L^{b_i},\quad
      0<a_i<b_i<1,\quad C_i,C'_i>0,
   \qquad s_i=b_i-a_i.
\]
We allow the empty family. Let $j_i(m)$ count the
distinct primes in $\cB_i$ dividing $m$, and put
\[
        x_i=\sum_{p\in\cB_i}\frac2{p+1}=s_i\ell+O(1).
\]
For fixed $u_i>0$ define
\begin{align}
  D(m)&=\prod_i e^{(1-u_i)x_i}u_i^{j_i(m)}
                      \ind_{|j_i(m)-u_ix_i|\le\ell^{2/3}},\label{eq:D}\\
  \rate(u)&=1-u+u\log u,\qquad d_*=\sum_i s_i\rate(u_i).\label{eq:Dcost}
\end{align}
One can omit a count restriction when $u_i=1$.
Write $D(\ra)=D(\Nm\ra)$ on ideals. In the independent
local law of a primitive column, and also in the ideal
law without a primitivity restriction,
\begin{equation}\label{eq:Dmoment}
        \E D=1+o(1),\qquad \max D\le L^{d_*+o(1)},
                 \qquad \E D^2\le L^{d_*+o(1)} .
\end{equation}
Indeed, without the count cutoffs the product for the
first moment has logarithm $O(\sum_{p\in\cup\cB_i}1/p^2)$
by \eqref{eq:column}. The weighted probabilities of
activation, after normalization, are $2u_i/p+O(1/p^2)$.
The variances of the counts are $O(\ell)$, so the
cutoffs remove $o(1)$ of the mass. Substitution of
the permitted counts gives the maximum. These estimates
hold also for \eqref{eq:wn}, and \eqref{eq:wM} follows
for $D$ by summing $O((\log p)/p)$ in the law before
the cutoffs.

\subsect{Angles and records on ideals}
Let $D_\K$ be the field discriminant. For an element
$\alpha$ of positive norm put
\[
 \ang(\alpha)=
 \begin{cases}
  \arg\alpha &\text{in imaginary signature},\\
  \tfrac12\log(\alpha/\bar\alpha)&\text{in real signature}.
 \end{cases}
\]
Use totally positive generators and units in real
signature. Let $P_m$ be the angular period of the units
congruent to one modulo $m\OO$, with $\OO$ the ring of
integers of $\K$. For the trivial unit group in imaginary
signature take $2\pi$. Write $\e(t)=\exp(2\pi\ii t)$
and extend $\e(\ang(\alpha)/P_1)$ from narrow principal
ideals to a character $\omega$ on fractional ideals,
by taking roots in the circle. Write
$\omega(\ra)=\e(\theta_\ra)$.

Let $\cL_Z(\ra)$ record all prime ideal factors over
$p\le Z$ with exponents. We use \eqref{eq:expansion}
above $B_0=\low$, with $\vartheta=\log W/\log Z$.
There we record only presence and orientation on
primitive ideals, recording a single copy even in
case of higher valuation. For $|F|\le1$ on the lists
let $F^\#$ denote this expansion with the smaller
prime factors unchanged. Call $G$ admissible here
if it is a product of a fixed number of these
expansions or their conjugates, including an empty
product. We also allow linear combinations of
$X^{o(1)}$ such products with coefficients depending
on $\cL_{B_0}$ whose sum of absolute values is
at most one at each initial list. The tests in the
products can themselves be chosen using the initial
list.

For a nonnegative smooth compactly supported function
$\kappa$ on $\R$ of integral one let $\kappa_X$
be the periodization of $X\kappa(X\cdot)$ on
$\T=\R/\Z$.

\begin{lem}\label{lem:density}
Let $1\le H\le\exp(\ell^4)$ and $Y=XH$. Sum over
primitive ideals in one narrow class with $\Nm\ra/Y$
in an interval $\cI$ in a fixed compact subset of
$(0,\infty)$. For every admissible $G$ and
$0<\epsilon<1$,
\begin{equation}\label{eq:density}
 \int_\T\left|\frac1Y\sum_\ra D(\ra)G(\ra)
                  \{\kappa_X(\theta-\theta_\ra)-1\}\right|^2
                      \dd\theta
    \ll_\epsilon H^{-1+\epsilon}+H^{-1}L^{d_*+o(1)}.
\end{equation}
For $D=1$ the second term may be taken to be $O(1/H)$.
\end{lem}

\begin{proof}
\subsect{Two labels at a given determinant}
Multiply by a fixed integral ideal $\rb$ of the inverse
narrow class. A generator of $\rb\ra$ in one period
runs through primitive vectors $v$ of the lattice $\rb$,
since integer divisibility of $v$ in this lattice is
integer divisibility of $\ra$. The form
$Q(v)=\Nm v/\Nm\rb$ is integral of discriminant $D_\K$.
The normalized angle of $v$ differs from $\theta_\ra$
by a constant. At a prime $p$ use the label of $v$
given by the factors of $(v)/\rb$ above $p$.
It is unchanged by local scalar units, and its truncation
at depth $j$ is read modulo $p^j$ in the lattice.
These facts follow also by trivializing the ideal over
$\Z_p$. Let $m_p$ denote the label law of a uniform
primitive column. The valuation tail at $j$ is $O(p^{-j})$
by the two factors at a split prime, absence at an
inert prime and the bound one on the exponent at a
ramified prime.

At determinant $h\ne0$ take the local matrices of
\eqref{eq:box} and keep the second column primitive,
without renormalizing. The measure on the two labels
is $M_{p,j}$ with $j=v_p(h)$, since multiplication of
the second vector by a unit leaves its label unchanged.
It has mass one for $j=0$ and $1-1/p$ otherwise.
Both normalized marginals are $m_p$ by transitivity.
For $D_{p,j}=M_{p,j}-M_{p,j-1}$ we have
\begin{equation}\label{eq:diff}
     \|D_{p,1}\|_{\TV}\ll1/p,\qquad
     \|D_{p,j}\|_{\TV}\ll p^{1-j}\quad(j\ge2).
\end{equation}
For the first bound separate the pair of empty labels
and use both marginals. For the second, couple
$p^j z_1+uv$ and $p^{j-1}z_1+uv$ in the notation
of Section~\ref{sec:matrices}. Both require $u$ a unit.
The labels agree up to depth $j-1$, so apply the
marginal tail bound.

For any finite prime set $\cP$, let $M(h)$ be the
product of these measures there, and for $d$ supported
on $\cP$ take $D_d$ to be the tensor product of
$D_{p,j}$ at $p^j\parallel d$ and $M_{p,0}$ elsewhere
in the set. Then
\[
 M(h)=\sum_{d\mid |h|}D_d,\qquad
 \sum_d\|D_d\|_{\TV}d^{-\epsilon}\ll_\epsilon1
\]
where the sums use only supported $d$. The second
bound follows by multiplying $1+O_\epsilon(p^{-1-\epsilon})$
from \eqref{eq:diff}. Also
\[
       M_*=\sum_d D_d/d
           =\prod_{p\in\cP}(1-p^{-2})
                       \bigotimes_{p\in\cP}(m_p\otimes m_p).
\]
Indeed independent uniform $h,u$ over $\Z_p$ make
$hz_1+uv$ a uniform unrestricted second vector before
the primitivity test. Thus for $J_2$ of bounded
$C^1$ norm on a fixed compact support,
\begin{equation}\label{eq:avgdet}
   \left\|\frac1H\sum_{h\ne0}J_2(h/H)M(h)
                          -\left(\int_\R J_2\right)M_*\right\|_{\TV}
                            \ll_\epsilon H^{-1+\epsilon}.
\end{equation}
The error on multiples of $d$ omitting zero is
$O(\min(1/H,1/d))$ by the Riemann sum estimate.

\subsect{The variance constant}
In lattice coordinates the area element is
$C_0\dd Q\dd\theta$ with $C_0=P_1/\sqrt{|D_\K|}$.
For two close angles the determinant is, up to orientation,
\[
     \frac{2\sqrt{Q(v)Q(w)}}{\sqrt{|D_\K|}}\,
                         S(P_1(\theta_w-\theta_v)),
\]
where $S$ denotes the sine or hyperbolic sine respectively.
Both formulas follow from polar or hyperbolic coordinates
and the covolume $\Nm\rb\sqrt{|D_\K|}/2$ in the complex
plane, twice this in the two real embeddings.
Use one period for $v$ and the unique nearby lift of
$w$ on the angular support. Unit changes leave the
labels unchanged.

With $K_0(t)=\int\kappa(u)\kappa(u+t)\dd u$, the
uncentred second moment has kernel
$XK_0(X(\theta_w-\theta_v))$ after lifting.
Coincident rays give the same ideal by primitivity.
Their normalized cost is $O(H^{-1}L^{d_*+o(1)})$,
by \eqref{eq:Dmoment} and the bounded moments of
$\cM$ from \eqref{eq:major}, on disjoint ranges.
For the remaining pairs $0<|h|\ll H$.
At prescribed determinant the measure in \eqref{eq:box}
is $\zeta(2)^{-1}\dd v\dd w$ disintegrated with
respect to the determinant, times its local law.
Eliminating one coordinate gives exactly the pivot
denominator in that formula. Put $Q(v)=Yt$, $Q(w)=Yt'$.
The absolute derivative of the determinant in $\theta_w$
is $2C_0Y\sqrt{tt'}(1+O(X^{-2}))$ and the argument of
$K_0$ is, up to sign, $(h/H)/(2C_0\sqrt{tt'})+O(X^{-2})$.

Write $B_2=DG$. We obtain for the off-diagonal part
of the uncentred second moment
\begin{equation}\label{eq:pairsdensity}
 \frac1{\zeta(2)H}\sum_{h\ne0}J_2(h/H)
                  \int B_2\otimes\bar B_2\dd M(h)
                  +O(\exp(-2\ell^4)),
\end{equation}
where
\[
 J_2(v)=\frac{C_0}2\int_{\cI^2}
       K_0\left(\frac{v}{2C_0\sqrt{tt'}}\right)
                    \frac{\dd t\dd t'}{\sqrt{tt'}} .
\]
Here take all $p\le Z$ for the moment. The second row
of \eqref{eq:prec} applies to the expanded tests, with
all prime divisors of $h$ forced for primitivity.
The kernel after removal of the factor $X$ has bounded
first derivatives in the scaled coordinates by the
exact local inverse of $S$. The grid and expansion
errors are uniform in $h$, and only $O(H)$ determinants
occur before division by $H$. This is where we need
the precision for the expansions themselves.
The normalized first moment is
\[
         \frac{C_0|\cI|}{\zeta(2)}
                  \int B_2\dd\bigotimes_{p\le Z}m_p
                     +O(\exp(-2\ell^4))
\]
by the single-column count.

\subsect{Removing the large weights before averaging}
Before applying \eqref{eq:avgdet}, separate all primes
of the ranges $\cB_i$ and all $p>B_0$ from $\cP$.
They exceed every $|h|$ used in \eqref{eq:pairsdensity}.
On them the two marginal laws are the same as for
independent columns, and the total variation error at
each $p$ is $O(1/p^2)$. Indeed both labels being nonempty
has that cost under either law, by the distinct projective
directions, after which the marginals account for all
remaining possibilities. Couple the laws at these primes.
Even with $D$ on both columns and fixed powers of
$\cM$ the cost is $O(\exp(-3\ell^4))$, by Cauchy,
\eqref{eq:major}, the bound $D\le L^{O(1)}$ and the
lower endpoints of these prime ranges. The omitted
factors $1-p^{-2}$ have a smaller cost. Having made
this replacement, integrate the separated lists first.
The remaining function is bounded uniformly by
\eqref{eq:Dmoment} and \eqref{eq:major}. This is
valid for any dependence of the tests on the initial
labels within the stated bounds.

Apply \eqref{eq:avgdet} to the remaining primes.
Since $\int J_2=C_0^2|\cI|^2$ and
$\prod_{p\le Z}(1-p^{-2})=1/\zeta(2)+O(1/Z)$,
the main term is the square of the absolute first
moment to the required accuracy. Subtracting it gives
\eqref{eq:density}.
\end{proof}

\subsect{Positive estimates and approximation errors}
We specify the bounds used to pass from the expansion
back to the original test. On primitive ideals of norm
up to $2Y$ and any interval $\cJ$ of integers,
\begin{equation}\label{eq:ls}
 \sum_{j\in\cJ}\left|\sum_\ra c_\ra\omega^j(\ra)\right|^2
                 \ll (Y+|\cJ|)\sum_\ra|c_\ra|^2.
\end{equation}
This is \cite[(10.5)]{Roots}, the additive large sieve
on each of the fixed lattices, with spacing $\gg1/Y$
by the determinant. For $X^{4/5}\le Y\le X\exp(\ell^4)$
and norms in a compact multiple of $Y$, for fixed
$A_2$ and $|c_\ra|\le D(\ra)\cM(\ra)^{A_2}$ we have
\begin{equation}\label{eq:meanpos}
 \sum_{j\in\cJ}\left|\sum_\ra c_\ra\omega^j(\ra)\right|^2
            \ll Y^2+XYL^{d_*+o(1)}
                \qquad(|\cJ|\ll X).
\end{equation}
Here $\cM(\ra)$ uses the upper list of $\ra$.
Indeed $\sum D^i\cM^{2A_2}\ll Y L^{(i-1)d_*+o(1)}$
for $i=1,2$, with $O(Y)$ for $i=1$, by the disjoint
prime ranges, \eqref{eq:major} and \eqref{eq:Dmoment}.
Use \eqref{eq:ls} for $Y\le X$. For $Y>X$, translate
the frequency interval by a phase and choose $\kappa$
supported sufficiently close to zero that
$|\int\kappa(t)\e(-ut)\dd t|$ is bounded below for
the resulting $j/X$. By Parseval we may count pairs
of angles within $O(1/X)$ with absolute coefficients
and a factor $O(X)$. The diagonal gives the second
term of \eqref{eq:meanpos}. Per nonzero determinant
the weighted count is $O(Y)$, using
Lemma~\ref{lem:compare} for products of the positive
expansions as in \eqref{eq:pairsdensity}.
Indeed all primes in $D$ exceed the determinant in
absolute value for large $X$, and the two laws there
can be replaced by independent ones as above. Sum
over the $O(Y/X)$ determinants. This proof works
for any translated interval.

For $Y\asymp XL^\beta$ and $\beta>d_*$, the right
side of \eqref{eq:meanpos} improves to $o(Y^2)$
in each of the following uses.
\begin{itemize}
\item Include a factor $F-F^\#$ for a bounded list test.
For the off-diagonal count the extra cost is $o(Y)$
per determinant, by \eqref{eq:major} applied to the
positive expansion and by the negligible probability
of a repetition above $B_0$. For instance on such
a repetition use Cauchy with the moments of $\cM$
under the two $D$ weights and the sum of the individual
$p^2$ tests. The diagonal is already $o(Y^2)$.
\item Restrict the norm to end intervals of relative
length $o(1)$. Their volumes in the off-diagonal
count are $o(Y)$ by the continuous density.
\item Require absence of all split prime ideal factors
in any one of the three intervals of logarithms
\begin{equation}\label{eq:remove}
  (\ell^{3/10},\ell^{6/10}],\qquad
  (\ell^2,\ell^3],\qquad
  (\log Z,\sqrt{\log Z\log W}].
\end{equation}
One may instead require a repeated prime in one
of them. These ranges are disjoint from the $\cB_i$
and each has divergent harmonic mass by the prime
number theorem and \eqref{eq:scales}. In the first
column the marginal probability of absence tends to
zero. At primes dividing the determinant we can drop
second primitivity for this upper bound. Repetitions
cost $o(1)$ by summing $O(1/p^2)$.
The third range uses \eqref{eq:compare} up to
$\exp(\sqrt{\log Z\log W})=X^{o(1)}$. If powers
of $\cM$ also occur, first use Cauchy with their
moments, keeping $D$ on each column in the measure.
\end{itemize}
In the third item one may work on intervals with the
stated endpoints even when $Z$ changes with $X$.
In particular the estimates use no bound of the form
$L^{d_*}$ against the probability of missing the first
range.

%% file: duality.tex
\section{A prime sum depending on its cofactor}\label{sec:duality}

The small prime test is arbitrary. In particular removing
one prime need not leave the same test for different
choices of the removed prime. We give the estimate that
allows the polynomial on the primes to vary with the
remaining ideal.

Take $V\asymp XL^\beta$, $\beta>d_*$, and partition
each of the ranges \eqref{eq:remove} in logarithms
into intervals of length $\ell^{-10}$, shortening the
last if needed. A slice at $P'$ consists of prime ideals
$\pi$ of split prime norm in such an interval starting
at $\log P'$. For a slice of the first or second range
put $V'=V/P'$. For every $\pi$ let $u_{\pi,\rd}$ be
a test on the primitive ideal $\rd$, given by one
expansion $F^\#$ of Section~\ref{sec:density}, possibly
times a bounded factor of modulus at most one depending
on $\pi$ and the initial list of $\rd$. Use
\begin{align}
 S_{P'}(j)&=\sum_{V'<\Nm\rd\le uV'}^{\rm prim}
     D(\rd)c_\rd\omega^j(\rd)
                  \sum_\pi u_{\pi,\rd}\omega^j(\pi),
        \qquad 1\le u\le2,\quad |c_\rd|\le1,\label{eq:slice}\\
 A_{P'}(j)&=\frac1{V'}\sum_{V'/2<\Nm\rd\le4V'}^{\rm prim}
              D(\rd)\left|\sum_\pi u_{\pi,\rd}\omega^j(\pi)\right|^2 .
                                                        \label{eq:Aj}
\end{align}
The superscript refers to primitive ideals.
The tests in \eqref{eq:Aj} are defined throughout
the wider interval by the same functions on lists.

For a slice in the second range take an auxiliary slice
at $P_0$ in the first, and let
\[
       R(j)=\sum_{\pi_0}b_{\pi_0}\omega^j(\pi_0),\qquad
       |b_{\pi_0}|\le1,\qquad
           a=\left\lceil\frac{3\log P'}{2\log P_0}\right\rceil .
\]
For a slice in the first range use $a=0$, $R^a=1$
and $P_0^a=1$. Put $Y=V'P_0^a$ and $H=Y/X$.
In the first case of \eqref{eq:remove} the ratio
$H\asymp L^\beta/P'$ exceeds every fixed power of
$P'$ eventually. In the second it is $(P')^{1/2+o(1)}$.
In both cases $1\ll H\le\exp(\ell^4)$.

\begin{lem}\label{lem:matrix}
Let $G\subset[-C_{11}X,C_{11}X]\cap\Z$ with $C_{11}$
fixed. For fixed $\alpha>0$, if $A_{P'}(j)\le(P')^{2-2\alpha}$ for all
$j\in G$, then
\begin{equation}\label{eq:matrix}
       \|R^a S_{P'}\|_{\ell^2(G)}
          \le Y(P')^{1+o(1)}\big((P')^{-\alpha}+H^{-1/5}\big).
\end{equation}
\end{lem}

\begin{proof}
\subsect{A positive matrix}
Expand the power using ordered tuples of $\pi_0$ with
product $\rv$. For $a=0$ take the empty tuple. Its
norm lies in $[P_0^a,2P_0^a]$ since $a\ell^{-10}=o(1)$.
Consider all decompositions
\[
           \ry=\rv\rd,\qquad Y<\Nm\ry\le4Y,\qquad
                     \rd\ \text{primitive},
\]
counted with these tuples. This contains the range
of \eqref{eq:slice}, and implies
$V'/2<\Nm\rd\le4V'$. Write $\hs\kappa(t)=
\int_\R\kappa(x)\e(-tx)\dd x$ and choose $\kappa$
as before with $|\hs\kappa|$ bounded below on
$[-C_{11},C_{11}]$. Give each decomposition mass
\[
           \frac{D(\rd)}Y\kappa_X(\theta-\theta_\ry)
\]
in a density $\nu(\theta)$, and the same mass times
$\bar u_{\pi,\rd}u_{\pi',\rd}$ in entry $(\pi,\pi')$
of a positive semidefinite matrix $A(\theta)$.
Put $A_0=\int_\T A$. We claim
\begin{equation}\label{eq:nudensity}
      \|\nu\|_2\le(P')^{o(1)},\qquad
      \|(A-A_0)_{\pi,\pi'}\|_2
                     \le (P')^{o(1)}\cE,
\end{equation}
where $\cE=H^{-2/5}$ in the second range and
$\cE=(P')^{-A_3}$ for any fixed $A_3>0$ in the first.
For $a=0$, apply Lemma~\ref{lem:density} over the
finitely many narrow classes. The centred error is
$O(H^{-2/5}+H^{-1/2}L^{d_*/2+o(1)})$.
This is smaller than every fixed negative power of
$P'$ since $P'=L^{o(1)}$ and $\beta>d_*$.
The mean of $\nu$
is bounded by \eqref{eq:Dmoment} and the ideal count.

\subsect{The integer content of a product}
Suppose $a>0$. Write $\ry=(b)\ry_0$ with $\ry_0$
primitive. Multiplication by $\bar\rv$ and primitivity
of $\rd$ give $b\mid\Nm\rv$. We have
$\omega((b))=1$, $D(\rd)=D(\ry_0)$ and
$\cM(\rd)=\cM(\ry_0)$, since the auxiliary primes
are below $B_0$ and outside the count ranges.
Put $Y_b=Y/b^2$, $H_b=H/b^2$. If $k$ distinct
prime ideals of the auxiliary slice divide $\ry_0$,
there are at most $(2a+k)^a$ choices for the ordered
tuple, using also the prime divisors of $(b)$.
For fixed $b$ the choices and primitivity tests for
$\rd$ are read from the initial list of $\ry_0$,
as all changes are in the auxiliary slice.
The upper list of $\rd$ is unchanged. Before the
factor $D$, the coefficients for a density entry
therefore have modulus at most
$(2a+k)^a\cM(\ry_0)^2$.

On norms up to $4Y_b$ the sum of $e^{2k}\cM^4$
is $O(Y_b)$, by the positive divisor expansions on
disjoint ranges and the bounded harmonic mass of the
auxiliary slice. Since
$(2a+k)^{2a}\le e^k\exp(O(a\log(2a)))$, the sum of
squares of the coefficients, now including $D$, is
at most $Y_b(P')^{o(1)}$. Indeed $L^{O(1)}$ and
$\exp(O(a\log(2a)))$ are $(P')^{o(1)}$ in the
second range. For $k>\ell^6$ the bound improves to
$O(Y_b\exp(-\ell^6/2))$.

For arbitrary coefficients $c_{\ry_0}$ the density of
this group has $L^2$ norm at most
\[
       \ll \frac{\sqrt{Y_b+X}}Y
                        \left(\sum|c_{\ry_0}|^2\right)^{1/2}
\]
by \eqref{eq:ls} on successive blocks of $O(X)$
frequencies and the rapid decay of $\hs\kappa$.
Centring only decreases this norm. All $Y_b$ here
are $X^{1+o(1)}$. The sum of $1/b$ over admissible
$b$ is bounded, by the Euler product on the auxiliary
slice. This disposes of $k>\ell^6$ at negligible cost.
For $b>\sqrt H$ the cost is
\[
   \ll(P')^{o(1)}\sum_{\substack{b>\sqrt H\\ b\ {\rm admissible}}}
               \left(b^{-2}+1/(b\sqrt H)\right)
             \ll (P')^{o(1)}H^{-1/2}.
\]
For $b\le\sqrt H$ and $k\le\ell^6$ we have at most
$(P')^{o(1)}$ decompositions. After extracting
this bound the coefficients multiplying $D$ are
admissible in Lemma~\ref{lem:density}. Indeed each
tuple reconstructs the initial list for the residual
test, and the norm cut involves only $\ry$. Hence for
a centred entry the cost is at most
\[
   (P')^{o(1)}\sum_{b\le\sqrt H}
                        b^{-2} H_b^{-2/5}
                \ll(P')^{o(1)}H^{-2/5}.
\]
We have absorbed $L^{d_*/2+o(1)}$ into $(P')^{o(1)}$.
The same proof applies to $\nu$ after centring, and
its mean is $\ll C_{12}^a$ by counting the auxiliary
choices and summing $D$ over $\rd$. This proves
\eqref{eq:nudensity} in the second range. The power
$3/2$ in $P_0^a$ supplies a growing $H$ here. Merely
returning to length $V$ could leave a density error
too large for this range.

\subsect{Duality}
Let $\sum_{j\in G}|c_j|^2=1$ and form the vector
\[
           g_\pi(\theta)=\sum_{j\in G}c_j\omega^j(\pi)
                     \e(j\theta)/\hs\kappa(-j/X).
\]
We have $\int_\T|g|^2\ll P'$. Integration against
$\kappa_X(\theta-\theta_\ry)$ reproduces the phases
at $\pi\ry$. Expand $R^a$ and apply Cauchy over the
decompositions at fixed $\theta$, using $|c_\rd|\le1$
and $|b_{\pi_0}|\le1$. Enlarge the two positive sums
to the entire range of the density, retaining the
prime sum inside the square. We obtain
\begin{equation}\label{eq:nuA}
 \left|\sum_{j\in G} c_j R(j)^a S_{P'}(j)\right|
           \le Y\int_\T\sqrt{\nu(\theta)\,
                           g(\theta)^* A(\theta)g(\theta)}\dd\theta .
\end{equation}
For the constant matrix Parseval and the definition
of $G$ give
\[
    \int_\T g^* A_0g
     \ll \sum_{j\in G}|c_j|^2
             \frac{(\#\{\pi_0\})^a V'}Y A_{P'}(j)
               \le (P')^{2-2\alpha+o(1)}.
\]
Use Cauchy and $\int_\T\nu\le(P')^{o(1)}$.
For the remaining part, put
$E(\theta)=\|A(\theta)-A_0\|_{\HS}$, the Hilbert--Schmidt
norm. In the second range
$\|E\|_2\le(P')^{1+o(1)}H^{-2/5}$. Hence
\[
       \int_\T\sqrt{\nu E}\,|g|
          \le(\|\nu\|_2\|E\|_2)^{1/2}\|g\|_2
          \le (P')^{1+o(1)}H^{-1/5}.
\]
In the first range use $A_3>2\alpha$
in \eqref{eq:nudensity}. This proves \eqref{eq:matrix}
by duality.
\end{proof}

%% file: sectors.tex
\section{Cancellation on a pair of norms}\label{sec:sectors}

Take \eqref{eq:scales}, $K=L^\beta$, $\beta>d_*$,
$Y=XK$, and let
\begin{equation}\label{eq:W1}
         W_1(d)=D(d) f_1(d)\phi(d_{\le Z}),\qquad |\phi|\le1
\end{equation}
with either choice in \eqref{eq:coeff}. In the next
proposition $Q$ is one of the forms of
Section~\ref{sec:matrices}. Sum over pairs of primitive
vectors modulo simultaneous proper automorphisms, with
\[
         d=Q(v)>0,\quad e=Q(w)>0,\quad
                   M=[v,w]_Q>0,\quad k=\det(v,w)>0 .
\]

\begin{prop}\label{prop:pair}
Impose any fixed congruences on the pair invariant
under these automorphisms. For a fixed smooth $\Psi$
of compact support in $(0,\infty)^4$,
\begin{equation}\label{eq:pair}
       \sum_{v,w} W_1(d)\overline{W_1(e)}
              \Psi(d/Y,e/Y,M/Y,k/K)=o(KY)
\end{equation}
uniformly in the bounded tests in $W_1$. The tests
may even differ between the two columns.
\end{prop}

We first prove the angular estimate used in
\eqref{eq:pair}. Fix an integer $m\ge1$ and write
$g=P_m/P_1$. For $h=h_0+gj$, $0\le h_0<g$, take
\[
            \Psi_j=\Omega_{h_0}\chi_0\omega^j ,
\]
where $\Omega_{h_0}$ extends $\e(h_0\ang(\alpha)/P_m)$
from the narrow principal ray subgroup modulo $m\OO$
to ideals prime to $m$. Take $\Omega_0=1$, and let
$\chi_0$ be a narrow ray class character. Fix $h_0,\chi_0$
while summing in $j$. For any fixed $C_{13}$,
$V\asymp Y$ and $1\le u\le2$, we claim
\begin{equation}\label{eq:angle}
 \sum_{|j|\le C_{13}X}
   \left|\sum_{\substack{V<\Nm\ra\le uV\\(\Nm\ra,m)=1}}^{\rm prim}
                \Psi_j(\ra)W_1(\Nm\ra)\right|^2=o(V^2).
\end{equation}

\begin{proof}[Proof of \eqref{eq:angle}]
The term $(h,\chi_0)=(0,1)$ follows from
Lemma~\ref{lem:centre} with $w=a_\K$ and $M$ given
by $D$ times the coprimality condition. The small test
depends only on the norm. For all other frequencies
replace it by the expansion of Section~\ref{sec:density}
at cost $o(V)$ in Euclidean norm by \eqref{eq:meanpos}
and its approximation assertion. Write $F^\#$ for
this expansion, evaluated on ideals. Write
$f_1(t)=\lambda(t)^i A(t^+)$ with $i=0$ or $1$ and
$|A|\le2$, including the centring when $i=0$.

\subsect{Three factorizations}
For each of the ranges \eqref{eq:remove} separately,
use the slices of Section~\ref{sec:duality}. Let
$w_l(\rd)$ count distinct prime ideals of range $l$
dividing $\rd$. Use \eqref{eq:slice} with
\[
 c_\rd=\frac{(-1)^i\lambda(\Nm\rd)^i
                 A((\Nm\rd)^+)(\Omega_{h_0}\chi_0)(\rd)}
                    {1+w_l(\rd)}\,\ind_{(\Nm\rd,m)=1}
\]
and, with the factor at $\rd$ interpreted only on
ideals prime to $m$,
\[
 u_{\pi,\rd}=(\Omega_{h_0}\chi_0)(\pi)
 \begin{cases}
       F^\#(\pi\rd)\ind_{\pi\rd\ \mathrm{primitive}},
                                &l=1,2,\\
       F^\#(\rd),                &l=3.
 \end{cases}
\]
A bound two on $c_\rd$ instead of one costs a factor
two in Lemma~\ref{lem:matrix}. For $l=1,2$ the
primitivity test and the change in the initial list
use only $\pi$ and that list. Therefore these choices
are admissible in the lemma. For $l=3$ we use
\eqref{eq:slice} just as a formula. All three ranges
avoid the primes of $D$ and lie below $W$, so both
$D$ and the function of the large part have passed
to $\rd$ unchanged.

For each $l$ the inner sum of \eqref{eq:angle} now
equals $\sum_{P'} S_{P'}(j)$ up to $o(V)$ in Euclidean
norm, summed over all slices of that range.
Indeed, for primitive products with a factor in the
range, no repetition there and outside norm boundaries
of relative width $O(\ell^{-10})$, the sum over removals
reconstructs the coefficient exactly. This is the
identity of Ramar\'e. In changing the interval to
$V'<\Nm\rd\le uV'$ we used
$P'<\Nm\pi\le P'\exp(\ell^{-10})$.
Any remaining primitive products have coefficients
bounded by a constant times $D\cM$ because the
denominator is at least the number of different
removals. The errors just described are exactly the
three types covered after \eqref{eq:meanpos}.

In the last range nonprimitive products have the
form $(p)\rr$ with $\rr$ primitive, $p=\Nm\pi$,
at most two choices for a fixed $p,\rr$. Since
$\omega((p))=1$, apply \eqref{eq:ls} on $\rr$.
The coefficient bound is $O(D(\rr)\cM(\rr))$
since $p>Z$. By the second moment in
\eqref{eq:meanpos}'s proof, the total cost in norm is
\[
          \ll L^{d_*/2+o(1)}
             \sum_p(V/p^2+\sqrt{XV}/p)=o(V)
\]
using $\beta>d_*$. All errors have been paid on
whole ranges before the choice of frequencies.

\subsect{Exceptional sets}
We give the analytic inputs in their required ranges.
By \cite[Lemma 10.3]{Roots} there is $\alpha_0>0$
depending only on the field such that on a subset
$\cJ\subset[-V,V]\cap\Z$ of size at most $V^{\alpha_0}$
one has
\begin{equation}\label{eq:sparse}
       \sum_{j\in\cJ}\left|\sum_\rd a_\rd\omega^j(\rd)\right|^2
                      \ll V'\sum_\rd|a_\rd|^2
\end{equation}
for norms in $(V',2V']$ with $V^{9/10}\le V'\le V$.
By \cite[Lemma 10.4]{Roots}, for $(h,\chi_0)\ne(0,1)$
and $|j|\le C_{13}X$, the sum of $\Psi_j(\pi)$ on
any slice of the third range is $O_N(P'L^{-N})$ for
every fixed $N$. The cited estimate admits
$\log P'\ge L/\ell^{12}$, $2P'\le4X$, fixed $m$
and $|h|\ll_m X$. Finally for any
$R(j)=\sum_\pi b_\pi\omega^j(\pi)$ on a slice at
$P'$, $|b_\pi|\le1$, and integer $a\ge1$ with
$(P')^a\ge V$, we have
\begin{equation}\label{eq:highmoment}
     \sum_{|j|\le V}|R(j)|^{2a}
        \ll (P')^{2a}\exp(O(a\log(2a)))
                               (1+a\log(2P'))^2
\end{equation}
by \cite[(11.2)]{Roots} with residual ideal one.

The same sets of exceptional frequencies can be
used for our cofactor-dependent sums, by the inequality
\begin{equation}\label{eq:jensen}
   \sum_{j\in G}A_{P'}(j)^a|B(j)|^2
     \le C_{14}^a\sup_R\sum_{j\in G}|R(j)^a B(j)|^2
\end{equation}
for each of the first two ranges, any positive integer
$a$ and arbitrary $B$. Divide $u_{\pi,\rd}$ by
$\cM(\rd)$ and give $\rd$ mass
$D(\rd)\cM(\rd)^2/V'$ in \eqref{eq:Aj}.
The total mass is bounded by the positive estimates
of Section~\ref{sec:density}, which apply also when
$V'<X$. Apply Jensen to its normalization and sum
in $j$ before taking the supremum. The polynomial
on the right is the same at every frequency in $G$.

Fix $0<\xi<\min(1/40,\alpha_0/8)$.
If $A_{P'}(j)\le(P')^{2-2\xi}$ on all first-range
slices, use that range and Lemma~\ref{lem:matrix}
with $a=0$. On this set the cost per slice in norm
is at most $V(P')^{-\xi+o(1)}$. There are only
$\ell^{O(1)}$ slices.

If the test failed on a first-range slice at $P_0$
but $A_{P'}(j)\le(P')^{2-6\xi}$ throughout the second
range, use the second factorization. For each pair
of slices apply \eqref{eq:jensen} to the failed
slice with $B=S_{P'}$ and
$a=\lceil 3\log P'/(2\log P_0)\rceil$. Then
\eqref{eq:matrix} bounds the norm for this pair by
\[
 C_{14}^{a/2}P_0^{-a(1-\xi)} V'P_0^a(P')^{1+o(1)}
             \big((P')^{-3\xi}+H^{-1/5}\big)
                       \le V(P')^{-3\xi/2+o(1)}.
\]
We used $3\xi<1/10$ and $P_0^a=(P')^{3/2+o(1)}$.
Summing costs $o(V)$.

For failure on a second-range slice take
$B=1$ in \eqref{eq:jensen},
$a=\lceil\log V/\log P'\rceil$, and apply
\eqref{eq:highmoment}. Since $a\log(2a)=o(\log V)$
and $|j|\le C_{13}X\le V$ for large $X$, at most
$V^{6\xi+o(1)}$ frequencies remain, even summed
over those slices. Use the third range on this set.
The prime factor now separates exactly. The other
factor has norm $\ll V'L^{O(1)}$ by \eqref{eq:sparse}
and the coefficient second moment, since
$V^{9/10}\le V/P'\le V$. The bound for the prime sum
pays for all $O(L\ell^{10})$ slices. These alternatives
cover every nonprincipal frequency, proving
\eqref{eq:angle}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pair}]
\subsect{From ideals to elements}
We follow \cite[Section 9]{Bands}, specifying how
the lists are carried along. For primitive elements
$\alpha\in\OO$ in one residue modulo $m\OO$, in a
period $P_m$ with the sign convention above and
$V<\Nm\alpha\le uV$, we have
\begin{equation}\label{eq:elements}
     \sum_{|h|\le C_{15}X}\left|\sum_\alpha W_1(\Nm\alpha)
                         \e(h\ang(\alpha)/P_m)\right|^2=o(V^2).
\end{equation}
Factor $(\alpha)=\rb\ra$ with $\rb$ the part above
primes of $m$, $d_0=\Nm\rb$. Both factors are primitive.
For fixed $\rb$ and one narrow ray class of $\ra$,
the sum over generators of the phases is
$\Omega_{h_0}(\ra)\omega^j(\ra)$ times a bounded
constant depending on the frequency and the class.
Indeed multiplication by a totally positive ray
generator induces a bijection even for a nonunit
residue of $\alpha$. Expand the constants in the
finitely many ray characters $\chi_0$ and use their
bounds before summing the squares. The factor $d_0$
is supported on primes of $m$, so it changes the
small test and possibly a fixed sign, leaving $D$
and the large part unchanged. For fixed $d_0$ apply
\eqref{eq:angle} at $V/d_0$.

For $R'<d_0\le X^{1/20}$ use \eqref{eq:meanpos}
on each frequency block of $O(X)$ terms, after
separating the $g$ residue classes of $h$. The total
cost in norm is
\[
  \ll_m \sum_{\rb:\,d_0>R'}
          (V/d_0+\sqrt{XV/d_0}\,L^{d_*/2+o(1)})
       \ll_m V((R')^{-1/2}+L^{(d_*-\beta)/2+o(1)}).
\]
Here $\sum_\rb d_0^{-1/2}$ converges on these primes.
For $d_0>X^{1/20}$ use \eqref{eq:ls} and the maximum
of $D$, absorbing any fixed power of $L$ by
$\sum_\rb d_0^{-1/4}<\infty$ and the cutoff.
Taking $R'\to\infty$ proves \eqref{eq:elements}.
The same argument with \eqref{eq:meanpos} throughout
gives $O(V^2)$ on each translated block of $O(X)$
frequencies.

\subsect{A small angular difference}
In fixed coordinates with $Q=[a,b,c]$, $a>0$, set
\[
            z_v=a v_1+\tfrac12(b+\sqrt\Delta)v_2,\qquad
                   \Nm z_v=a d .
\]
This lattice has fixed index in $\OO$. Primitivity
of $v$ implies that the integer content of $z_v$
divides that index, by the adjugate matrix. After
fixing and dividing out the content, the lattice,
residue and primitivity conditions at primes of the
index are fixed congruences. At other primes it
suffices to require the resulting element primitive.
A fixed rational factor changing the norm changes
only a sign and the small test on its allowed
residues. Enlarge $m$ to encode the conditions
on both columns. The indicated units of period $P_m$
give a subgroup of fixed index in the proper
automorphisms, as in \cite[Section 3]{Roots}. Account
for this index when counting. In real signature
the two elements are on the same component by
$M>0$ and can be negated together.

The conjugates of $\bar z_v z_w$ are
$a(M\pm k\sqrt\Delta)/2$. On the stated ranges,
\[
   \frac M Y=2\sqrt{de}/Y+O_Q(X^{-2}),\qquad
   \ang(z_w)-\ang(z_v)=\frac{\sqrt{|\Delta|}\,k}{2\sqrt{de}}
                                     +O_Q(X^{-3})
\]
with a small positive difference. Given the two
separate representatives modulo units, a difference
in the required small interval modulo $P_m$ determines
a unique relative return and hence a simultaneous
orbit. Use a smooth test of $d/Y,e/Y$ and the angular
gap times $X$, vanishing near nonpositive gaps.
Replacing by these leading expressions costs $o(KY)$
since the positive bound per determinant is $O(Y)$
by \eqref{eq:box}, Lemma~\ref{lem:compare} and
\eqref{eq:Dmoment} on the two columns.
Approximate the two norm variables on a fixed fine
rectangular mesh at arbitrarily small cost divided
by $KY$, by the same bound.

For each resulting smooth gap function, periodization
gives Fourier coefficients
$O_N(X^{-1}(1+|h|/X)^{-N})$ for each fixed $N$.
Up to $C_{15}X$ use \eqref{eq:elements} on each
residue and norm interval, with Cauchy. The cost
is $o(Y^2/X)$. On subsequent blocks of $O(X)$
frequencies use the translated $O(Y^2)$ estimate
for the squared norms. Let $C_{15}\to\infty$ and
then let the mesh tend to zero. Since $Y^2/X=KY$,
this proves \eqref{eq:pair}.
\end{proof}

%% file: progressions.tex
\section{Progressions through roots of the quadratic}\label{sec:progressions}

We turn to $r\mid P(n)$. The estimate we prove here
allows both a function of the two small parts and
an arbitrary coefficient on each progression through
a root. We specify the order of the choices. In particular
the function of the small parts is common to the roots.

Keep \eqref{eq:scales}, \eqref{eq:D} and \eqref{eq:Dcost}.
Choose $0<\gamma<a<c<1$ so all the count ranges
have logarithms in $[L^a,L^c]$. Define the piecewise
constant function $u(t)$ to be $u_i$ on $(a_i,b_i)$
and one outside the intervals. Put
\begin{equation}\label{eq:N}
        N(t)=(\log4)\int_{\max(t,\gamma)}^1 u(s)\dd s
                        \qquad(0\le t\le1).
\end{equation}
Use $K=L^\beta$, $Y=XK$, $Y_0=X/K$.
On the same ranges, possibly with other intensities
$v_i>0$, let $D_r$ be the weight \eqref{eq:D} with
$v_i$ in place of $u_i$. We can add ranges with
intensity one on either side. Use one of the following
weights on $r$.
\begin{itemize}
\item Take $V_0=D_r$ and $b_*=\sum_i s_i\rate(v_i)$.
\item Put $H_s=\delta L^\eta$, $0<\eta<1$, and require
each range in logarithms to be wholly below $H_s$ or
wholly above it. Let $\cI_s$ index the ranges below
$H_s$. Use
\begin{align}
  C_X &=H_s\exp\left(-\sum_{i\in\cI_s}x_i\right),\nonumber\\
  V_0(r)&=C_X D_r(r)
     \ind_{p\nmid r\ \text{for all }p\le e^{H_s},\ p\notin\cup_i\cB_i},
       \quad
  b_*=\sum_i s_i\rate(v_i)+\eta-\sum_{i\in\cI_s}s_i .
                                                     \label{eq:V}
\end{align}
\end{itemize}
In particular $\max V_0\le L^{b_*+o(1)}$.
The inequalities we need are
\begin{equation}\label{eq:rootcond}
     d_*<\beta,\qquad N(0)>1+\beta+b_*,
              \qquad N(t)+t>1\quad(0\le t<1).
\end{equation}
The first pays for the diagonal. The second ensures
enough assignments of primes to average a weight on
the common modulus. The last controls coincidences
of logarithms when only small primes change.

\begin{thm}\label{th:roots}
Assume \eqref{eq:rootcond}. Let $F$ be smooth and
compactly supported in $(0,\infty)^2$, and $l$ a
fixed periodic function of three integer arguments.
With $d=P(n)/r$, and $f_1$ either coefficient in
\eqref{eq:coeff}, for $|\Phi|\le1$ one has
\begin{multline}\label{eq:root}
 \sum_r V_0(r)
 \sum_{\substack{z_1\bmod r\\ P(z_1)\equiv0\bmod r}}
   \max_{\cJ\subset[X,2X]}
   \left|\sum_{\substack{n\in\cJ\\n\equiv z_1\bmod r}}
        F(n/X,r/Y_0)\,l(n,r,d)\,D(d)\right.\\[-2pt]
 \left.{}\hspace{58mm}\cdot f_1(d)\Phi(d_{\le Z},r_{\le Z})
                           \right|=o(X)
\end{multline}
uniformly in $\Phi$ and $A_1$. The maximum is over
intervals. Fixed positive bounds on $r/Y_0$ may also
be imposed in the outer sum. For the signed coefficient
$\lambda(d) A_1(d^+)$ one may replace $\lambda$ by $\mu$.
\end{thm}

For instance with $D=V_0=1$ the result holds for
$0<\beta<\log4-1$, by taking $\gamma$ small.
The first coefficient with $A_1=1$ then gives a
sum of absolute biases $o(X)$ over the two lists
for the sign of $P(n)$, with smooth weights. Take
the phase of the bias as the test and leave $\lambda(r)$
outside the progression. Without the list test,
the corresponding estimates for fixed periodic
weights and one range of counts are in
\cite[Theorem 1.4]{Roots} and \cite[Proposition 7.1]{Bands}.

\subsect{Positive counts}
On fixed positive compact ranges for $n/X,r/Y_0$,
for any interval $\cJ$ of arguments, we have
\begin{align}
  \sum_{r\asymp Y_0} V_0(r)\rho(r)&\ll Y_0,\label{eq:mroot}\\
  \sum_{r\asymp Y_0}\sum_{\substack{n\in\cJ\\r\mid P(n)}}
           V_0(r)D(d)&\ll |\cJ|+O_N(X L^{-N}).\label{eq:positive}
\end{align}
For the full range the same sum with $D(d)^2$ is
$O(X L^{d_*+o(1)})$. For $n'=n+kr$ on another
such compact, $0<k\ll K$, and $e=P(n')/r$ the sum
with $D(d)D(e)$ is $O(X)$ per $k$. All these estimates
hold also with $V_0$ replaced by one.

Indeed the basis \eqref{eq:basis} gives the directions
$v,z_1,v+kz_1$ for $d,Ar,e$. At the primes of the
count ranges these are distinct modulo $p$ for large
$X$. Their local lists have within $O(1/p^2)$
the product of their marginal laws, since intersections
of any two activations have that cost. The total
error is negligible even after multiplication by fixed
powers of $L$, and \eqref{eq:Dmoment} applies to each
column. In \eqref{eq:V} the absence outside the ranges
has probability $O_P(1/C_X)$ by Mertens' theorem
at the good primes. Now \eqref{eq:positive} and its
variants follow from Lemma~\ref{lem:compare} and
\eqref{eq:vol}, and \eqref{eq:mroot} follows by
taking an interval of length $X$ with $\gg K$
representatives per root and dropping the $D$ weight.
For $\mu$ in \eqref{eq:root}, include squarefreeness
up to $Z$ in the test. The remaining squares cost
$o(X)$ by \eqref{eq:div}--\eqref{eq:square}.

\subsect{Rounding the endpoints}
Use a fixed mesh of step $\epsilon X$ on $[X,2X]$.
For each root the errors from its endpoints cost
at most a constant times the maximum over cells of
the positive mass with weight $D$. Summing the
squares of these cell masses over cells and roots
with weight $V_0$ costs
\[
                 \ll X L^{d_*+o(1)}+\epsilon XK .
\]
Indeed two arguments in a cell differ by $kr$ with
$|k|\ll\epsilon K$, and a pair is counted in at most
one cell. By \eqref{eq:mroot} and Cauchy the total
error in \eqref{eq:root} is $O(\sqrt\epsilon X)+o(X)$.
The same reasoning permits smoothing the endpoints
on that mesh. There are finitely many rounded
intervals for each fixed $\epsilon$. It suffices to
prove the estimate with one smooth weight and no
maximum, then let $\epsilon$ tend to zero.
Outer cuts in $r$ can be dropped on the positive sum.

Define for $V\ge0$
\begin{equation}\label{eq:squarePhi}
 \cS_\Phi(V)=\sum_r V(r)
 \sum_{\substack{z_1\bmod r\\ P(z_1)\equiv0\bmod r}}
  \left|\sum_{\substack{n>0\\n\equiv z_1\bmod r}}
           F(n/X,r/Y_0)l(n,r,d)D(d)f_1(d)
                       \Phi(d_{\le Z},r_{\le Z})\right|^2 .
\end{equation}
By \eqref{eq:mroot} and Cauchy it suffices to prove
$\cS_\Phi(V_0)=o(XK)$. We first prove
\begin{equation}\label{eq:onecol}
            \cS_\phi(1)=o(XK),\qquad \phi=\phi(d_{\le Z}).
\end{equation}
We will then compare the common list on $r$ in the
two terms of each square with a single independent draw.
Diagonals cost $o(XK)$ by \eqref{eq:rootcond}. Keep
$n'=n+kr$, $k>0$, the other order being conjugate.
Insert a smooth cutoff to $k\ge c_0K$, equal to one
for $k\ge2c_0K$, at cost $O(c_0 XK)$ by the positive
count per shift. The fixed $c_0>0$ will tend to zero.

\subsect{The multiple of the first column}
We recall \cite[Lemma 3.1]{Roots}. Over all the
forms of Section~\ref{sec:matrices} the simultaneous
orbits of Proposition~\ref{prop:pair} at determinant
$k$ correspond bijectively to the data
\begin{align}
     d,e,M&\in\Z_{>0},\quad M^2=4de+k^2\Delta,\qquad
                          b\in(\Z/k\Z)^\times,\nonumber\\
     T_b&=(M-2bd)/k\in\Z,\qquad
                  E_b=(e-bM+b^2d)/k^2\in\Z .             \label{eq:orb}
\end{align}
Here $w\equiv bv\bmod k$. Indeed the form in the
basis $v,(w-bv)/k$ is $[d,T_b,E_b]$. A different
lift of $b$ changes the basis by an integral shear.
The converse uses $(1,0),(b,k)$ in this form.
If $s>0$ is rational, a unit at all primes dividing
$k$, and $sd,e/s$ are integral, then
\begin{equation}\label{eq:change}
                       (sd,e/s,M,b/s\bmod k)
\end{equation}
are admissible data. Use a lift of the new residue
congruent to $b/s$ modulo $k^2$ in \eqref{eq:orb}.
The proper class may change.

For a progression the second vector is $w=v+kz_1$
in \eqref{eq:basis}, so $b=1$. Conversely, at this
residue the conditions
\begin{equation}\label{eq:integral}
        n=(T_1-B)/(2A)\in\Z,\qquad r=E_1/A\in\Z
\end{equation}
give exactly the pairs on the progressions once the
real ranges are imposed. In fact $P(n)=dr$ and
$P(n+kr)=er$. In real coordinates
\begin{equation}\label{eq:coordinates}
  \frac nX=\frac{M/Y-2d/Y}{2A(k/K)}-\frac B{2AX},\qquad
  \frac r{Y_0}=\frac{d/Y+e/Y-M/Y}{A(k/K)^2}.
\end{equation}
Use also $(n+kr)/X=n/X+(k/K)(r/Y_0)$.
With our shift cutoff the support in
$d/Y,e/Y,M/Y,k/K$ lies in a fixed positive compact.
We include a smooth cutoff to a slightly larger such
set when using these formulas off the progressions.
The $O(1/X)$ translation in the first coordinate
can be suppressed in smooth functions at negligible
cost.

When $s\equiv1\bmod kq_*$ with $q_*$ a fixed
multiple of $2A$ times the period of $l$, the change
\eqref{eq:change} at $b=1$ preserves this residue.
Writing $u_s=(s-1)/k$,
\begin{equation}\label{eq:common}
            T'_1=T_1-2u_s d,\qquad
                     Ar'=s^{-1}Q(z_1-u_s v).
\end{equation}
Insert $e=d+kT_1+k^2E_1$ in the new expression
for $E_1$. In particular \eqref{eq:integral} and
the periodic conditions are preserved. We can
enlarge $q_*$ to keep any further fixed congruences.

%% file: residue.tex
\section{Averaging a prescribed multiple}\label{sec:residue}

We prove \eqref{eq:onecol}. The multiple $b=1$ in
\eqref{eq:orb} is a congruence with growing modulus.
The replacement used in \cite[Section 10]{Bands}
requires a modification since $\phi$ can see a prime
whose assignment changes. In the replacement itself
we treat any bounded test of both small lists.

\subsect{Keeping the fixed residues}
Take a large fixed $B_*$ and a fixed multiple $m_0$
of all primes up to $B_*$, of $2A$, of the period
of $l$ and of the conductor of $\chi$. Write
$k=k_0 k_1$ with $k_0$ supported on the primes of
$m_0$ and $(k_1,m_0)=1$. By the bound per shift
we may keep $k_0$ bounded in terms of $m_0$ at an
arbitrarily small cost divided by $XK$. Indeed the
sum of reciprocals of integers supported on these
fixed primes converges. To require
$n\equiv u_0,\ r\equiv v_0\bmod m_0$ keep
$b\equiv1\bmod k_0$ and
\begin{align}
  M-2d-k(B+2Au_0)&\equiv0\bmod 2A m_0 k_0,\nonumber\\
  d+e-M-Ak^2v_0&\equiv0\bmod A m_0 k_0^2.            \label{eq:fix}
\end{align}
When $b\equiv1\bmod k_1$, \eqref{eq:orb} supplies
divisibility by $k_1,k_1^2$ respectively. Thus
\eqref{eq:fix} with $d,e\bmod m_0$ suffices for
integrality and the periodic tests. Use a fixed common
modulus $q_0$ for these tests, divisible by $m_0 k_0$
and supported on the same primes as $m_0$.

For $c_0K\le k\ll K$ replace
\begin{equation}\label{eq:project}
             \ind_{b\equiv1\bmod k_1}
                            \quad\text{by}\quad 1/\ph(k_1)
\end{equation}
on the orbits of \eqref{eq:orb}, keeping the fixed
tests and the real formulae \eqref{eq:coordinates}.
We show that this costs $o(XK)$ on letting the fixed
cutoffs go. In place of
$\phi(d_{\le Z})\bar\phi(e_{\le Z})$ allow any
$G(d_{\le Z},e_{\le Z})$ of modulus at most one.
The other factors on the two norms are
$D(d)D(e)f_1(d)\bar f_1(e)$, with the same choice
of type in \eqref{eq:coeff}.

We can first erase primes of $k_1$ in $G$ on both
sides of \eqref{eq:project}. Keep $b\equiv1\bmod k_0$
for this bound. The positive sums with weights $D(d)D(e)$
on a compact as above cost $O_{c_0}(Y/k)$ each by
the uniform multiple in \eqref{eq:box}, including
the unit restriction and the factor $1/\ph(k_1)$
in the second sum. At $p\mid k_1$ and any given unit
multiple, the first column is uniform primitive and the
second is proportional to it modulo $p$. Thus the
probability of $p\mid de$ is $O(1/p)$, independently
of the count ranges. Use the first row of
\eqref{eq:prec} and
\[
             \sum_{k\ll K}\sum_{\substack{p\mid k\\p>B_*}}1/p
                                  \ll K/B_* .
\]
The cost is $O_{c_0}(XK/B_*)+o(XK)$, uniformly in
the truncation of $k_0$. We restore these primes
on the projected side at the end.

\subsect{The choices in a box}
Put $T'=\sqrt{\log Z\log W}$. Thus $T'=o(L)$,
$T'/\log Z\to\infty$ and $\log T'=\ell+O(\log\ell)$.
Take positions at primes occurring exactly once in
$de$ with
\[
                    L^\gamma<\log p\le T'.
\]
Round their logarithms down on a grid of step $L^{-2}$.
Use only complete intervals of this grid, omitting
any crossing an endpoint of a count range, $\log Z$
or an auxiliary boundary below. There are $O(\ell)$
such boundaries. The probability of a factor in
any omitted cell is $o(1)$ also with the weights,
by \eqref{eq:mertens} under the tilted local law.
Any repetition in the range costs $o(1)$ as well.

Here are details on the laws used in this argument
and in Section~\ref{sec:common}. Given a box in
\eqref{eq:box} and its imposed multiple or averaged
unit multiple, use Lemma~\ref{lem:compare} up to
$\exp(T')$ with positive initial weight given by
$D(d)D(e)$ and the condition on the multiple.
One can also keep the nonmoving parts of the lists
read by $G$. Within the model the two directions
are distinct at the moving primes. Thus on this range
we can use two independent lists of labelled Poisson
draws with intensities $2/p$ on split primes before
weighting, with $O_N(L^{-N})$ error for every $N$,
by summing $O(1/p^2)$ and using the lower endpoint.
Any power of $L$ in the tests or the weights can be
absorbed in this last error. In contrast, the initial
comparison to the model on the whole range in
\eqref{eq:compare} gives only a relative $o(1)$
plus a logarithmically small error. We keep the
small mass of the multiple condition in that comparison.

Partition the logarithms between $L^\gamma$ and $L^c$
into a fixed finite number of intervals of length
at most $\epsilon$ in exponent, subdividing at the
endpoints of all $\cB_i$. Fix the counts on each
side in each interval. For endpoints of respective
exponents $s,s'$, up to constant factors in the
logarithms, these counts on each side are
\[
                   \ell\int_s^{s'}u(t)\dd t+O(\ell^{2/3})
\]
except for $o(1)$ of the weighted mass. Use the
tilted law in \eqref{eq:Dmoment}. If two endpoints
have the same exponent and different constants, keep
the intervening interval as one piece with $O(1)$
expected count. Choose the partition so nonempty
pieces have length bounded below in $\log\log p$.
Above $L^c$ keep the assignments free. The total
number of positions there is
$2\log(T'/L^c)+O(\ell^{2/3})$ off another exceptional
set of mass $o(1)$. Label the positions without
ordering them by prime size. Given the positions
and counts in this construction, the assignment
$J$ to $d$ is uniform among the permitted choices.
The number of choices is
\begin{equation}\label{eq:choices}
                       N_0=L^{N(0)+o(1)} ,
\end{equation}
by Stirling's formula on the binomial coefficients
below $L^c$, and two choices per position above it.
Keep at most $\ell^2$ positions and a sum of the
rounded logarithms at most $A_0T'$. This last cut
costs $O(1/A_0)$ of the mass since the mean of the sum
is $O(T')$. The cuts on the observed lists and counts
can all be taken invariant under the permitted changes.

\subsect{A weight for both sides of the comparison}
For a choice $J$, put
\[
       U_J=\prod_{i\in J}p_i,\qquad
          h(J)=\left\lfloor\ell\sum_{i\in J}t_i\right\rfloor ,
\]
where $t_i$ are the rounded logarithms. Starting
with any assignment $J_0$, use \eqref{eq:change}
with $s=U_J/U_{J_0}$. Group the choices of equal $h$,
holding $bU_{J_0}\bmod k$, $k,M$ and the nonmoving
parts of the two norms fixed, over all classes.
This is an exact partition by \eqref{eq:orb}.
Complete summands by zero off the support.
Within a group the change of logarithm of either
norm is $O(1/\ell+\ell^2/L^2)$, so we may freeze
the smooth test at cost $o(Y/k_1)$ per shift for
fixed $c_0,k_0$, using a slightly larger compact
for the two positive counts. The weights $D(d)D(e)$
and $f_1(d)\bar f_1(e)$ are invariant. Indeed the
two large parts are unchanged since $T'<\log W$,
and in the signed case the sign is $\lambda(de)$.

Let $G_J$ be the value of the small test on the two
new lists, with the indicated erasures. For residues
$a'\bmod q_0$ and units $b'\bmod k_1$ set
\begin{align}
   \pi^G_{h,a',b'}&=\E_J
        G_J\ind_{h(J)=h,\ U_J\equiv a'\bmod q_0,\ U_J\equiv b'\bmod k_1},
                                                            \nonumber\\
   E_{h,a',b'}&=\pi^G_{h,a',b'}
            -\frac1{\ph(k_1)}\sum_{b''\bmod k_1}^{*}\pi^G_{h,a',b''}.
                                                        \label{eq:Ehab}
\end{align}
Here the star restricts to units, and $\E_J$ averages
over all $N_0$ choices before grouping by $h$.
The fixed data in \eqref{eq:fix} are determined by
$a'$ and the invariants since the moving primes
are units modulo $q_0$.
Put $b'=bU_{J_0}\bmod k_1$ for the current group.
The error for a given $h$, divided by $N_0$,
is bounded, up to fixed constants and the two $D$
weights, by $\sum_{a'}|E_{h,a',b'}|$.

Let $\pi_{h,b'}$ and $\pi_h$ denote the unweighted
probabilities of $h(J)=h$ with and without
$U_J\equiv b'\bmod k_1$. Put
\[
     A(h,b')=\frac{\sum_{a'}|E_{h,a',b'}|}
                     {\pi_{h,b'}+\pi_h/\ph(k_1)}\le1,\qquad 0/0=0.
\]
Assign to each member the weight
\begin{equation}\label{eq:twoweights}
       \left(\ind_{b\equiv1\bmod k_1}+\frac1{\ph(k_1)}\right)
                    A(h,bU_{J_0}\bmod k_1).
\end{equation}
Summing these weights and dividing by $N_0$
gives exactly the required upper bound. In the
second term, $b$ is still a unit but no particular
unit is prescribed. Every assignment in the cell
therefore contributes with weight $1/\ph(k_1)$,
including those for which the first term vanishes.
In the enlarged box drop the fixed conditions, retaining
primitivity. The multiple $b$ runs uniformly over
all residues modulo $k_1$ before its unit condition,
independently of every list needed to evaluate $A$
because of the erasure of the primes of $k_1$.
The parenthesis in \eqref{eq:twoweights}, with this
unit condition and the two $D$ weights, has model
mass $O(1/k_1)$. Use it as the initial weight in
\eqref{eq:compare}. The error is then $o(Y/k_1)$.

In the model sum first over $b$ and then over the
observed assignment $J_0$. For the indicator the
mass at $(h,b')$ is $\pi_{h,b'}/k_1$, and for the
other term it is $\pi_h/(k_1\ph(k_1))$. They cancel
the denominator of $A$. It thus suffices, on the
retained lists, to prove
\begin{equation}\label{eq:resenergy}
                  \E\sum_{h,a',b'} |E_{h,a',b'}|=o(1).
\end{equation}
The expectation here includes the two $D$ weights.
Their total mass is bounded, and one can equivalently
use the tilted probabilities on the allowed counts.
The sum of moduli is at most two on any list.

\subsect{The second moment with visible primes}
There are $O_{q_0,A_0}(\ell T'\ph(k_1))$ entries.
For two independent choices $J,J'$ given the positions
and counts, expansion of the sum of squares in
\eqref{eq:resenergy} gives the average of
\begin{equation}\label{eq:cross}
 G_J\bar G_{J'}\ind_{h(J)=h(J')}
 \ind_{U_J\equiv U_{J'}\bmod q_0}
 \left(\ind_{U_J\equiv U_{J'}\bmod k_1}
                     -\frac1{\ph(k_1)}\right).
\end{equation}
In a complete interval of rounded logarithms,
a prime chosen with weights $1/p$ among the split
primes has residue uniform, up to $O_N(L^{-N})$ in
total variation, on the product of the kernel of
$\chi$ in the units modulo $q_0$ and all units
modulo $k_1$. Indeed, for each allowed residue modulo
$q_0 k_1$ its unrestricted harmonic mass on the cell
with left endpoint $t$ is
\[
      \frac1{\ph(q_0 k_1)}\int_t^{t+L^{-2}}\frac{\dd v}{v}
                                  +O_N(L^{-N})
\]
by Siegel--Walfisz, since $q_0k_1\le L^{O(1)}$ and
$t\ge L^\gamma$. We may take $N$ arbitrarily large
before division by the mass of the cell. The independent
draws with labels justify conditioning on all other
positions, ignoring the negligible repetitions.

If a position in $J\triangle J'$ exceeds $Z$ in prime
size, its precise value enters neither $G$ test.
Condition on the rounded logarithms and the other
positions and vary this one. Its exponent is $1$
or $-1$ in the ratio of the two products. Thus the
expectation in \eqref{eq:cross} vanishes up to any
negative power of $L$, even with the congruence
modulo $q_0$. If all differences are visible but
$J\ne J'$, bound the tests in absolute value and
drop the congruence modulo $q_0$. Varying one
differing position bounds the mean absolute value
of the parenthesis by $2/\ph(k_1)+O_N(L^{-N})$.
The case $J=J'$ costs at most $1/N_0$, sufficient by
\eqref{eq:rootcond} and \eqref{eq:choices}.
Thus Cauchy reduces \eqref{eq:resenergy} to
\begin{equation}\label{eq:collision}
    \ell T'\Prob\big(J\ne J',\
          p_i\le Z\ \text{for all }i\in J\triangle J',\
                     h(J)=h(J')\big)=o(1)
\end{equation}
on typical configurations. We can discard exceptional
configurations of mass $o(1)$ before Cauchy, using the
bound two. The restrictions kept for the residue
calculation depend only on counts and rounded logarithms.

\subsect{Close sums of logarithms}
Above $L^c$ divide the logarithms into intervals
\[
          T'e^{-j-1}<\log p\le T'e^{-j},\qquad j=0,1,\ldots,
\]
merging a last incomplete interval with the preceding
one if needed. The ratios of endpoints lie between
$e$ and $e^2$. Omit the fine grid cells at the
boundaries and at $\log Z$ without further subdividing
these intervals. A visible difference here requires
$j\ge j_*=\log(T'/\log Z)-2\to\infty$.
For any small fixed $\epsilon_1>0$, outside a set
of mass $o(1)$, the number of positions in intervals
strictly preceding $j$ is at least $(2-\epsilon_1)j$
for all $j\ge j_*$ used. Its mean is $2j+O(1)$ and
the exponential lower-tail estimates sum to
$O_{\epsilon_1}(\sum_{j\ge j_*}e^{-c_{\epsilon_1}j})$.
Agreement on these positions costs at most
$2^{-(2-\epsilon_1)j}$.

If $j$ is the first interval with a difference, choose
one differing position by its label before seeing
its exact logarithm. Condition on the assignments,
the intervals of all positions and all other logarithms.
Equality of the two $h$ restricts this logarithm to
length $O(1/\ell)$, rounding included. The harmonic
probability in that interval is $O(e^j/(\ell T'))$
by \eqref{eq:mertens} and the lower bound on the full
interval mass. In this positive estimate one can drop
the restriction to be visible once $j\ge j_*$ is imposed,
and drop the cutoff on the total logarithm.
Thus this part of the left side of \eqref{eq:collision}
is
\[
                \ll\sum_{j\ge j_*}e^j2^{-(2-\epsilon_1)j}=o(1)
\]
for $(2-\epsilon_1)\log 2>1$. In particular no power
of $\ell$ was lost when $T'/\log Z$ tends to infinity
slowly.

If the highest piece of difference is instead between
exponents $s,s'\le c$, agreement on all the higher
pieces costs $L^{-N(s')+o(1)}$, by the choice count
on the upper segment alone. For fixed assignments,
one differing position in this piece gives probability
$O(L^{-s+o(1)}/\ell)$ for the equality of the $h$
by the same harmonic estimate. On $[0,c]$ the minimum
of $t+N(t)-1$ is positive. Take the fixed mesh
$\epsilon$ small enough that $s+N(s')>1$ with a
fixed margin. There are finitely many such pieces
and $T'\le L$. This proves \eqref{eq:collision}.

\subsect{Finishing the one-list estimate}
We have an error $o(Y/k_1)$ per shift for fixed
$c_0,k_0,B_*,q_0,A_0$ on retained lists. The discarded
tail of relative size $O(1/A_0)$ was bounded before
\eqref{eq:twoweights} on both positive sums.
After summing over $k$ restore the primes of $k_1$
in $G$ with the cost given above. Take now
$G=\phi(d_{\le Z})\bar\phi(e_{\le Z})$.
For the projected sum expand
\[
               \frac1{\ph(k_1)}
                      =\frac1{k_1}\sum_{l'\mid k_1}
                                      \frac{\mu^2(l')}{\ph(l')}.
\]
The tail $l'>R'$ costs
$O_{k_0,c_0}(Y\sum_{l'>R'}1/(l'\ph(l')))$ by the
$O(Y)$ positive count per determinant. The series
converges. For each fixed remaining $l'$ we have
the factor $1/K$, the smooth factor $k_0/(k/K)$
and fixed congruences on the pair, including
$k_0\mid k$, $(k/k_0,m_0)=1$, $l'\mid k/k_0$,
$w\equiv v\bmod k_0$ and \eqref{eq:fix}.
These are invariant under simultaneous proper
automorphisms. Proposition~\ref{prop:pair} gives
$o(Y)$ after division by $K$. Release the fixed
truncations in reverse order, then take $B_*$ large
and finally $c_0$ small. This proves \eqref{eq:onecol},
uniformly in $\phi$ and $A_1$.

%% file: common.tex
\section{Two copies of the common modulus}\label{sec:common}

We complete the proof of Theorem~\ref{th:roots}.
In a square containing $\Phi(d_{\le Z},r_{\le Z})$
and $\bar\Phi(e_{\le Z},r_{\le Z})$ the second
list is the same. We will replace it in both functions
by the same draw. We use two independent draws only
after forming a variance to justify this replacement.

\subsect{The reference sum}
Take $B_*$ fixed above the primes dividing $2A\Delta$,
the period of $l$, the conductor of $\chi$ and 5.
In \eqref{eq:V} relax the absence condition at all
$p\le B_*$. Write $V$ for the resulting majorant.
Without a sieve keep $V=V_0$. Let $c_*$ denote its
mean for the law of a primitive column at $p>B_*$.
By \eqref{eq:Dmoment} and Mertens' theorem,
\[
   \max V\le L^{b_*+o(1)},\qquad
   c_*\asymp_P\log B_* \ \text{with the sieve},\qquad
   c_*=1+o(1)\ \text{without it}.
\]
The positive estimates of Section~\ref{sec:progressions}
hold for $V$ with an extra factor $O_P(c_*)$.

For $r_*=r_{\le B_*}$ we can truncate the exponents
at any large fixed depth and discard larger ones.
By the local valuation tails and the positive estimates,
the cost divided by $XK$ becomes arbitrarily small
for fixed $B_*$ as the depth increases. The retained
$r_*$ can be read periodically. Use a fixed integer
$q_*$ supported on the primes up to $B_*$ and divisible
by $2A$ times a common period for $l$ and these new
conditions, and by the conductor of $\chi$.
For $B_*<p\le Z$ take $\cR$ with independent valuations
of a primitive column for $Q(z_1)/A$, and then weight
this law by $V(\cR)/c_*$. This defines a probability
law by \eqref{eq:column}. As with other lists identify
$\cR$ with its product.

Compare $\cS_\Phi(V)$ to
\begin{equation}\label{eq:reference}
         c_*\E_{\cR}\cS_{\Phi_\cR}(1),\qquad
         \Phi_\cR(d_{\le Z},r_{\le Z})
                            =\Phi(d_{\le Z},r_*\cR).
\end{equation}
In the reference separate each fixed value of $r_*$
outside the square by a periodic condition on $r$.
By \eqref{eq:onecol} this gives $o_{B_*,q_*}(XK)$
uniformly in $\cR$. In both sums discard the diagonal
and insert the cutoff on $k$ at cost
$o_{B_*}(XK)+O(c_*c_0 XK)$. For one shift the factor
to compare is
\begin{equation}\label{eq:diffV}
    V(r)G_{d,e}(r_{(B_*,Z]})-c_* g_{d,e},\qquad
    \begin{aligned}
      G_{d,e}(s)&=\Phi(d_{\le Z},r_*s)
                              \bar\Phi(e_{\le Z},r_*s),\\
      g_{d,e}&=\E_\cR G_{d,e}(\cR),
    \end{aligned}
\end{equation}
where $r_{(v,w]}=r_{\le w}/r_{\le v}$. In particular
the second term depends on both quotient lists.

\subsect{Changes preserving the multiple}
Use the bases $(v,z_1)$ in \eqref{eq:basis}. For
the movable positions of Section~\ref{sec:residue}
now stop at $T$ in logarithms, using full grid
intervals. Fix the two counts on each count range
and on the complement in the moving interval. By
the same concentration and Stirling argument, except
for relative mass $o(1)$ there are at most $\ell^2$
positions and
\[
                        N_0=L^{N(0)+o(1)}
\]
assignments. These assertions and the negligible costs
of repetitions and of factors in incomplete cells hold
also with the weight $V+c_*$ on the original modulus,
since at the moving primes the three directions are
distinct and intersections have probability $O(p^{-2})$.

Group the assignments by both $h(J)$ and $U_J\bmod kq_*$
using the notation of Section~\ref{sec:residue}. In such
a cell $\cC$, starting from assignment $J_0$, the data
for $J$ are
\begin{equation}\label{eq:movement}
 \begin{split}
   s_J=U_J/U_{J_0},\quad d_J=s_Jd,\quad e_J=e/s_J,\qquad
   w_J=(s_J-1)/k,\quad Ar_J=s_J^{-1}Q(z_1-w_J v).
 \end{split}
\end{equation}
This is \eqref{eq:common}. All choices in the cell
are allowed as integral data, summing over all the
classes. The periodic data including $r_*$ are fixed,
as are $D(d)D(e)$ and $f_1(d)\bar f_1(e)$.
Freeze the smooth test on each complete group,
extending by zero off its support. The error on the
two positive majorants is $o_{c_0,B_*,q_*}(X)$ per
shift, by \eqref{eq:coordinates} and the change
$O(1/\ell+\ell^2/L^2)$ in the logarithms. The enlarged
compacts for $n/X,r/Y_0$ can be chosen independently
of $c_0$ for all sufficiently large $X$ at fixed $c_0$.

Ignore the active positions, those in the movable
list of $de$, in every modulus list and in the weight
on the modulus. In the original actual sum this changes
a value only if a moving prime divides $r$ as well
as $de$, which costs $o(X)$ per shift by summing
$O(1/p^2)$ above $\exp(L^\gamma)$, even with the
maximum weights. In the reference draw the omitted
probability before weighting is
$O(\ell^2\exp(-L^\gamma))$. In particular we may take
the integral defining $c_*g_{d,e}$ over the unweighted
column law, with the factor $V$ included in the
integrand, setting those positions absent in both
the factor and the test. This costs $o(X)$ as well.
Keep the active positions on the quotients, distributed
according to $J$.

With these omissions write $\Delta_J$ for
\eqref{eq:diffV} evaluated at $d_J,e_J,r_J$.
At every group member use the upper bound
\begin{equation}\label{eq:cell}
                  \left|\frac1{|\cC|}\sum_{J\in\cC}\Delta_J\right|.
\end{equation}
The changes used here are relative to the member
at hand, but give the same entire group by
\eqref{eq:orb}. By Cauchy it suffices to estimate
the square of \eqref{eq:cell} on the enlarged
compacts with weight $D(d)D(e)$, whose total mass
is $O(X)$ per shift. This introduces two independent
choices $J,J'$ from the cell.

\subsect{Four directions at a prime}
We estimate the variance first in the local model.
Condition on the moving positions and their original
sides, and keep the data up to $B_*$. Leave the
remaining quotient lists random. At a prime
$p>B_*$ outside the active positions, the directions
of the two quotients are $(1,0),(1,k)$ in the basis.
Each modulus direction $(-w_J,1)$ is distinct from
both, since the two determinants are $1$ and
$1+kw_J=s_J$, units there. Multiplication by $s_J$
or its reciprocal does not affect a valuation. Even at
$p\mid k$, $w_J$ is a $p$-adic integer by the cell
condition. The two modulus directions coincide
modulo $p$ precisely when
\begin{equation}\label{eq:lift}
                        kp\mid U_J-U_{J'} .
\end{equation}

Take first $J\ne J'$. Replace the joint law of the
two quotient labels and two modulus labels by the
product of the \emph{joint} quotient law and two
independent modulus laws, also independent of the
quotients. Keep the actual joint quotient law even
at $p\mid k$. We detail the error in each of the
four terms of $\Delta_J\bar\Delta_{J'}$.

For $p>\exp(L^\gamma)$ and distinct directions the
local error is $O(p^{-2})$ in variation. Indeed every
pair of activations costs $O(p^{-2})$, and the marginal
laws agree. This bound persists on conditioning the
first two columns to be inactive at a moving prime,
since the conditioning event has probability $1-O(1/p)$.
Here we may exclude repeated factors in the moving
range as above. At coincidences of the two modulus
directions use $O(1/p)$ instead. The total of these
latter errors in this range is $O(L\exp(-L^\gamma))$,
since the nonzero integer $U_J-U_{J'}$ has logarithm
of absolute value $O(\ell^2 T)=O(L)$ by distinctness
and unique factorization. The errors absorb all fixed
powers of $L$.

For $B_*<p\le\exp(L^\gamma)$ the two quotient labels
can be dependent. Regard them as one variable.
The probability that at least one of them and a
modulus label are active is $O(p^{-2})$, even at
$p\mid k$. The same holds for two active modulus
labels except at \eqref{eq:lift}. With all marginal
laws retained, subtraction from each separate law
bounds the discrepancy on configurations with only
one active variable. This gives $O(p^{-2})$ in
variation, for complete labels. At \eqref{eq:lift}
use $O(1/p)$ by the marginal probability of a modulus
activation. This explains why we did not condition
on the two full quotient lists. The only local
weight conditions from $V$ here are absences or
the constant one. Multiplying by one or two such
indicators cannot increase the error. The corresponding
reference mass is at least $(1-2/(p+1))^2$ at a
split prime and one at an inert prime. Thus the
same bounds hold as proportions of that mass, with
an absolute change in constants.

In the product law, conditional on both quotient
lists, the differences have zero mean and their
product has zero mean. Each difference uses its
own test and its own integral. Expanding differences
of the products of local measures, the absolute
value after integration for $J\ne J'$ is at most
\begin{equation}\label{eq:coinc}
  \ll c_*^2\left\{e^{C_{16}/B_*}
      \prod_{\substack{B_*<p\le\exp(L^\gamma)\\
                          kp\mid U_J-U_{J'}}}(1+C_{16}/p)-1\right\}
                                +o(1).
\end{equation}
In fact the small-prime relative errors multiply
the reference masses of the absence conditions.
On the other primes the two integrals of the positive
weights give at most $(c_*+o(1))^2$ after combining
with these masses, by the active-position omission.
No choice of the test or of $r_*$ affects the constant.

\subsect{Averaging the coincidences}
To average \eqref{eq:coinc} we no longer have a
test of the individual prime values. Condition on
the counts, the rounded logarithms and the residues
of the positions modulo $kq_*$. This determines the
cell and the laws of $J,J'$. For squarefree $b\le L^4$
supported on primes $>B_*$ and $J\ne J'$,
\begin{equation}\label{eq:kb}
   \Prob(kb\mid U_J-U_{J'}\mid
            \text{conditioned data and }J,J')
                      \le1/\ph(b)+O_N(L^{-N}).
\end{equation}
Here the first vertical bar means divisibility.
Use Siegel--Walfisz in a rounded cell, as in
Section~\ref{sec:residue}, for the lifts of the
residue of one differing position to $kq_*b$,
fixing all other primes. At $p\mid b$, $p\nmid k$
there are $p-1$ unit choices. At $p\mid b$, $p\mid k$
one has $p$ choices of the additional digit. In
either case at most one choice gives the required
congruence since this prime position occurs on
only one side. This is the reason for the factor
$k$ in \eqref{eq:lift}. As before, first use the
labelled Poisson draws and discard repetitions at
a cost smaller than every fixed negative power of $L$.

The sum of reciprocals of prime divisors above
$L^4$ of the nonzero difference is $O(L^{-3})$.
The product in \eqref{eq:coinc} up to $L^4$ is
$O(\ell^{C_{16}})$ by Mertens' theorem. Put
$B'=\ell^{C_{16}+10}$. Omitting factors between
$B'$ and $L^4$ costs in mean
\[
        \ll\ell^{C_{16}}\sum_{B'<p\le L^4}
                      \frac1p\big(1/(p-1)+O_N(L^{-N})\big)=o(1)
\]
by \eqref{eq:kb}. In the expansion of the remaining
product the tail of terms with $b>L^4$ costs
\[
    \ll L^{-4\sigma}\prod_{p\le B'}(1+C_{16}p^\sigma/p)
               =o(1),\qquad \sigma=1/\log B'.
\]
For $b\le L^4$ the excess over one has mean at most
\[
       \prod_{p>B_*}(1+C_{16}/(p(p-1)))-1+o(1)
                        =O(1/B_*)+o(1).
\]
Thus \eqref{eq:coinc} contributes
$O(c_*^2/B_*)+o(1)$.

For $J=J'$ use the maximum of $V$ and the mean of
one modulus list. The expected square of $V(r_J)+c_*$
with the omissions is $O(c_* L^{b_*+o(1)})$ for fixed
$B_*$. The probability of equality is $1/|\cC|$
in the cell. Averaged over the original uniform
assignment it equals the number of nonempty cells
divided by $N_0$. There are at most
$L^{1+\beta+o(1)}$ cells by the bounds on the sum
of logarithms and on $kq_*$. The total diagonal
in this calculation therefore costs
\[
          O(c_* L^{b_*+1+\beta-N(0)+o(1)})=o(1)
\]
by \eqref{eq:rootcond}.

\subsect{Returning to the matrices}
The same calculations without the functions $G$ give
bounded model mass, for fixed $B_*$ and $q_*$, to
\[
          D(d)D(e)(V(r_J)+c_*)(V(r_{J'})+c_*)
\]
averaged over the two choices, with the same omissions.
For different choices add the independent mass to
the bound \eqref{eq:coinc} and for equal choices use
the preceding diagonal bound. Only observations up to
$e^T$ enter this majorant. In the first stage read
the movable list and the sides. After the random
choices of $J,J'$ the inactive primes can be tested
in the directions of \eqref{eq:movement}, as well as
on the two quotients. The choices use only the first
list. At each prime above $e^T$ at most four directions
are needed, fixed before the upper observations.
Thus \eqref{eq:compare} applies with this initial
weight, dividing the desired integrand by it wherever
it is nonzero. Its error is $o_{B_*,q_*,c_0}(X)$ per
shift. We have used a relative comparison here since
the maximum of the product of the two weights need
not be bounded.

It follows that the square of \eqref{eq:cell} summed
with weights $D(d)D(e)$ is
$O_P(X c_*^2/B_*)+o_{B_*,q_*,c_0}(X)$ per shift.
The constant is uniform in the retained small-prime
data, as we separated their values only in the
reference sum and there used a vanishing bound for
each fixed truncation. By Cauchy, summing over the
shifts, using \eqref{eq:reference} and then releasing
the small-shift and fixed-prime cuts, we get
\[
            \limsup_{X\to\infty}
              \frac{\cS_\Phi(V_0)}{XK}
                         \ll_{P,F,l}\frac{\log B_*}{\sqrt{B_*}} .
\]
Let $B_*$ tend to infinity. This completes the proof
of Theorem~\ref{th:roots}.

%% file: module.tex
\section{The large part of the modulus}\label{sec:module}

Theorem~\ref{th:roots} treats a centred test on the
quotient. For the other factor we need a corresponding
estimate after summing over the roots. Here we use
the sieve option \eqref{eq:V}. It forces invertibility
of $r$ at every fixed prime for large $X$.

\begin{prop}\label{prop:module}
Under \eqref{eq:rootcond} and \eqref{eq:V}, take
a fixed periodic function $l$ of $n$, $F$ as in
Theorem~\ref{th:roots} and an interval $\cJ\subset[X,2X]$.
For any $|\Phi|\le1$ and either coefficient $f_1$
from \eqref{eq:coeff} applied to $r$, uniformly,
\begin{equation}\label{eq:module}
   \sum_r V_0(r) f_1(r)
     \sum_{\substack{n\in\cJ\\r\mid P(n)}}
       F(n/X,r/Y_0)\,l(n)\,D(d)\Phi(d_{\le Z},r_{\le Z})=o(X).
\end{equation}
\end{prop}

\begin{proof}
\subsect{Integrating out the quotient}
Fix $B_*$ above the fixed primes of $P$ and of the
period of $l$. At $p\le B_*$ the exponents in $d$
are those of $P(n)$. Cap them at a large fixed depth
$h_*$, calling this part $d_0(n)$, periodic in $n$.
The cost divided by $X$ can be made arbitrarily small
for fixed $B_*$ by the geometric local tails in
Section~\ref{sec:matrices} and \eqref{eq:positive}.
For $B_*<p\le Z$ draw an independent list $S$
with the valuations of a primitive column. Put
\[
             F_0(n,s)=\E_S D(S)\Phi(d_0(n)S,s).
\]
This test is bounded independently of $B_*,h_*$
by \eqref{eq:Dmoment} and periodic in $n$.
We may replace $D(d)\Phi(d_{\le Z},r_{\le Z})$
in \eqref{eq:module} by $F_0(n,r_{\le Z})$ with
an error whose limsup divided by $X$ is
$O(1/\sqrt{B_*})$, apart from the exponent tails.

Indeed apply Cauchy over the roots with weight $V_0$
and expand the squares of the sums of differences.
The diagonal costs $O(X L^{d_*+o(1)})$.
For $0<k\ll K$ compare the three lists of $d,e,r$,
on the directions $v,v+kz_1,z_1$.
Keep the data up to $B_*$, including the periodic
values at $n,n+kr$. At other primes replace the
first two lists by independent copies of $S$, also
independent of the third list. In this law the two
differences are centred conditionally on the list
of $r$ and the fixed data, so their product with
one conjugated has mean zero.

For $p>\exp(L^\gamma)$ the three directions are
distinct and the variation error per prime in the
model is $O(p^{-2})$, negligible in total even with
the maximum weights. Between $B_*$ and $\exp(L^\gamma)$
the weight outside the bounded tests is locally an
absence in $r$ or the constant one. For $p\nmid k$
the error is again $O(p^{-2})$, and for $p\mid k$
it is $O(1/p)$ by the marginals. With the absence
condition the masses agree since the law of $r$ is
unchanged, and are bounded below at each such prime.
Normalize at each prime before summing the errors,
retaining the bounded masses from the other weighted
ranges. For the comparison to actual matrices use
\eqref{eq:compare} with initial weight
$V_0(r)(D(d)+C_{17})(D(e)+C_{17})$ of bounded mass.
Thus the cost per shift is at most
\[
        \ll X\left(\frac1{B_*}+
                  \sum_{\substack{p\mid k\\p>B_*}}1/p\right)
                         +o_{B_*,h_*}(X).
\]
The sum over $k$ is $O(XK/B_*)+o(XK)$. By
\eqref{eq:mroot} and Cauchy this proves the replacement.

\subsect{Returning to the root density}
Take a common period $m_0$ of $F_0$ in $n$ and of
$l$ supported on primes up to $B_*$. For each root
the progression traverses all residues modulo $m_0$
since $(r,m_0)=1$. Its sum after replacement is
\[
   \frac Xr\int_{\cJ/X}F(t,r/Y_0)\dd t\
          \frac1{m_0}\sum_{a\bmod m_0}l(a)F_0(a,r_{\le Z})
                            +O_{m_0,F,l}(1).
\]
The error costs $O_{m_0,F,l}(X/K)$ by \eqref{eq:mroot}.
The remaining weight of $r$ is $\rho(r)V_0(r)$
times a bounded test of $r_{\le Z}$ and a smooth
function of $r/Y_0$ with a factor $K$.
For $w=\rho$ the weight $M=V_0$ satisfies
\eqref{eq:wM}. This follows by the same weighted
products as in \eqref{eq:Dmoment}, keeping all
absences. The good-prime nonempty probability in
\eqref{eq:wn} is $2/(p+1)$ at a split prime, and the
fixed primes change the mass by bounded factors.
The absence normalization is as in \eqref{eq:positive}.
Before count truncation, summing $O((\log p)/p)$
for the logarithm gives the second bound of
\eqref{eq:wM}. Lemma~\ref{lem:centre} and partial
summation now give $o(KY_0)=o(X)$ for the remaining
sum, since $|\log(Y_0/X)|\ll\ell$. Release the depth
cutoff and then $B_*$.
\end{proof}

Consequently in the unsigned sum with weight
$D(d)V_0(r)\Phi(d_{\le Z},r_{\le Z})$ and the real
and periodic factors of \eqref{eq:module}, one may
replace $A_1(d^+)B_1(r^+)$ by
$\mix{A_1}\mix{B_1}$ at cost $o(X)$. First subtract
$\mix{A_1}$ by Theorem~\ref{th:roots} and then
$\mix{B_1}$ by Proposition~\ref{prop:module}.
With the additional sign $\lambda(dr)$ the sum with
the two large-part tests is itself $o(X)$, by the
first coefficient in \eqref{eq:coeff} in the theorem,
leaving $\lambda(r)B_1(r^+)$ outside.

%% file: spread.tex
\section{Changing the logarithmic interval}\label{sec:spread}

On the original triples, $x=U-\log(r/\sqrt{P(n)})$
is restricted on scale $U$. In Theorem~\ref{th:roots}
the logarithm of $r$ is restricted on scale one,
centred at $\log(X/K)$. To make this change we
redistribute prime factors while keeping their
entire list in the product. We will also change the
probability of assignment to $r$ on a range of
logarithms much larger than $U$. The following
estimate puts the absolute value inside the expectation
over the lists.

Take fixed
\[
     0<a<b<\eta<c<1,\qquad s=b-a,\qquad m=c-\eta,
                      \qquad A_0>\max(1,\delta).
\]
Use the three ranges of split primes
\begin{equation}\label{eq:bcd}
  \begin{array}{lll}
       \cB:& L^a<\log p\le L^b,&\\
       \cC:& A_0U<\log p\le L^c,&\\
       \cD:& L^c<\log p\le T.&
  \end{array}
\end{equation}
Take independent indicators of prime positions with
probability $2/p+O(1/p^2)$ in $\cB$ and
$4/p+O(1/p^2)$ in $\cC,\cD$. Given the positions,
let $\nu_i$, $i=0,1$, be the law of the sum of
the logarithms on an independent selection with
probabilities $t_i,v_i,1/2$ in the three ranges
respectively. The parameters $t_i,v_i$ are fixed
in $(0,1)$.

\begin{lem}\label{lem:spread}
Suppose for $i=0,1$ that
\begin{equation}\label{eq:spreadcond}
    E_i=(1-c)\Rfour+2m\ent(v_i)+s\ent(t_i)>1 .
\end{equation}
For two probability densities $\psi_i$ supported
on $[-O(L^c),O(L^c)]$ with
$|\hs\psi_i(\xi)|\ll_N(1+|\xi|)^{-N}$ uniformly
for each $N$, we have
\begin{equation}\label{eq:spread}
          \E\|\nu_0*\psi_0-\nu_1*\psi_1\|_1=o(1).
\end{equation}
\end{lem}

\begin{proof}
\subsect{Conditioning the selections}
Divide the exponent intervals $[a,b],[\eta,c]$ into
a fixed finite number of pieces of length at most
$\epsilon$, retaining the lower bound $A_0U$ in the
first piece of $\cC$. In a piece $J$ of exponent
length $\lambda_0$, the number $j_J$ of positions
has mean $d_0\lambda_0\ell+O(1)$ and variance
$O(\ell)$, with $d_0=1$ in $\cB$ and $2$ in $\cC$.
The count $j_{\cD}$ has mean $2(1-c)\ell-8\log\ell+o(1)$
and variance $O(\ell)$. Keep all counts within
$\ell^{2/3}$ of their means, an event $\cT$ of
probability tending to one.

For a selection probability $z'$ in each piece of
$\cB,\cC$, condition the selection to have a number
$q$ of chosen positions satisfying
$|q-z'j_J|\le\ell^{2/3}$. Renormalize each conditional
law. The loss is $o(1)$ uniformly on retained sizes
by the binomial variance, also in \eqref{eq:spread}
by convolution and a telescoping sum. Denote the
changed laws by $\widetilde\nu_i$. They have mass
one and keep the common factor $\nu_{\cD}$ from the
last range. On $\cT$ both convolutions are supported
in an interval of length $O(L)$ since each logarithm
is at most $T$. By Cauchy and Plancherel it suffices
to show
\begin{equation}\label{eq:spread2}
 L\int_\R \E\left[\ind_\cT
       |\hs{\widetilde\nu}_0\hs\psi_0-
                  \hs{\widetilde\nu}_1\hs\psi_1|^2\right]\dd\xi=o(1).
\end{equation}

\subsect{Low frequencies}
By the plus calculation of \eqref{eq:fourierpm},
for $|\xi|\le L^{20}$,
\begin{equation}\label{eq:top}
 \E[\ind_\cT|\hs\nu_{\cD}(\xi)|^2]
        \ll L^{-(1-c)\Rfour+o(1)}
                          \left(1+(L^c|\xi|)^{-1}\right)^2 .
\end{equation}
Indeed after multiplying by $2^{j_{\cD}}$ the
unrestricted expectation is bounded by the squared
parenthesis up to a constant. Use the retained
lower bound on $j_{\cD}$. After extracting this
common frequency factor, the other two transforms
in \eqref{eq:spread2} agree at zero. Their difference
is $O(\ell L^c|\xi|)$ by their first absolute moments.
The contribution of $|\xi|\le L^{-c}$ to
\eqref{eq:spread2} is therefore
$O(L^{(1-c)(1-\Rfour)+o(1)})=o(1)$.

\subsect{A single piece above the reciprocal frequency}
Let $|\xi|\le L^{20}$ with $|\xi|\log p\ge1$
throughout a piece $J$ of $\cB$ or $\cC$.
For its conditioned selection of probability $z'$
write $\nu^\circ$ for the resulting law, and
$\cT_J$ for the size condition. We claim
\begin{equation}\label{eq:piece}
    \E[\ind_{\cT_J}|\hs\nu^\circ(\xi)|^2]
                \ll L^{-d_0\lambda_0\ent(z')+o(1)} .
\end{equation}
On the observed positions in this piece form
\[
             \Pi(w)=\prod_p(1+w e^{-\ii\xi\log p})
                           =\sum_q P_q w^q,\qquad
                      r=\sqrt{z'/(1-z')}.
\]
Up to the renormalization factor $1+o(1)$ the
transform is the sum of $z'^q(1-z')^{j_J-q}P_q$
on retained $q$. Cauchy with weights
$r^{2q}/(1+r^2)^{j_J}$ and Parseval bound its
square by
\[
       L^{-d_0\lambda_0\ent(z')+o(1)}
       \int_0^{2\pi}\frac{|\Pi(r e^{\ii\phi})|^2}
                              {(1+r^2)^{j_J}}\frac{\dd\phi}{2\pi}.
\]
Indeed the other Cauchy factor uses
$z'^{2q}(1-z')^{2(j_J-q)}(1+r^2)^{j_J}r^{-2q}
=z'^q(1-z')^{j_J-q}$,
and we have $O(\ell)$ coefficients at typical counts.
In the expectation of the positive integral drop
the restriction on $j_J$. With $g_p'$ the position
probability, the local factors become
\[
               1+2g_p'\sqrt{z'(1-z')}\cos(\phi-\xi\log p).
\]
Their product is bounded uniformly in $\phi$ by
\eqref{eq:mertens} and integration by parts since
$|\xi|\log p\ge1$ throughout the piece.
This gives \eqref{eq:piece}.

\subsect{Summing the pieces}
For $L^{-c}\le|\xi|\le1$ write $|\xi|=L^{-w}$.
Use \eqref{eq:top} and \eqref{eq:piece} independently
on the pieces above $L^w$ in logarithms, and bound
the other transforms by one. The result is
\begin{align*}
 \E[\ind_\cT|\hs{\widetilde\nu}_i(\xi)|^2]
       &\ll L^{-E_i(w)+3\epsilon+o(1)},\\
 E_i(w)&=(1-c)\Rfour+2(c-\max(\eta,w))\ent(v_i)
                      +(b-\max(a,w))_+\ent(t_i).
\end{align*}
The loss allows a partial piece in each range.
On $[0,\eta]$, $E_i(w)+w$ is increasing since
$\ent(t_i)<1$, and on $[\eta,c]$ it is affine.
At zero and $c$ the values exceed one by
\eqref{eq:spreadcond} and $\Rfour>1$. Choose
$\epsilon$ small enough to leave a fixed positive
margin over one after subtracting $3\epsilon$.
Integration with $\ell L^{-w}\dd w$ gives $o(1)$
in \eqref{eq:spread2}. For $1\le|\xi|\le L^{20}$
all pieces contribute and we use $E_i(0)>1$ and
the uniform decay of the windows. Beyond $L^{20}$
their decay alone suffices. This proves the lemma.
\end{proof}

%% file: application.tex
\section{Returning to the original divisors}\label{sec:application}

\subsect{It suffices to keep the product list}
We prove sufficiency in Theorem~\ref{th:ends}, which
also supplies Theorem~\ref{th:small} by ignoring the
large parts and enlarging $Z$ as necessary. First
we need only prove, uniformly for $|G|,|A_1|,|B_1|\le1$
and $i=0,1$,
\begin{multline}\label{eq:suffices}
   \ExpX G(P(n)_{\le Z})\lambda(P(n))^i A_1(d^+)B_1(r^+)\\
       =\ind_{i=0}\,\E G(D_0R_0)\mix{A_1}\mix{B_1}+o(1).
\end{multline}
Indeed apply \eqref{eq:fresh} with $a=\log z$, $b=T$.
By \eqref{eq:separate} the variation tends to zero.
Both large parts and the small product are known from
$O_0$. Thus we may draw the assignments up to $z$
above $y$ by fair coins and use the signs
$\lambda(P(n))\tau,\tau$. After integrating the new
coins and $\tau$, the small test depends only on
$P(n)_{\le Z}$ and $\lambda(P(n))$. Expand it on
the two functions of the product sign, one and the
sign itself. Formula \eqref{eq:suffices} supplies
an independent uniform product sign and the product
list $D_0R_0$. On this list the fresh assignments
give precisely the two independent Poisson variables
at each $y<p\le z$ if the copies are assigned
independently, by binomial splitting. The cost of
assigning all copies together is $o(1)$ by summing
the probabilities of repetitions. The product sign
times $\tau$, paired with $\tau$, gives the two
independent uniform signs. This proves the deduction.
Necessity was proved in \eqref{eq:necessary}.

\subsect{The choice of parameters}
There are two requirements. The reassignment of the
primes must allow a new interval of bounded length
in $x$, and the new weights must permit the progression
estimate. For \eqref{eq:bcd} use $0<t,v<1/2$.
In \eqref{eq:D} take the intensities
$1-t,2(1-v)$ on $\cB,\cC$, and in \eqref{eq:V}
take $t,2v$ respectively. Use $H_s=\delta U$.
The conditions are
\begin{align}
  E&=(1-c)\Rfour+2m\ent(v)+s\ent(t)>1,\nonumber\\
  d_*&=s\rate(1-t)+m\rate(2-2v)<\beta,\nonumber\\
  b_*&=\eta-s+s\rate(t)+m\rate(2v),\label{eq:cond}\\
  N(0)&=(1-\gamma-st+m(1-2v))\Rfour>1+\beta+b_*,
                                                              \nonumber\\
  N(w)+w&>1\qquad (0\le w<1).\nonumber
\end{align}
For the definition of $N$ enclose the two ranges
in slightly wider exponent endpoints than $a,c$ if
needed, with $0<\gamma<a$.

To check feasibility note that
\[
   \rate(t)+\rate(1-t)=1-\ent(t),\qquad
   \rate(2v)+\rate(2-2v)=\Rfour-2\ent(v).
\]
Thus for $T_0=st+2mv+1-c$ we have
\begin{equation}\label{eq:identity}
        N(0)-b_*-d_*
              = E+\Rfour(1-T_0)-\eta-\Rfour\gamma.
\end{equation}
By concavity $E\le(2-\eta)\ent(T_0/(2-\eta))$,
using masses $s,2m,2(1-c),\eta-s$ at $t,v,1/2,0$.
Put
\[
                     u_\eta=\frac{1-\eta/\Rfour}{2-\eta}.
\]
It lies in $(1/5,1/2)$ and decreases with $\eta$.
The maximum for $0\le u\le1/2$ of the smaller of
\[
 (2-\eta)\ent(u),\qquad
 (2-\eta)\ent(u)+\Rfour(1-(2-\eta)u)-\eta
\]
is at $u=u_\eta$. The first function increases to
that point and the derivative of the second is negative
from there since $\log((1-u)/u)<\Rfour$.
The value decreases strictly from $\Rfour>1$ to
a number below one as $\eta$ goes from zero to one.
This proves uniqueness in \eqref{eq:eta}. The numerical
bounds there follow, for instance, by summing
$2\sum_{j=0}^{85}x^{2j+1}/(2j+1)$ for $\log t$
with $x=(t-1)/(t+1)$ and bounding the error by
$2|x|^{173}/(173(1-x^2))$.

For $\eta<\etaop$, take $t=v=u_\eta$, then
$a,\gamma$ small, $b$ close to $\eta$ and $c$ close
to one from below. Both $E$ and $N(0)-b_*-d_*$
tend to $(2-\eta)\ent(u_\eta)>1$. We fix interior
parameters with strict inequalities and take
$d_*<\beta<N(0)-1-b_*$. For $b\le w<1$ all
intensities in the integral \eqref{eq:N} are at least
one, so $N(w)+w>1$. On $[0,a]$ use
$N(0)-a\Rfour>1$ for small $a$, and on $[a,b]$
use affinity. For example $\eta=0.53$ permits
\[
  a=0.000005,\quad b=0.529995,\quad c=0.99999,\quad
  t=v=0.42,\quad \gamma=0.000001,\quad \beta=0.06108 .
\]
Here $E>1.0000226$, $d_*<0.060869$ and
$N(0)-1-b_*>0.061289$. The optimization concerns
these two estimates for the chosen weights.

\subsect{The change of interval on actual factorizations}
For $i=1$ we prove cancellation, and for $i=0$
we prove that we may subtract the product of the
large-part means. In the latter case the answer
then follows from the unsigned law. Write
\[
  B(d,r)=
  \begin{cases}
     \lambda(dr)G((dr)_{\le Z})A_1(d^+)B_1(r^+)&i=1,\\
     G((dr)_{\le Z})\{A_1(d^+)B_1(r^+)-\mix{A_1}\mix{B_1}\}&i=0 .
  \end{cases}
\]
It suffices to prove a sum $o(X)$ with this weight.
By Section~\ref{sec:unsigned}, a boundary of length
$\epsilon'$ in $u_d$ costs $O_{P,\delta}(\epsilon' X)+o(X)$.
We may therefore use a nonnegative smooth compactly
supported density $\psi$ of mass one and replace our
interval by the weight
$U\psi_U(x)=\psi(x/U)$ with $\psi_U(x)=U^{-1}\psi(x/U)$,
since $u_d=1-x/U+O_P(1/U)$. General smooth weights
follow by scaling and linearity.

Discard repetitions in the three ranges
\eqref{eq:bcd} by \eqref{eq:div}--\eqref{eq:square}.
Let $j_{\cB}(r)$ and $j_{\cC}(r)$ denote the numbers
of positions in $r$ in those ranges. The initial sum
over $dr=P(n)$, $n\in XJ$, uses
\begin{equation}\label{eq:initial}
    B(d,r)\,U\,\ind_{p\nmid r\ \text{for all }p\le y,\ p\notin\cB}
                         \ind_{j_{\cB}(r)=0}\psi_U(x).
\end{equation}
The first three factors are invariant under all
reassignments in the three ranges. The key point
here is the prior reduction to the product list
in \eqref{eq:suffices}.

Before expanding lists restrict the total number of
positions in $\cB,\cC,\cD$ on the product to $C_5\ell$
for a sufficiently large fixed $C_5$. This restriction
is invariant. On actual lists the positive bounds
below, including the exponential factors before the
individual count cutoffs, are dominated by a power
of $L$ times $C_6^{\omega(P(n))}$ per factorization,
for a fixed $C_6$. Here $\omega$ counts distinct
prime factors. Multiply the bound by
$2^{\omega(P(n))-C_5\ell}$ on the discarded tail and
use \eqref{eq:div} with a larger fixed moment.
This saves any prescribed power of $L$ by increasing
$C_5$. The model has the same tail bound by
exponential moments. Thus every weight to which we
apply the list comparison is bounded by a fixed
power of $L$ even on formal lists. We may remove
the restriction in the resulting positive estimates.

First replace $\ind_{j_{\cB}(r)=0}$ by
$t^{j_{\cB}(r)}(1-t)^{j_{\cB}(d)}$.
In each group redistributing just $\cB$, start
from all those positions in $d$. The new weights
sum to one and displace $x$ by at most $\ell^2 L^b$
on the retained lists, of size at most $\ell^2$ for
large $X$. For the original
assignment only $|x|\ll U$ is now relevant. Counting
there with the full sieve, the mean value theorem
bounds the cost by $O(X\ell^2 L^b/U)+o(X)=o(X)$.

Next replace $\psi_U(x)$ by
\begin{equation}\label{eq:changed}
       (2v)^{j_{\cC}(r)}(2(1-v))^{j_{\cC}(d)}
                          \psi(x-U-\log K).
\end{equation}
Here the displacements need not be small compared
with $U$. Use \eqref{eq:charge} on all three ranges
for the difference of the two weights. The group
average on the right of that calculation, before
the invariant factors, is
\[
       2^{-j_{\cB}(dr)}
          \{\nu_0*\psi_U-\nu_1*\psi(\cdot-U-\log K)\},
\]
where the two sets of selection probabilities are
$(t,1/2,1/2)$ and $(t,v,1/2)$ in $\cB,\cC,\cD$.
Indeed each new factor of two on $\cC$ cancels
the original fair probability, and on $\cB$ the
common factor $2^{-j_{\cB}(dr)}$ remains.
The local initial weight $2^{-j_{\cB}(dr)}$ has mean
$\asymp L^{-s}$ by \eqref{eq:gp} and changes the
activation probabilities on $\cB$ to
$2/p+O(1/p^2)$ after normalization. On the other
two ranges they are $4/p+O(1/p^2)$. The absence
outside $\cB$ in \eqref{eq:initial} costs $O_P(L^s/H_s)$,
cancelling the remaining scale factor up to a constant
since $U/H_s=1/\delta$. Thus the absolute error is
at most a constant times $X$ times the left hand
side of \eqref{eq:spread}, plus $o(X)$. Both selection
laws meet \eqref{eq:spreadcond} by \eqref{eq:cond},
and both densities satisfy the support and Fourier
requirements. This proves the replacement.

\subsect{The final weights}
Under the new positive weights the counts on $d,r$
in $\cB$ have respective means
$(1-t)x_{\cB}+o(1),t x_{\cB}+o(1)$, and in $\cC$
they have means $2(1-v)x_{\cC}+o(1),2v x_{\cC}+o(1)$,
where $x_{\cB},x_{\cC}$ are the sums in \eqref{eq:D}.
Their variances are $O(\ell)$ by the tilted local law.
Thus we may impose the four cutoffs of \eqref{eq:D}
at cost $o(X)$ using the positive counts. The
exponentials in $D(d)D_r(r)$ cancel on $\cC$, and
on $\cB$ give $e^{x_{\cB}}$, cancelled by the
exponential in $C_X$ of \eqref{eq:V}. We have reached
the sum with weight
\begin{equation}\label{eq:last}
       \delta^{-1} B(d,r) D(d)V_0(r)\psi(x-U-\log K).
\end{equation}
Restore repetitions at negligible cost by the
pointwise bounds after truncation. Replacing
$\sqrt{P(n)}$ by $\sqrt A\,n$ in the bump costs
$o(X)$ by the positive estimates. Its argument now
equals $\log(\sqrt A(n/X)/(r/Y_0))$. This gives
a fixed smooth test on the compact ranges in
Theorem~\ref{th:roots}, inserting cutoffs equal to
one where needed. Apply the conclusion of
Section~\ref{sec:module} with $\Phi(s,t)=G(st)$.
For $i=1$ the sign stays in the sum and for $i=0$
the difference of the large-part tests has zero
main term. In both cases the sum in \eqref{eq:last}
is $o(X)$. Restoring the endpoints proves
\eqref{eq:suffices}, and hence both theorems.

\subsect{An implication for distinct arguments}
We end by making explicit one hypothesis that would
remove the change of measure in our application.
For $U=L^\eta$, $0<\eta<\etaop$, suppose that
$Z_0\ge0$, $W_0>1$, $\max(Z_0,W_0)=O(U)$ and
\begin{equation}\label{eq:hyp}
 \sup_{|\alpha|,|\beta'|\le1}
 \left|\sum_{\substack{a,c\le Xe^{-Z_0}\\ac\le X^2e^{-W_0}}}
   \alpha(a)\beta'(c)
    \left(\frac1X\#\{X<n\le2X:ac\mid P(n)\}
                     -\frac{\rho(ac)}{ac}\right)\right|=o(1).
\end{equation}
Then for $f=\lambda$ or $\mu$ and every fixed $T_2>0$,
\begin{equation}\label{eq:condconcl}
         \sup_{|\phi|\le1}\left|\frac1X\sum_{X<n\le2X}
                 f(P(n))\phi(P(n)_{\le\exp(T_2 U)})\right|=o(1).
\end{equation}
Indeed use \cite[Theorem 1.2, (1.6)]{Rigidity}
with weights $X^{-1}\#\{X<n\le2X:P(n)=m\}$,
$\delta=T_2$, $I=[1,2]$, and the test $f(m)$
times the given function of the part up to
$\exp(T_2U)$, ignoring the other two list arguments.
The left side of that comparison tends to zero by
Theorem~\ref{th:small} with \eqref{eq:mass} and the
squarefree observation following \eqref{eq:product}.
On the right the average in \eqref{eq:condconcl}
has coefficient $e^{-\eul}/T_2\ne0$. This gives
the assertion. The hypothesis \eqref{eq:hyp} is
unproved here. In particular the unconditional
cancellation on the triples does not give the
ordinary mean of $\lambda(P(n))$.

%% file: precision.tex
\section{List estimates at a single prime count}\label{sec:precision}

We now turn to Theorem~\ref{th:distinct}. The
probability of one central count will be of order
$\ell^{-1/2}$ after a change of weight. An error
$o(1)$ in the list law could cover the entire
event. In fact, in a second moment we shall need
the precision of \emph{three} simultaneous counts.
We first give the estimate that preserves these
factors in a comparison with independent local data.

\subsect{A finite inequality}
In the notation of \eqref{eq:expansion} denote the
operation of inversion in block $i$ alone by $T_i$,
leaving the other blocks unchanged. Number the blocks
$0,\ldots,m$. Put
\[
  E_i=3^{b_i+1}\binom{|S'_i|}{b_i+1},\qquad
                    T_{>i}=\prod_{j>i}T_j .
\]
Thus $T_i$ acts by the identity when $E_i=0$, and
otherwise its norm at this list is at most $E_i$.
Operators on different blocks commute.
Suppose $|F|\le1$ and $F$ vanishes unless
\begin{equation}\label{eq:cube}
     \left\|z+\sum_i C_i(S'_i)\right\|_\infty\le h,\quad
           \|C_i\|_\infty\le D_i,\qquad h\ge0 .
\end{equation}
The vectors have dimension $r_0$, possibly zero.
The target and the initial counts are absorbed
in $z$. Allow a weight $W=\prod_i W_i(S'_i)$ where
$0\le W_i\le C_*$ for a fixed $C_*\ge1$. Set
\[
   U_i=C_*^{i+1}\prod_{j>i} W_j\,
     \ind_{\|z+\sum_{j>i}C_j\|_\infty\le h+\sum_{j\le i}D_j}.
\]

\begin{lem}\label{lem:inv}
We have the pointwise bound
\begin{equation}\label{eq:inv}
       \left|WF-\left(\prod_i T_i\right)(WF)\right|
           \le4\sum_i E_i\prod_{j<i}(1+3E_j)\ T_{>i}U_i .
\end{equation}
The terms on the right can have either sign.
\end{lem}
\begin{proof}
If all $E_i=0$ both sides vanish. Otherwise let $k$
be the last index with $E_k>0$. The $k$th summand
before the factor four is $E_k\prod_{j<k}(1+3E_j)U_k$.
The left hand side is at most
$2U_k\prod_{j\le k:E_j>0}E_j$. Indeed any nonzero
evaluation on sublists through $k$ requires the
enlarged condition in $U_k$. For $i<k$, likewise
\[
         |T_{>i}U_i|\le U_k\prod_{i<j\le k:E_j>0} E_j
\]
by the triangle inequality for the omitted counts.
If $U_k=0$ this suffices. Otherwise each earlier
nonzero summand divided in modulus by the $k$th is
at most $3^{-d_i}$, where $d_i$ counts the indices
$j$ with $E_j>0$ in $[i,k)$. Their sum of ratios is
at most $\sum_{l\ge1}3^{-l}=1/2$. This gives
\eqref{eq:inv}, including the factor four.
\end{proof}

\subsect{Comparison at a fixed power of $X$}
Use the first row of \eqref{eq:prec} and now
$Z=X^{1/B_2}$ with $B_2$ a sufficiently large
\emph{fixed} number. Keep the blocks of
Section~\ref{sec:records}, taking
\[
        b_i=\lceil c_1 B_2\,2^{i/2}\rceil,\qquad
                       D_i\ll B_2\,2^i,
\]
with a small fixed $c_1>0$. The latter bounds
apply to fixed linear combinations of counts of
prime divisors in a block on integers of size
$X^{O(1)}$, including numerators with denominators
supported on smaller primes. Cap the counts at
these bounds also on formal lists. In the applications
where caps are used we will remove them in the model.

Write $S_0$ for the scale of the box and use $U_0^*$
for a nonnegative initial weight bounded by a fixed
power of $L$, of model mass at most $S_0 A_0$.
In this section write $\E$ for integration in the
model after division by $S_0$. Initial observations
may include independent auxiliary randomness. Suppose
in the model, for every $i$ and $D'\ge1$,
\begin{equation}\label{eq:suffix}
 \E U_0^*\prod_{j>i}W_j\,
      \ind_{\|z+\sum_{j>i}C_j\|_\infty\le D'}
      \ll A_0(D')^{r_0}\ell^{-r_0/2}+O_N(L^{-N}).
\end{equation}
This only asks for concentration after dropping the
first blocks. All the upper blocks are independent
conditional on the initial observations, with bounded
expected numbers of activations.

\begin{lem}\label{lem:fixed}
Take the data of Lemma~\ref{lem:compare} with the
block sizes and weights above. Allow $X^{o(1)}$ real
cuts per record as there, also for the count conditions
and their enlargements. For a test $U_0^*WF$ as above
with $h=O(1)$, the difference between count and model is
\begin{equation}\label{eq:loccompare}
     O\left(S_0 A_0\ell^{-r_0/2}
                      \exp(-c_2 B_2\log B_2)\right)
                      +O_N(S_0L^{-N})
\end{equation}
for a fixed $c_2>0$. With a remainder $O(L^{-\xi})$
in \eqref{eq:suffix}, $\xi>0$, one may instead use
$O(S_0L^{-\xi/2})$ for the last term.
In the basis calculation \eqref{eq:basis} this applies
on dyadic ranges with $|\log(r/X)|\le L/100$.
\end{lem}

\begin{proof}
The expansions on \emph{both} sides of the comparison
we need are the finite inversion and the right hand
side of \eqref{eq:inv}. In each block we prescribe at
most $b_i+1$ positions, so \eqref{eq:budget} becomes
$\exp(O((c_1+B_2^{-1})L))$. This gives
$X^{O(c_1+B_2^{-1})+o(1)}$ terms and classes including
the squared moduli and the initial expansion.
Choose $c_1$ small and then $B_2$ large enough to
keep the power saving in the grid and class errors.
In the extended range of \eqref{eq:basis} we still
have $X^{0.99}\ll Y\ll X^{1.01}$,
$Z_1=\max(X,Y)$ and the same compact bounds in
the scaled variables. Thus both errors after
\eqref{eq:vol} retain a fixed saving there too.
There are $O(\log\ell)$ blocks, so $C_*^{m+1}$
costs at most a fixed power of $\ell$. The
local absolute costs of the coefficients in the
initial remainders are still $\ell^{O(1)}$, by a
fixed constant per prescribed position and summation
of $1/p$ above $e^T$. Thus all the expansions transfer
at cost $O_N(S_0 L^{-N})$.

It remains to integrate \eqref{eq:inv} in the model.
Write $\E_0$ for expectation conditional on the
initial data. We have
\[
                 \E_0 E_i\le \lambda_i=
                        C_3^{b_i+1}/(b_i+1)! .
\]
The product of $1+3\lambda_j$ is bounded.
For $\E_0|T_{>i}U_i|$ use $\E_0 U_i$ if all
subsequent blocks act by the identity, dropping
this condition in the bound. Otherwise sum over
the last index $k>i$ with $E_k>0$ as in
Lemma~\ref{lem:inv}. This adds at most
\[
            \sum_{k>i}\lambda_k
                     \prod_{i<j<k}(1+\lambda_j)\,\E_0 U_k.
\]
Use \eqref{eq:suffix} at radii $O(1+B_2 2^k)$
and the bound
\[
    \sum_i\lambda_i C_*^{i+1}(1+B_2 2^i)^{r_0}
                       \ll\exp(-c_2 B_2\log B_2).
\]
Since \eqref{eq:inv} holds also on the actual lists,
the comparison of its right hand side pays for
the difference there as well. This proves the lemma.
\end{proof}

\subsect{Weights for the new centre}
Henceforth \eqref{eq:scales} is replaced by
\[
  S=L/\ell^{20},\qquad S<T=L/\ell^4<\log Z=L/B_2,
                          \qquad 2\theta=\nu .
\]
Use the functions
\begin{align}
  J(v,w;m)&=\#\{p\mid m:v<\log p\le w\},\nonumber\\
  \cQ(v,w;m)&=(w/v)^{1-\theta}\theta^{J(v,w;m)},\qquad
  \cQ(v;m)=(L/v)^{1-\theta}\theta^{J(v,\infty;m)}.
                                                      \label{eq:tilt}
\end{align}
In particular
\begin{equation}\label{eq:dom}
  \cQ_Z(m)=\cQ(S,\log Z;m),\qquad
  \cQ(S;m)\le B_2^{1-\theta}\cQ_Z(m).
\end{equation}
For $L^\xi\le v\le w\le L$ with fixed $\xi>0$
the expectation of $\cQ(v,w)$ for a primitive
column, or in \eqref{eq:wn} up to $e^w$, is
$1+O_N(L^{-N})$ by \eqref{eq:mertens}.
At a split prime in the range, the new probability
of activation after normalizing the weight is
$2\theta/p+O(1/p^2)$.

Here is how we apply Lemma~\ref{lem:fixed}.
Use at most four directions, distinct modulo the
primes above $e^T$. On each, the factor
$\cQ(T,\log Z)$, if present, contributes at most
$2^{1-\theta}$ per block. In the model the
directions may be treated independently at these
primes, up to $O_N(L^{-N})$ by the sum of the
$O(1/p^2)$ errors in the local laws. The maximum
of the product of these weights is $\ell^{O(1)}$.
Thus every product left after dropping initial
blocks has mean $1+O_N(L^{-N})$. Here we suppose
a direction receives only one such factor.
Directions given by independent reference data
can be treated as additional random variables
outside the inversion.

To verify \eqref{eq:suffix} we will reserve, in
the initial observations, a range
\begin{equation}\label{eq:freerange}
           L^{c'}<\log p\le L^{c''},\qquad
                        \eta<c<c'<c''<1 .
\end{equation}
When the directions are distinct there, with no
restrictions on this range apart from independent
weights $\cQ$ and the counts in question, the
counts have independent Poisson laws of means
$\theta(c''-c')\ell+o(1)$ to error $O_N(L^{-N})$.
Indeed we may use the exact sums of the tilted
probabilities and sum the squares of the probabilities
to bound the error. The largest point mass is
$O(1/\sqrt\ell)$. A fixed linear map of rank $r_0$
on these counts gives \eqref{eq:suffix} by fixing
all coordinates outside a nonsingular minor. This
works for every independent shift, also with
some high counts capped. We can remove the caps
in the model at the cost in \eqref{eq:loccompare}.
Each overflow has the same factorial bound as
above, with an enlarged constant, and after fixing
the upper lists we can still use the same minor
with either shift.

For example, on one dyadic interval of $r$ in
\eqref{eq:vol} use the weights in \eqref{eq:tilt}
starting at $H_s$ on each column. The event that
$J(H_s,\log Z;d)+J(H_s,\log Z;r)$ takes a prescribed
value costs $O(X/\sqrt\ell)$, with the factor
$O(1/H_s)$ in addition if we require $P^-(r)>y$.
The small sieve here is evaluated in the initial
observations. We may also impose the count of distinct primes in
the union of the two lists. Use that count in each
block, counting a common prime once, and use the same
concentration bound on \eqref{eq:freerange}. There the
error from the independent laws is $O_N(L^{-N})$.
The same upper bounds hold with a prescribed $k_n$,
since the primes above $Z$ add $O(B_2)$ possibilities
and we can fix one sufficiently large absolute $B_2$
in \eqref{eq:dom}. In applying this majorant to the
actual weight, a prime $p>y$ common to the two
columns is negligible by
\eqref{eq:div}--\eqref{eq:square}, or up to $Z$
by the same list comparison with the repeated
prime specified. We will give the details on
repetitions with multiplicity in Section~\ref{sec:incidences}.

%% file: tilt.tex
\section{Norm averages at the new centre}\label{sec:tilt}

Take
\[
  0<\gamma<a<b<\eta<\zeta<c<1,\qquad
   s_0=b-a,\quad m_0=c-\eta,\qquad 0<t,v<1/2.
\]
Use $\cB,\cC$ as in \eqref{eq:bcd} with the lower
endpoint on $\cC$ now $H_s$, so the logarithms are in $(L^a,L^b]$ and $(H_s,L^c]$.
For $D_0$ use \eqref{eq:D} with intensities
$1-t,\nu(1-v)$, for $V_0$ use \eqref{eq:V}
with intensities $t,\nu v$. Put
\begin{equation}\label{eq:newD}
   D(d)=D_0(d)\cQ(L^c,S;d),\qquad
   V(r)=V_0(r)\cQ(L^c,S;r).
\end{equation}
There is no count restriction on the added ranges.
Write
\[
   s(m)=m_{\le Z_\zeta},\qquad j(m)=J(H_s,\log Z;m),
   \qquad j_0(m)=J(H_s,S;m),\qquad
            b_h(m)=\ind_{j(m)=h}.
\]
In this section $w$ denotes $a_\K$ or $\rho$.
We allow an additional fixed coprimality condition
in each weight. In the harmonic law \eqref{eq:wn}
up to $e^S$ both weights have bounded mass and
first moment of the log of the integer $O(S)$.
Indeed for $D$ use \eqref{eq:Dmoment} and the tilted
probabilities above. For $V$ the product of the
exclusions has order $1/C_X$ by \eqref{eq:mertens}
and the ordinary Mertens theorem. The same moment
bounds with $S$ changed to $S'\ge S$ hold as far
as $e^{S'}$, allowing also $\cQ(S,S')$ when
$S'\le L$.

Let $A$ be a fixed bounded continuous test of finitely
many ranked coordinates, unchanged on deleting all
entries below some fixed positive threshold. We
include $A=1$. Put
\begin{equation}\label{eq:cA}
        c_\theta=\frac{e^{\eul(1-\theta)}}{\Gamma(\theta)},
               \qquad C_A=c_\theta\,\E A(\PD(\theta)).
\end{equation}

\begin{lem}\label{lem:profiles}
Take $|\log(Y/X)|\ll\ell$, $1\le u\le2$. For
$M=D$ or $V$ and $|\Phi|\le1$,
\begin{equation}\label{eq:profile}
 \sum_{Y<m\le uY} w(m)M(m)\Phi(m_{\le e^S})
                \{\cQ(S;m)A(\parts(m))-C_A\}=o(Y).
\end{equation}
For $w=a_\K$ and $M=D$, uniformly for $|A_1|,|\phi|\le1$,
$h\in\mathbb Z$ and along every integer sequence
$\Delta_h=o(\sqrt\ell)$, we also have
\begin{equation}
  \sum_{Y<m\le uY}w(m)D(m)\cQ_Z(m) A_1(m_{>Z})
            \phi(s(m)) \big(b_{h+\Delta_h}(m)-b_h(m)\big)
                                      =o(Y/\sqrt\ell).\label{eq:prescribed}
\end{equation}
All errors are uniform in $u$ and the tests other
than $A$. In \eqref{eq:prescribed} we keep $B_2$ fixed.
\end{lem}

\begin{proof}
\subsect{Two elementary averages}
For $\log Y'\asymp L$ and any test $|R'|\le1$
of the part up to $e^{T'}$, $T'=L/\ell^{13}$, we have
\begin{equation}\label{eq:convl}
 \frac1{Y'}\sum_{Y'<m\le uY'} w(m)M(m)R'(m)
       =C_w(u-1)\E[M R']+O_N(L^{-N})
\end{equation}
in the harmonic model up to $e^{T'}$.
Indeed the convolution in Section~\ref{sec:centres}
is needed here only for these primes. At
$1-\ell^4/L$ the absolute cost of the correction
series for the local data, including $M R'$, is
$L^{O(1)}$ since $T'\ell^4/L=o(1)$. Terms of
index above $\sqrt{Y'}$ give a negligible harmonic
tail. Below it use the summatory estimate for
$a_\K$ from that section. The estimate applies
also to $R'$ equal to the log of the observed part
truncated at $3L$, with unchanged order of error.
Its weighted mean is $O(T')$.

For the other average use the product
\[
       \prod_{p\le x}\sum_{j\ge0}w(p^j)p^{-j}
                            \sim C_w e^\eul\log x .
\]
This follows from the Euler factors for $a_\K$,
the fixed modifications for $\rho$ and Mertens'
theorem in fixed progressions. Take $x=X$ or $Z$.
With $\cQ(S,\log x)$, the list of $\log p/\log x$
above $S/\log x$, with multiplicity, converges in
law in $\ell^1$ to the points $\bT_{0,\theta}$ of
a Poisson process of intensity $\theta\dd x/x$ on
$(0,1]$, ranked in decreasing order. On compact
subintervals use \eqref{eq:mertens} and independent
Poisson approximation. Repetitions have negligible
probability, and the expected mass below $\xi$ is
$O(\xi)+o(1)$. The limiting sum $Z_0$ has a density,
since the first point has density $\theta x^{\theta-1}$
and the ratio of the remaining sum to this point is
independent of it by the exponential gaps on the
logarithmic scale.

For $0<z\le1$ we have $\Prob(Z_0\le z)=p_0z^\theta$,
by excluding points above $z$ and scaling. Moreover
\[
       \E e^{-u Z_0}=\exp\left(-\theta
                 \int_0^u\frac{1-e^{-x}}x\dd x\right)
                    \sim e^{-\eul\theta}u^{-\theta}
\]
as $u\to\infty$, whence
$p_0=e^{-\eul\theta}/\Gamma(1+\theta)$.
Conditional on $Z_0=z$, for almost all $0<z<1$,
the ranked list has law $z\PD(\theta)$. To see
this, choose a point with probability proportional
to its length. The joint density in the sum $z$
and the chosen length $x<z$ is $\theta/z$ times
the density of $Z_0$ at $z-x$, by adding a point
with intensity $\theta\dd x/x$ and giving it
probability $x/z$. The same identity with the
remaining configuration retained follows by summing
over the number of points above $\epsilon$ and
letting $\epsilon\downarrow0$. Thus $x/z$ has
density $\theta(1-v)^{\theta-1}$ at $v$ and the
rest has the process law conditional on its sum.
Iteration gives the assertion. Consequently, writing
$\sqcup$ for ranked union,
\begin{equation}\label{eq:insert}
  \E[\ind_{Z_0<1} A(\bT_{0,\theta}\sqcup\{1-Z_0\})]
                        =p_0\,\E A(\PD(\theta)).
\end{equation}
Indeed, given $Z_0<1$, the sum has the law of the
fraction left after the first choice from $\PD(\theta)$.

\subsect{Inserting a prime}
In the first term of \eqref{eq:profile} insert
$\log m/\log Y$, keeping in $\log m$ just the
simple primes $p>e^{T'}$. The cost divided by $Y$
is
\[
   \ll \ell^{20(1-\theta)}(1+T')/L+O_N(L^{-N})
                                             =o(1/\sqrt\ell)
\]
by \eqref{eq:convl} and \eqref{eq:dom}. The powers
$p^j$, $j\ge2$, cost $O_N(L^{-N})$ even with the
maximum of the weights, by the summatory estimate
and $w(p^j m)\le 2w(m)$ at good primes.

Write $m=pl$, so $l\le2Y e^{-T'}<X$. The prime
produces a factor $\theta$ and changes neither
$M$ nor $\Phi$. We can drop $p\nmid l$ at the same
cost as for repetitions and use
$(1-(\log l)/L)_+$ for the position of $p$ with
uniform error $o(1)$ in $A$. Sum $w(p)\log p$ on
$(Y/l,uY/l]\cap(e^{T'},\infty)$ by the fixed-character
prime number theorem. The error is $O_N(L^{-N}Y/l)$
for every $N$. After division by $Y$ the factor
multiplying the harmonic sum over $l$, apart from
$\theta$, is
\[
             \frac{(u-\max(1,l e^{T'}/Y))_+}{\log Y}.
\]
Thus we can sum in the harmonic product up to $X$,
using $\cQ(S,L;l)$. In the test of size we can
use $(u-1)\ind_{\log(l_{>e^S})<L}$ for the numerator.
Indeed the low part has weighted logarithmic
moment $O(S)$, and the law of $Z_0$ is continuous.
The same reasoning bounds the sum with absolute
values by $O(1)$, justifying the replacement in $A$.
By independence and \eqref{eq:insert} the first
term of \eqref{eq:profile} divided by $Y$ is therefore
\[
    C_w(u-1)\E[M\Phi]\, e^\eul\theta p_0
                          \E A(\PD(\theta))+o(1).
\]
Since $e^\eul\theta p_0=c_\theta$, \eqref{eq:convl}
gives \eqref{eq:profile}.

\subsect{The difference of two point probabilities}
For \eqref{eq:prescribed} reserve
\begin{equation}\label{eq:free2}
                         L^{c'}<\log p\le L^{c''}
\end{equation}
as in \eqref{eq:freerange}. These primes are invisible
to $\phi$ because $\zeta<c<c'$. Their tilt is
$\theta$ without cutoffs. In the harmonic product
their count gives concentration $O(1/\sqrt\ell)$ at
any integer.

Separate $m=qv'$, $q=m_{>Z}$. For fixed $0<\epsilon<1/2$
the part $v'\le2 Z^\epsilon$ costs $O(\epsilon^\theta
Y/\sqrt\ell)$. Indeed for given $v'$ use
\eqref{eq:roughbasic} with $W=Z$ to count $q$ at
cost $O(Y/(v'\log Z))$. Sum harmonically in $v'$
with the product up to $2Z^\epsilon$, which includes
both ranges. Its mass is $O(\epsilon\log Z)$, the
unused normalization in $\cQ_Z$ costs
$O(\epsilon^{\theta-1})$, and we retain the indicated
concentration. This bounds in particular all $q$
with $Y'=Y/q< Z^\epsilon$.

For the other $q$ with $Y'\ge Z^\epsilon$ we have
$\log Y'\asymp_{\epsilon,B_2} L$. It suffices to
obtain $o(Y'/\sqrt\ell)$ for the sum in $v'$,
since $\sum_{q\le2Y,\ P^-(q)>Z}w(q)/q\ll_{B_2}1$.
Insert the logarithm and extract a prime as above,
now with $p\le Z$, $v'=pl$. The estimate from
\eqref{eq:convl} still bounds the discarded terms
after dropping the restriction on the largest
prime for the upper bound. The factor after summing
over $p$ and dividing by $Y'$ is now
\[
      \frac{\theta}{\log Y'}
        \{\min(u,lZ/Y')-\max(1,l e^{T'}/Y')\}_+ .
\]
In the test on $l$ use $j(l)+1$ for the count
and $s(l)$ for the small part.

In the harmonic product up to $Z$ omit the
reserved range in this size factor only. Its
logarithmic contribution is $O(L^{c''})$ in mean,
so the cost of a contribution above $T'$ is
$o(1/\sqrt\ell)$. Otherwise a change is possible
only in two boundary strips of logarithmic width
$O(T')$ for the other primes. Each strip has mass
$o(1)$ after normalization, uniformly in its location,
by the same continuous limit $Z_0$ as above. The
reserved range still supplies the factor $O(1/\sqrt\ell)$
there, for either count.

With the size factor now independent of this
range, use the difference of the two point masses
there. It is $O(|\Delta_h|/\ell)+O_N(L^{-N})$.
Indeed in Fourier inversion the Poisson characteristic
function on $[-\pi,\pi]$ is bounded by
$\exp(-c_3\ell x^2)$ and the difference factor
by $|\Delta_h x|$. This estimate is
$o(1/\sqrt\ell)$. Letting $\epsilon\downarrow0$
proves \eqref{eq:prescribed}.
\end{proof}

%% file: counted.tex
\section{Progressions at a prescribed count}\label{sec:counted}

The next estimate will allow us to compare the
probabilities of two different prime counts even
when some primes are too large to enter the list
comparison. For $D,V$ in \eqref{eq:newD} use the
new maximum exponents
\begin{align}
  d_*&=s_0\rate(1-t)+m_0\rate(\nu(1-v))+(1-c)(1-\theta),
                                                             \nonumber\\
  b_*&=\eta-s_0+s_0\rate(t)+m_0\rate(\nu v)+(1-c)(1-\theta).
                                                       \label{eq:newdb}
\end{align}
Indeed $\cQ(L^c,S)\le L^{(1-c)(1-\theta)}$.
In \eqref{eq:N} take $u$ equal to $1-t,\nu(1-v),\theta$
on $(a,b),(\eta,c),(c,1)$, respectively, and one
elsewhere. Assume \eqref{eq:rootcond}. Keep
$K=L^\beta$, $Y=XK$, $Y_0=X/K$.

Let $G=G(s(d),s(r))$, and allow
$G_0=G_0(s(d),s(r),j_0(d)+j_0(r))$. These tests
and $A_1$ below have modulus at most one. Let
$J_h=\ind_{j(d)+j(r)=h}$. With the conventions
of Lemma~\ref{lem:profiles} use one of the coefficients
\begin{equation}\label{eq:two}
  W(d,r)=
  \begin{cases}
     \cQ_Z(d) A_1(d_{>Z})\,G\,(J_{h+\Delta_h}-J_h),&\text{(i)},\\
     \{\cQ(S;d)A(\parts(d))-C_A\}\,G_0,&\text{(ii)}.
  \end{cases}
\end{equation}
Set $\iota=1,0$ in the two cases respectively.
Take $B_2$ large enough that $A$ ignores positions
at most $1/B_2$.

\begin{prop}\label{prop:counted}
For $F,l$ as in Theorem~\ref{th:roots}, with
$d=P(n)/r$, uniformly in the discrete tests and
levels above, for some $\xi>0$ independent of $B_2$,
\begin{multline}\label{eq:counted}
  \limsup_{X\to\infty}\frac{\ell^{\iota/2}}X
  \sum_r V(r)\cQ_Z(r)
     \sum_{\substack{z_1\bmod r\\ P(z_1)\equiv0\bmod r}}
      \left|\sum_{\substack{n>0\\ n\equiv z_1\bmod r}}
         F(n/X,r/Y_0)\,l(n,r,d)D(d)W(d,r)\right|\\
                          \ll \exp(-\xi B_2\log B_2).
\end{multline}
\end{prop}

\begin{proof}
We give the changes to Sections~\ref{sec:density}--\ref{sec:common}.
In particular we track the factors $\ell^{-\iota/2}$
through the two applications of Cauchy's inequality.
We may absorb fixed powers of $B_2$ in the exponential
by decreasing $\xi$. Write
\[
  R_d=\begin{cases}
          \cQ_Z(d)&(\iota=1),\\
          1+B_2^{1-\theta}\cQ_Z(d)&(\iota=0).
       \end{cases}
\]
This majorizes the high factors up to a constant
depending on $A$. In estimates for fixed $B_2$ one
can use $R_d\ll_{B_2}\ell^{20(1-\theta)}$ against
power savings in $L$, or savings of every power
of $\ell$.

\subsect{Positive counts}
On a compact as in \eqref{eq:positive}, the weights
$V(r)\cQ_Z(r)D(d)R_d$ have total mass
$O_{B_2}(X)$. Also
$\sum_{r\asymp Y_0}\rho(r)V(r)\cQ_Z(r)\ll Y_0$
by the column argument for \eqref{eq:mroot}, now
using Lemma~\ref{lem:fixed} with $r_0=0$ on this
column. In particular with $\cQ(S;r)$ in place
of $\cQ_Z(r)$ we have the same order of bound
by \eqref{eq:dom} at a fixed absolute cutoff.

For $0<k\ll K$, $e=P(n+kr)/r$, add $D(e)R_e$ and
require $j(d)+j(r),j(e)+j(r)\in\HH$ if $\iota=1$,
where $\HH=\{h,h+\Delta_h\}$.
The positive mass per shift is
\begin{equation}\label{eq:twopos}
                         \ll_{B_2} X/\ell^\iota.
\end{equation}
Indeed the three directions of Section~\ref{sec:progressions}
are distinct on all ranges supporting the count
weights. They have separate laws there with negligible
error. The possible dependences at smaller primes
do not affect the sieve on the third column.
Use \eqref{eq:suffix} on \eqref{eq:freerange} with
the two quotient counts after fixing the count of
the modulus. The independent shifts from later
blocks are allowed in Lemma~\ref{lem:fixed}.
This proof includes the same estimate with the
weight of $r$ omitted and the two quotient counts
prescribed separately. It keeps any relative volume
factor from the real intervals, up to $O_N(X L^{-N})$.
A diagonal $k=0$ costs $O(X L^{d_*+o(1)})$ by
the maximum of one $D$ and the high factors, which
suffices since $\beta>d_*$.

\subsect{An estimate for two norms}
Replace the data of $r$ in \eqref{eq:two} by
constants. Write $W_1(d)=D(d)W(d,r)$ with these
replacements. We claim \eqref{eq:angle} and
\eqref{eq:pair} with right hand sides
$o(V'^2/\ell^\iota)$ and $o(KY/\ell^\iota)$,
respectively, where $V'\asymp Y$ denotes the
norm scale in \eqref{eq:angle}. These are little
$o$ estimates at \emph{fixed} $B_2$.

First \eqref{eq:meanpos} for $X^{4/5}\le Y'\ll Y$
becomes, for the new coefficients and their positive
majorants with the indicated count restrictions,
\begin{equation}\label{eq:newpos}
             \ll_{B_2} (Y')^2/\ell^\iota
                                  +XY' L^{d_*+o(1)} .
\end{equation}
For $Y'\le X$ use \eqref{eq:ls} and the second
moment of $D$, bounded by its maximum times its
bounded mean. Otherwise the proof of \eqref{eq:meanpos}
uses determinants $O(Y'/X)=L^{O(1)}$. Per nonzero
determinant the cost is $O_{B_2}(Y'/\ell^\iota)$
by Lemma~\ref{lem:fixed} with $2\iota$ conditions,
one on each column when $\iota=1$. The argument
applies on any translated frequency block. It
preserves the relative volume of a norm boundary.

For the principal frequency use Lemma~\ref{lem:profiles}.
For the rest the matrix estimate \eqref{eq:matrix}
is needed only with tests on the initial list up
to $\low$, without the upper inversion of
Section~\ref{sec:density}. The extra factor
$\cQ(L^c,S)$ in $D$ is read by this list.
All its primes are above the determinants in the
variance proof, even for $H\le\exp(\ell^4)$.
Here $H$ is the auxiliary norm divided by $X$ in
Section~\ref{sec:duality}. For the determinants
in \eqref{eq:newpos} the smaller bound
$Y'/X\ll L^\beta$ suffices.
Its first moment is bounded and \eqref{eq:newdb}
bounds the second as just used. Separate the two
column laws on this range together with those on
$\cB,\cC$ before \eqref{eq:avgdet}, at negligible
cost by the sum of the $O(1/p^2)$ errors. The
auxiliary tuples in Section~\ref{sec:duality} use
disjoint primes. This proves \eqref{eq:density}
and \eqref{eq:matrix} as used here with the new
$d_*$. In particular the first-range error in
\eqref{eq:nudensity} still beats every fixed negative
power of $P'$ by $\beta>d_*$.

Keep the first two extraction ranges in
\eqref{eq:remove}. For the third use
\[
                       L/\ell^{12}<\log p\le T .
\]
The three ranges are disjoint from $D$, the first
two below $y$ and the third above $e^S$ and below
$Z$. The errors of Ramar\'e's identity on primitive
products are $o(V'/\ell^{\iota/2})$ in norm.
For boundaries use \eqref{eq:newpos}. For absence
use the same proof retaining the probability of
absence in the initial mass, disjoint from
\eqref{eq:freerange}. On the first two ranges we
can drop primitivity of the second column at primes
of the determinant for an upper bound on the first
column. The last range has intensity $\theta$ when
tilted and one otherwise. All three have divergent
harmonic mass, so the absence probabilities tend to
zero. Repetitions cost less than every fixed negative
power of $\ell$ in the model by summing $O(1/p^2)$
on each range, with $D$ on its own primes. The
diagonal of \eqref{eq:newpos} is already negligible.

On the first and second ranges include in
$u_{\pi,\rd}$ of Section~\ref{sec:sectors} the
primitivity and the small test on the product.
The test requires only $\pi$ and the initial list
of $\rd$, including $j_0$ when used. Put the count
restriction involving $j$ and the high factors in the
cofactor coefficient. On the third range use the
same prime sum as in \eqref{eq:sparse}'s application.
For the cofactor coefficient increase $j$ by one,
keep $j_0$ unchanged and multiply $\cQ_Z$ or
$\cQ(S;\cdot)$ by $\theta$, leaving the subtracted
constant unchanged. Since $T'=L/\ell^{13}$ exceeds $L^\zeta$ for large
$X$, the prime is invisible to $s$, as well as to
$A,A_1$. For nonprimitive products in
this last range the cost is at most
\[
    L^{d_*/2+o(1)}
       \sum_p(V'/p^2+\sqrt{XV'}/p)=o(V'/\sqrt\ell)
\]
by \eqref{eq:ls} on the primitive remainder, allowing
the maximum of the high factors. All these coefficients
cost at most $\ell^{O(1)}$ in the slice estimates.
The first two ranges save every power of $\ell$,
and \cite[Lemma 10.4]{Roots} still applies on the
third, where $V'/P'\ge (V')^{9/10}$. This proves
the claimed angular estimate.

In the passage to elements, fixed factors supported
on primes of the ray modulus change only the small
test. For $R'<d_0\le X^{1/20}$
in Section~\ref{sec:sectors}, summing the norm
bounds from \eqref{eq:newpos} costs
\[
 \ll_{B_2,m}
    \frac{V'}{\ell^{\iota/2}}(R')^{-1/2}
                     +\sqrt{XV'} L^{d_*/2+o(1)}.
\]
The larger $d_0$ have power saving in $X$ as before.
Thus \eqref{eq:elements} has the claimed saving
and the corresponding big $O$ on all translated
blocks. The fixed factors in the change from elements
to vectors likewise do not affect any counts above
$y$. For the norm partition in the angular kernel
argument use the positive estimate
$O_{B_2}(Y/\ell^\iota)$ per determinant. The
Cauchy and Fourier estimates of Section~\ref{sec:sectors}
then give the claimed bound for pairs.

\subsect{A single quotient test}
We first prove \eqref{eq:onecol} with $W_1$ as above
and bound $o(XK/\ell^\iota)$. Use \eqref{eq:twopos}
to discard small shifts at cost $O_{B_2}(c_0 XK/\ell^\iota)$.
In \eqref{eq:project} we can prescribe up to two
possible counts on each side when $\iota=1$.
For the positive mass at determinant $k$ we have
$O_{B_2,c_0}(Y/\ell^\iota)$, with the additional
factor $1/k$ both for the prescribed multiple
and for the averaged unit multiple, keeping the
condition modulo $k_0$. Indeed use the determinant
conditions in the initial weight in
Lemma~\ref{lem:fixed}. They do not interfere with
\eqref{eq:freerange}. The same holds for the factor
$O(1/p)$ for erasing a prime $p\mid k_1$ in the
small test. These bounds handle the truncations
of $k_0$, the erasures, the error from freezing
the smooth test, and the tail of the expansion
of $1/\ph(k_1)$, all with the factor $\ell^{-\iota}$.

Use the positions of Section~\ref{sec:residue} only
up to $T$ in logarithms, with extra boundaries at
$H_s,L^\zeta,S$. Fix the counts separately on both sides
also on $(L^c,S]$ and $(S,T]$. Thus $j,j_0$, and the
high factors are invariant within the groups. After tilting, on
$(L^c,S]$ there are $\theta(1-c)\ell+O(\ell^{2/3})$
positions on each side, on $(S,T]$ at most
$O(\ell^{2/3})$. Here and on the fixed pieces below
$L^c$ the failures of concentration cost
$O(\exp(-c_4\ell^{1/3}))$ by the exponential moment
of the Poisson law before imposing count cutoffs.
For these bounds we can even drop the high factors
at their maxima. As there are at most $\ell^2$
positions on the retained lists, use $\ell^2 T$
in place of $A_0 T'$ throughout, with no truncation
of the total log needed. The cells crossing a boundary
and repetitions have total probability $O(L^{-\xi'})$
for some $\xi'>0$. By Stirling the number of choices
is $N_0=L^{N(0)+o(1)}$ with the new integral $N$,
and the corresponding count above any fixed mesh
boundary $s'\le c$ is $L^{N(s')+o(1)}$.

To bound the error by \eqref{eq:twoweights}, we may
now drop the count restrictions involving $j$ and
use the maxima of the high factors. They are invariant
in the groups. The remaining small test uses only
$s$ and possibly the invariant $j_0$. Thus the
initial comparison up to $e^T$ suffices. In
\eqref{eq:cross} any differing position above $Z_\zeta$
can be averaged to give zero up to $O_N(L^{-N})$.
If all differences are below $Z_\zeta$, use
the fixed pieces of Section~\ref{sec:residue},
subdividing also at $L^\zeta$ in logarithms.
For a highest piece with endpoints $s,s'\le\zeta$
the probability of agreement above it and equality of the rounded
sum bins is $O(L^{-N(s')-s+o(1)})$ by the same
one-position estimate. The tilted probabilities
are constant multiples of $1/p$ within each piece
in the Poisson model. We have a fixed margin in
$N(s')+s>1$ on a sufficiently fine mesh. For equal
choices we have $N(0)>1+\beta$. Thus the gain in
\eqref{eq:resenergy} is a power of $L$, paying for
the extra powers of $\ell$ and leaving the factor
$\ell^{-\iota}$. After projection the result on pairs
just proved gives $o(KY/\ell^\iota)$ before division
by $K$. Removing the fixed cutoffs as in that proof
gives the single quotient assertion.

\subsect{Three constraints in the variance}
Use \eqref{eq:two} in the sum of squares
\eqref{eq:squarePhi} with weight $V(r)\cQ_Z(r)$. As in
Section~\ref{sec:common} relax the exclusions at
$p\le B_*$. Write $V_{\rm rel}$ for the relaxation
of $V$, and $c_*$ for the mass of
$V_{\rm rel}\cQ_Z$ on the primitive column above
$B_*$. Again $c_*\asymp_P\log B_*$. Include
$\cQ_Z$ in the reference law and use the same
reference count for the two arguments in each
square. Truncating $r_*$ and treating small shifts
is justified by \eqref{eq:twopos}, retaining the
local valuation tails and allowing the mass $O(c_*)$.
For fixed $r_*$ impose its condition periodically.
The reference sum with a single draw as in
\eqref{eq:reference} is $o_{B_2,B_*,q_*}(XK/\ell^\iota)$
by the single quotient assertion, uniformly in
the draw. More explicitly, at fixed $B_2,B_*$ the
model bound for some $v_p(r)>d_0$, $p\le B_*$,
retains the additional factor
$O_P(\sum_{p\le B_*}p^{-d_0})$ by the primitive
marginal on this direction. Use it in the initial
weight before the two free counts in \eqref{eq:twopos}.
The valuation cutoff can thus be removed after taking
the limit in $X$. The shifts $0<k<c_0 K$ cost
$O_{B_2,B_*}(c_0 X K/\ell^\iota)$ in total, before
the cell estimates.

Use the same counts as in the preceding projection
argument for the cells of \eqref{eq:movement}.
All the positive errors before Cauchy's inequality,
including freezing the smooth test, are
$o_{B_2,B_*,q_*,c_0}(X/\ell^\iota)$ per retained
shift. Here \eqref{eq:twopos} applies to both
positive sums. Omit the active positions of $de$
in all modulus observations, including the modulus
counts and weights. The cost is negligible as in
Section~\ref{sec:common}, since the maximum of
every weight is polynomial in $L$.

Use \eqref{eq:cell} for the difference between
actual and reference observations. The product
of the factors on $d,e$ outside the small tests
and count restrictions is invariant. Take as Cauchy measure
$D(d)D(e) R_d R_e$ on the enlarged compact, so the
two high majorants here occur only once. Write
$a'=j(d), b'=j(e)$, invariant in the cell.
In (i) every difference vanishes unless
\begin{equation}\label{eq:before}
                           a'-b'\in\HH-\HH.
\end{equation}
Indeed both sides of each product use the same
count of the modulus. The first Cauchy factor
squared is therefore
\[
  \ll\sum D(d)D(e) R_d R_e
      \ind_{\iota=0\,\text{ or }\,a'-b'\in\HH-\HH}
                 \ll B_2^{O(1)}X/\ell^{\iota/2},
\]
using Lemma~\ref{lem:fixed} with one constraint
in (i).

In the second factor squared take two choices
$J,J'$ independently in the cell. For $J=J'$
we may drop all count restrictions and bound
factors above $e^S$ by $\ell^{O(1)}$. The bound
for the diagonal in Section~\ref{sec:common}
is then $O_{B_2,B_*,q_*}(X L^{1+\beta+b_*-N(0)+o(1)})$.
It saves a power of $L$, since \eqref{eq:rootcond}
holds. Only initial observations are needed here.

For $J\ne J'$ expand the product of two differences.
In each of the four terms let $u',v'$ be the
two modulus counts, actual or reference as appropriate.
If both are reference draws, they are now independent.
In (i) we have
\begin{equation}\label{eq:rank}
       a'+u',\qquad b'+u',\qquad a'+v',\qquad b'+v'
                                          \quad\text{in }\HH .
\end{equation}
The first three forms have rank three. We justify
\eqref{eq:suffix} for those three forms at radius
$D'\ge1$ about any fixed allowed values, with
the fourth form left in the test. This verification
is necessary since the modulus directions are chosen
from the quotient lists.

Condition in the model on the moving list and sides
for the two quotients. Keep the joint quotient law
at small primes, including primes dividing $k$.
Above $\exp(L^\gamma)$ separate the two modulus
directions from one another and the quotients as in
\eqref{eq:lift}--\eqref{eq:coinc}. The cost, including
coincidences of the two directions and omitted
positions, is $O_N(L^{-N})$ even with all maxima,
since $\log|U_J-U_{J'}|\ll\ell^2 T$. This use of
the local estimates includes the condition of
inactivity on the two quotients at the inactive
moving primes. Nonmoving high directions can also
be separated, with each remaining product of upper
block weights of mass $1+O_N(L^{-N})$ on its column.
For (ii) expand $R_d R_e$ positively in making
this estimate.

In the separated law both moduli have a free count
on \eqref{eq:freerange} with intensity $\theta$.
Condition on the quotient counts and on the
other contributions to the two modulus counts.
In (i) the first and third conditions cost
$O((D')^2/\ell)$, leaving
\[
             |a'-b'-t'|\le2D',\qquad t'\in\HH-\HH.
\]
At primes up to $\exp(L^\gamma)$ none of these
counts changes. Thus the relative error product in
\eqref{eq:coinc} can be used with the same bound
and the remaining constraint. For its average keep
the counts, rounded logarithms and residues modulo
$kq_*$ of the moving positions as in \eqref{eq:kb}.
The remaining constraint uses these counts and
independent high counts, without the precise values
of the moving primes. The conditional averaging of
\eqref{eq:kb} still applies because the tilt is
constant at fixed counts. The excess is $O(1/B_*)+o(1)$.
Now drop the restriction to different choices and
good cells in the positive bound. The two quotient
counts on \eqref{eq:freerange} have independent
Poisson laws up to negligible error, which gives
the last factor $O(D'/\sqrt\ell)$.

This proves \eqref{eq:suffix} with $r_0=3\iota$
and $A_0\ll B_2^{O(1)}c_*^2$, also when any first
blocks have been dropped. In (ii) the same calculation
simply uses the masses without count constraints.
With full counts and $D'=1$, the product of the
actual-minus-reference differences has expectation
zero in the separated law, conditionally on the
quotients and fixed data. Thus only the excess and
the negligible errors contribute in the model.

For the comparison to matrices, the averaging
probabilities for $J,J'$ use only the initial data.
Read first the moving quotient lists, then the
observations at the inactive primes in the directions
of \eqref{eq:movement}. Above $e^T$ there are at
most four actual directions and their denominators
in the basis are supported below $e^T$. After clearing
them the norms have size $X^{O(1)}$ on the enlarged
compacts. This gives the block bounds required in
Lemma~\ref{lem:fixed}. Independent auxiliary draws
can be integrated without any expansion. In each
term keep $\cQ(S,T)$ where required in the initial
weights and include $\cQ(T,\log Z)$ in the block
weights. This proves that the second Cauchy factor
squared per shift is at most
\[
 \ll \frac{B_2^{O(1)} X c_*^2}{\ell^{3\iota/2}}
          \left(B_*^{-1}+\exp(-c_5 B_2\log B_2)+o(1)\right).
\]
The constants outside $o(1)$ are uniform in the
fixed depth cut and small shift cut as in
Section~\ref{sec:common}. In particular the enlarged
compact can be fixed independently of $c_0$.

Taking square roots and multiplying gives a factor
$\ell^{-\iota}$, using \eqref{eq:before} as well
as \eqref{eq:rank}. Sum over $k$, release the
fixed depth cut and let $c_0$ tend to zero.
Use Cauchy over the roots with the original weight,
and take $B_*=\exp(B_2\log B_2)$. Since
$c_*\ll_P\log B_*$, this proves \eqref{eq:counted}.
\end{proof}

\subsect{The second profile}
In the unsigned sum over $r\mid P(n)$ with weight
\[
           F(n/X,r/Y_0)\,D(d)V(r)\,G_0(d,r)
\]
we can replace
\begin{equation}\label{eq:both}
         \cQ(S;d)A(\parts(d))\,\cQ(S;r)B'(\parts(r))
                                       \quad\text{by}\quad C_A C_{B'}
\end{equation}
at cost $o(X)$, for $B'$ of the same kind as $A$.
Indeed first subtract $C_A$ by (ii), leaving the
function of $r$ outside the roots and using
\eqref{eq:dom}. The expression being bounded does
not depend on $B_2$, so let $B_2\to\infty$.

For the other subtraction use Section~\ref{sec:module}
with the quotient observations stopping at $e^S$.
Only the valuations up to $Z_\zeta$ and presence in
the other count ranges are needed. For the
replacement by an independent quotient list use
Cauchy with weight $V(r)(1+\cQ(S;r))$. The first
factor squared costs $O(Y_0)$ by the positive
bound above. To bound the second factor squared
use an auxiliary large fixed $B_3$ and
\[
         V(r)\left(1+B_3^{1-\theta}\cQ(S,L/B_3;r)\right).
\]
With the first weight $V$ the comparison uses
only the initial data. With the second, before the
factor $B_3^{1-\theta}$, the bound per nonzero
shift becomes
\[
      \ll X\left(\frac1{B_*}
             +\sum_{\substack{p\mid k\\p>B_*}}\frac1p
                    +e^{-c_6 B_3\log B_3}\right)+o(X).
\]
Indeed use Lemma~\ref{lem:fixed} without any counts
and with just one upper weight on the modulus.
Its mean is bounded after separating the directions.
The low-prime errors are precisely those in
Section~\ref{sec:module}, and the diagonal tolerates
the maximum of the high weight. Release the valuation
cutoffs for fixed $B_*,B_3$. After summing the
shifts, taking $B_*$ and then $B_3$ to infinity
makes the relative error vanish. With the quotient
integrated out we have $\rho(r)V(r)$, a bounded
test of $r_{\le e^S}$ and the coefficient
$\cQ(S;r)B'(\parts(r))-C_{B'}$. The errors of
size $O(1)$ per root cost $O(X/K)$ for fixed
truncations. Use \eqref{eq:profile} with $w=\rho$
and partial summation for the remaining sum as in
Section~\ref{sec:module}. This proves \eqref{eq:both}.

%% file: incidences.tex
\section{A local law for the factorizations}\label{sec:incidences}

We return to \eqref{eq:triples}, now with the weight
\begin{equation}\label{eq:whole}
                \wwt(n)=(L/H_s)^{2(1-\theta)}\theta^{k_n}.
\end{equation}
This weight is constant on every level $k_n=m$.

\begin{prop}\label{prop:local}
Under \eqref{eq:admissible} take $A,B'$ as in
\eqref{eq:both}, $S_{m,\zeta},\epsilon_m$ as in
\eqref{eq:mtrial} and $\tau$ an independent uniform
sign. We have $\ExpX\wwt(n)\sim c_\theta^2$
and, uniformly in $|m-\nu\Lambda|\le C_0\sqrt\ell$
and $|G|\le1$,
\begin{multline}\label{eq:locallaw}
 \ExpX \wwt(n)\ind_{k_n=m}
       G(s(P(n)),\lambda(d),\lambda(r)) A(\parts(d))B'(\parts(r))\\
    =p_m(\nu\Lambda)
            \big\{C_A C_{B'}\,\E G(S_{m,\zeta},\epsilon_m\tau,\tau)+o(1)\big\}.
\end{multline}
\end{prop}
\begin{proof}
\subsect{Choosing the exponents}
We need \eqref{eq:rootcond} with \eqref{eq:newdb}
together with
\begin{equation}\label{eq:newE}
 E=(1-c)\nu\log2+\nu(c-\eta)\ent(v)+(b-a)\ent(t)>1 .
\end{equation}
Take $t=v=u$ in \eqref{eq:admissible}. Let $a,\gamma$
tend to zero, $b$ to $\eta$ and $c$ to one from
the allowed side. Since
\[
  \rate(z)+\rate(\nu-z)=2-\nu+\nu\log\nu-\nu\ent(z/\nu),
\]
$E$ and $N(0)-b_*-d_*$ tend respectively to the
two left hand sides of \eqref{eq:admissible}.
Fix interior choices and choose
$d_*<\beta<N(0)-1-b_*$. For $b\le w<1$ the
intensities in \eqref{eq:N} are greater than
$1/\log4$, including $\theta$. Thus $N(w)+w>1$.
For $w\le b$ use small $a$ and affinity on $[a,b]$.
For $\nu=2$ the choice $u=u_\eta$ in
Section~\ref{sec:application} works up to $\etaop$
exclusively. In these choices we require $c>\zeta$, which
is allowed since $\zeta<1$ is fixed. For
$\eta=10^{-5}$, $\nu=1.45$ and $\zeta=0.99$ take
\[
  t=v=0.45835,\quad a=10^{-7},\quad b=\eta-10^{-7},
 \quad c=1-10^{-6},\quad\gamma=2\cdot10^{-8},\quad
                      \beta=0.0249 .
\]
Then $E>1.000023$, $d_*<0.024881$ and
$N(0)-1-b_*>0.024918$.

\subsect{The change of interval with weights}
We start with a bounded test of $s(P(n))$ and
of counts on the product. These data and $A(\parts(d)),B'(\parts(r))$
are invariant under moving primes in \eqref{eq:bcd},
with lower endpoint $H_s$ in $\cC$. In all three
ranges repetitions can be discarded by
\eqref{eq:div}--\eqref{eq:square}, even with any
fixed power of $L$ in the weights. Indeed Cauchy
bounds the incidence count on the exceptional $n$
by a constant times
$X L^{O(1)}(e^{-L^a}+X^{-1/3}\log X)^{1/2}$.
The same applies to a repetition anywhere above $y$.
Then exactly
\[
      \wwt(n)=\cQ(H_s,T;d)\cQ(H_s,T;r)
                                   \cQ(T;d)\cQ(T;r).
\]
The two last factors cost at most $\ell^{8(1-\theta)}$.
The first two act in the local model by changing
the activation probabilities for positions in
$\cC,\cD$ to $4\theta/p+O(1/p^2)$ at split primes,
with mass $1+O_N(L^{-N})$ and equal assignment
probabilities. This follows also directly from
\eqref{eq:pairlaw}.

For smooth weights in $n/X$ and $x/U$ with $x$ as
in \eqref{eq:vol}, use \eqref{eq:initial} with
$\wwt(n)$ and the invariant tests. The replacement
on $\cB$ costs $O(X\ell^{O(1)} L^{b-\eta})$ apart
from negligible tails as in Section~\ref{sec:application}.
In the replacement \eqref{eq:changed}, use
\eqref{eq:charge} after bounding the invariant
tests and the two factors above $T$. The position
intensity on $\cB$ is one as before, and on
$\cC,\cD$ it is now $\nu$. We claim that the
left hand side of \eqref{eq:spread} is
$o(\ell^{-N})$ for every fixed $N$.

Indeed the discarded tails of the counts and
conditional binomial selections in that calculation
are $O(\exp(-c_7\ell^{1/3}))$ by the exponential
moment bound. In \eqref{eq:top} use
\[
      L^{-(1-c)\nu\log2+o(1)}
                \{1+(L^c|\xi|)^{-1}\}^{\nu}
\]
by the same product estimate. Using exponent two on
the braces, the low frequencies cost
$O(L^{(1-c)(1-\nu\log2)+o(1)})$ in \eqref{eq:spread2}.
For $|\xi|=L^{-w}$, $0\le w\le c$, the gain in the
exponent from \eqref{eq:piece} and the top range
is now, up to the same mesh error,
\[
   (1-c)\nu\log2+\nu(c-\max(\eta,w))\ent(v_i)
                          +(b-\max(a,w))_+\ent(t).
\]
After adding $w$ the minimum is again at zero or
$c$, greater than one for both $v_i=1/2,v$ by
\eqref{eq:newE} and $\nu\log2>1$. The argument
at higher frequencies is unchanged. This proves
the claim, including the use of $H_s$ instead of
$A_0U$, which changes only a constant in the
first piece.

The first row of \eqref{eq:prec} applies to the
positive weights in this calculation. As in
\eqref{eq:charge}, the average difference is taken
before the absolute value. Here too we first cap the
\emph{total} number of positions on the three ranges
by $C_5\ell\le\ell^2$. The new tilt costs at most
a fixed power of $L$ on the entire space since
$\theta\le1$. Thus the argument following
\eqref{eq:initial} applies to both positive bounds
in \eqref{eq:charge} after increasing $C_5$.
On the new $\cC$ the factors before the individual
count cutoffs have means corresponding to
$\nu(1-v),\nu v$ for the two counts.
The four count cutoffs of
\eqref{eq:D} then cost $O(X\ell^{O(1)}e^{-c_8\ell^{1/3}})$.

On $\cC$ the product of the two exponential
normalizations in \eqref{eq:D} is now
\[
    \exp((2-\nu)x_{\cC})
                =(L^c/H_s)^{2(1-\theta)}(1+O_N(L^{-N})).
\]
On $\cB$ use the same cancellation with $C_X$
as before. Consequently the new weight apart from
the invariant tests and the smooth factor in $n/X$
is, at cost $o(X/\sqrt\ell)$ in the sum,
\begin{equation}\label{eq:transfer}
   \delta^{-1} D(d)V(r)\cQ(S;d)\cQ(S;r)\,\psi(x-U-\log K).
\end{equation}
In the smooth test replace $\sqrt{P(n)}$ by
$\sqrt A\, n$ as in \eqref{eq:last}, with $A$
here the leading coefficient.

The comparison also works for the truncated product
$\cQ(H_s,S;d)\cQ(H_s,S;r)$ with the last two
$\cQ$ factors deleted in \eqref{eq:transfer}.
Indeed on $(S,T]$ the number of positions has
mean $O(\log\ell)$, leaving all exponents in the
proof unchanged. On the common top range use the
same low frequency bound with exponent two on
the braces, integrating by parts separately on the
two portions above $1/|\xi|$.

For endpoint smoothing, a strip of relative width
$\epsilon'$ in $u_d$ costs $O(\epsilon' X)+o(X)$,
or $O(\epsilon' X/\sqrt\ell)+o(X/\sqrt\ell)$
at one count. Use \eqref{eq:dom} with a fixed
absolute cutoff and Lemma~\ref{lem:fixed} on
$O(\epsilon' U+1)$ dyadic intervals with the
sieve, as at the end of Section~\ref{sec:precision}.
A strip in $n/X$ keeps its volume factor throughout
this comparison. After transfer we can use the
same argument with $D,V$ on the compact ranges,
keeping \eqref{eq:freerange} for concentration.

\subsect{A comparison on half-lines}
We first keep only the count up to $e^S$.
Take an arbitrary test of modulus at most one
of $s(P(n))$ and $j_0(P(n))$. For the unsigned
average apply \eqref{eq:both} in \eqref{eq:transfer}.
The result after factoring out $C_A C_{B'}$ is
the transfer with the truncated product. Return
to the original interval and use the initial
observations up to $e^S$ in Section~\ref{sec:unsigned}.
The truncated weight has mass $1+o(1)$. It gives
the independent exponents of $S_y$ up to $y$ and
independent Poisson variables of means $\nu\rho(p)/p$
on $y<p\le e^S$, with error $o(1)$ in variation.
Indeed normalize each tilted local law separately,
summing the errors $O(1/p^2)$ above $y$, and use
\eqref{eq:mertens}. This proves in particular the
mass assertion of the proposition.

Extend the reference variables to $y<p\le X$ with
the same prescription. Write $N_X$ for their sum
and $S^*$ for $S_y$ times the product of the
primes obtained on $y<p\le Z_\zeta$, with multiplicity.
Then
\[
  N_X\sim\Pois(\nu\Psi_X),\quad
  \Psi_X=\Lambda+O_N(L^{-N}),\qquad
       \operatorname{law}(S^*\mid N_X=m)
                          =\operatorname{law}(S_{m,\zeta}).
\]
The conditional law follows by multiplying the
Poisson probabilities. Repetitions above $y$ in
the model have probability $O(1/y)$.

On the triples under the actual weight the extra
count $k_n-j_0(P(n))$ is $o(\sqrt\ell)$ in probability.
For fixed large $B_2$ at most $3B_2$ primes occur
above $Z$. Use \eqref{eq:dom} on both columns and
compare up to $Z$ by Lemma~\ref{lem:fixed} with
$r_0=0$. The cost of more than $\epsilon'\sqrt\ell$
extra primes is at most
\[
 O_{B_2}\left(\frac{\log\ell}{\epsilon'\sqrt\ell}\right)
   +O\left(B_2^{2(1-\theta)}e^{-c_2 B_2\log B_2}\right)+o(1)
\]
by Markov's inequality in the tilted model. Let
$B_2\to\infty$ after $X$. In the reference law the
additional count also has expectation $O(\log\ell)$.
Thus uniformly over $h$ and $|G|\le1$,
\begin{multline}\label{eq:cum}
  \ExpX \wwt(n)\ind_{k_n\le h}G(s(P(n)))
                        A(\parts(d))B'(\parts(r))\\
    = C_A C_{B'}\,\E\ind_{N_X\le h}G(S^*)+o(1).
\end{multline}
In fact the boundary error from a change of at most
$\epsilon'\sqrt\ell$ in either count is $O(\epsilon')+o(1)$
by the positive bound with constant tests and the
Poisson law up to $e^S$. Let $\epsilon'\to0$.
We have made no independence assumption on the
visible prime factors and the total count.

\subsect{Comparing two individual probabilities}
Take now the unsigned difference of the indicators
at $m+\Delta_h$ and $m$, $\Delta_h=o(\sqrt\ell)$.
For this use case (i) of Proposition~\ref{prop:counted}
in \eqref{eq:transfer}. In each column write
\[
        \cQ(S;d)=B_2^{1-\theta}\cQ_Z(d)\theta^{\omega_{>Z}(d)}.
\]
Separate both numbers of primes above $Z$ and use
the corresponding tests of the large parts, putting
the $r$ test outside the progression. The level $h$
is $m$ less these two numbers. Thus \eqref{eq:counted}
bounds the limsup of the absolute smooth error times
$\sqrt\ell/X$ by $O(B_2^{2+2(1-\theta)}e^{-\xi B_2\log B_2})$.
Let $B_2\to\infty$ before releasing the smoothing.
The difference of the two averages is $o(1/\sqrt\ell)$
uniformly in $m$.

Here is how we return to one level in both laws.
In the model, conditionally on $S^*$, the count
$N_X$ is a translate of a Poisson variable of mean
$\nu(1-\zeta)\ell+o(1)$ from $Z_\zeta<p\le X$.
The conditional point masses therefore change by
$O_\zeta(j/\ell)$ under translation by $j\ge0$,
by Fourier inversion as in Lemma~\ref{lem:profiles}.

Let $e_j$ be the difference of the two sides of
\eqref{eq:cum}, omitting the error term, with each
half-line replaced by the single level $m+j$.
For any $\epsilon'>0$ there is $d'>0$ such that
for all large $X$, uniformly in the test and $m$,
\[
     \sqrt\ell\,|e_0-e_j|\le\epsilon'
                        \qquad(0\le j\le d'\sqrt\ell).
\]
Otherwise there is a sequence $X\to\infty$ with
$j=o(\sqrt\ell)$ violating this inequality, contrary
to the two difference estimates. For
$M=1+\lfloor d'\sqrt\ell\rfloor$,
\eqref{eq:cum} bounds $|\sum_{j<M}e_j|$ by
$d'\epsilon'$ for large $X$, by subtraction.
Averaging the differences gives
\[
  \sqrt\ell\,|e_0|\le \frac{\sqrt\ell}{M}
             \left|\sum_{j<M}e_j\right|+\epsilon'\le2\epsilon'.
\]
Since $p_m(\nu\Psi_X)\sim p_m(\nu\Lambda)
\asymp_{C_0}1/\sqrt\ell$, we have proved
\eqref{eq:locallaw} without signs.

\subsect{The individual signs}
For the sign of $r$ we use the calculation
of \eqref{eq:fourierpm}--\eqref{eq:biasupper} with
$a=H_s,b=T$ there. When $n,r_{>e^T}$ are fixed,
the product sign, $k_n$ and all the other test
data are fixed. Bound the factors above $T$ by
$\ell^{8(1-\theta)}$ after taking the absolute
conditional bias. With $\cQ(H_s,T)$ on each column,
the intensity in \eqref{eq:fourierpm} is $\nu$ in
place of two. Its minus product is still bounded
in the required range, and the mean of the surplus
$h_0$ in that calculation is
\[
              (\nu\log2-1)(1-\eta)\ell+o(\ell).
\]
Thus $h_0$ falls below half this main term with
probability $O(L^{-c_9'})$ for some $c_9'>0$ by
the exponential moment bound. Above it
\eqref{eq:biasupper} also saves a power of $L$.
Only the initial observations are needed for this
calculation, with at most $\exp(O(\ell^2))$ real
cuts after the length truncation. Thus the comparison
is precise to every negative power of $L$ before
normalization by the total mass. This gives error
$o(1/\sqrt\ell)$ and supplies the independent
sign $\tau$. Finally, on the given level,
\[
           \lambda(d)=(-1)^m\lambda(P(n)_{\le y})\lambda(r)
\]
outside the negligible set of repetitions above
$y$. The multiplier of $\lambda(r)$ is a function
of $s(P(n))$. Applying the unsigned estimate and
the single sign estimate to the two coefficients
of a test of $\lambda(r)$ proves \eqref{eq:locallaw}.
\end{proof}

In particular on the triples conditioned on $k_n=m$,
the pair $(\parts(d),\parts(r))$ converges in law
in $\ell^1\times\ell^1$ to two independent lists
$\bD,\bR$ with law $\PD(\theta)$. The limit is
independent of the two signs and of $s(P(n))$ in
the sense of tests as in \eqref{eq:locallaw}.
Indeed the factors $c_\theta^2$ cancel, giving
convergence for every fixed number of coordinates
by continuous cutoff and approximation by sums of
products. The actual list sums tend uniformly to
one in each column, as do the limiting sums with
probability one. The expected tails after a fixed
number of terms therefore become arbitrarily small
as that number increases, giving tightness in
$\ell^1$ and the assertion for bounded continuous
tests. These deductions hold uniformly for tests
of the small data of modulus at most one by the
same positive bounds.

%% file: halves.tex
\section{A partition into equal halves}\label{sec:halves}

For a nonnegative summable list $\mathbf t$ let
$\mu_{\mathbf t}$ be the law of $\sum_i B_i t_i$,
where the $B_i$ are independent fair bits. Its
support is $\suppsum(\mathbf t)$ by continuity on
the product of the bit spaces and positive cylinder
probabilities. The lists of interest are
$\bT_\nu=2\PD(\nu)$ and $\bT_{0,\nu}$, the points
of a Poisson process of intensity $\nu\dd x/x$ on
$(0,1]$. Before ranking, these have entries
\[
           2P_{i-1}(1-V_i),\qquad P_i,\qquad
           P_i=\prod_{j\le i}V_j,\qquad P_0=1
\]
respectively, with the $V_i$ of Section~\ref{sec:distinct}.
The range $\nu>1/\log2$ is essential for the
density argument.

\subsect{Positivity on the support}
For either list the random measure $\mu_{\mathbf t}$
almost surely has a density $f_{\mathbf t}\in L^2$.
See Peres, Simon and Solomyak \cite[Proposition 1.2(a)
and the following remark]{PSS} and the discussion of
Tenenbaum's and Peres's contributions in Arratia
\cite[Section 22]{Arr}. For equivalence to Lebesgue
measure in the case of Bernoulli convolutions with
a fixed geometric ratio, see Mauldin and Simon
\cite{MS98}. We recall a proof of the $L^2$ assertion to make explicit its application
to both lists. We further need
\begin{equation}\label{eq:kpos}
            |\suppsum(\mathbf t)\setminus\{x:f_{\mathbf t}(x)>0\}|=0
                      \qquad\text{almost surely}.
\end{equation}
Use as density the limit of symmetric averages at
radii $1/j$ where finite and existing, zero elsewhere.
It is measurable and symmetric about the half-sum.

Fix $1/\nu<a'<\log2$. By the strong law the events
$\cG_C=\{P_i\ge C^{-1}e^{-a'i}\text{ for all }i\}$
increase to an event of probability one. In two
independent bit strings the first difference occurs
at $i$ with probability $2^{-i}$. For $\bT_\nu$
the difference of the sums up to sign is
$2P_{i-1}(1-V_i+V_i Z')$, with $Z'$ determined
by the bits and the variables after $i$. For
$\bT_{0,\nu}$ it is $P_i(1+V_{i+1}Z'')$, where
$Z''$ uses only the bits and the variables after
$i+1$. Uniformly for real $w$ we have
$\Prob(|1+wV_i|\le\epsilon)\ll\epsilon$, since
$|w|\ge1/2$ is necessary if $\epsilon<1/2$ and the
density of $V_i$ is bounded. Keep from $\cG_C$
only the lower bound on the prefactor and integrate
the next variable. Thus
\[
    \E\ind_{\cG_C}\mu_{\mathbf t}^{\otimes 2}
                  \{(x,z):|x-z|\le\epsilon\}
           \ll C\epsilon\sum_{i\ge1}2^{-i}e^{a'i}\ll_{a'} C\epsilon.
\]
Convolving with the uniform density on an interval
of length $\epsilon$ about zero gives bounded
expected squared $L^2$ norm on $\cG_C$. By Fatou,
almost surely there on a sequence of radii tending
to zero the norms are bounded. A weak limit in
$L^2$ gives the asserted density. Let $C$ increase.

For each tail after $i$ entries in the original
order consider the proportion of its total length
on which the tail density is positive. Almost
surely this is positive, and by scaling it is a
fixed measurable function of the shifted sequence
of $V_j$. By ergodicity of the independent shift
there is $c'>0$ such that this proportion exceeds
$c'$ infinitely often, almost surely. Fix such
a list and any point of its support. In one
representation of the point, each bit prefix gives
an interval containing it of length the tail sum.
The full measure dominates $2^{-i}$ times the
corresponding translate of the tail measure.
On infinitely many such intervals the density
is therefore positive on at least the proportion
$c'$. Each interval is contained in the interval
of twice its length centred at the point, and the
lengths tend to zero. No point of the support
can be a density point of the zero set. The Lebesgue
density theorem proves \eqref{eq:kpos}.

\subsect{The density at one}
Let $\bD,\bR$ be independent with law $\PD(\theta)$,
and for $0<s<2$ let $\mathbf U_s=(s\bD)\sqcup((2-s)\bR)$.
Write $b_\theta$ for the density of twice a
$\operatorname{Beta}(\theta,\theta)$ variable, so
\[
            b_\theta(1)=2^{1-\nu}\Gamma(\nu)/\Gamma(\theta)^2 .
\]
For the beta law of the total mass of one colour,
see Arratia \cite[Section 22]{Arr}, who credits Hirth
\cite{Hirth} and Donnelly and Tavar\'e \cite{DT87}.
We need the joint law
with the partition at the \emph{fixed} mass one.

\begin{lem}\label{lem:central}
For every bounded measurable test $H_0$,
\begin{equation}\label{eq:central}
      b_\theta(1)\E H_0(\mathbf U_1)
                =\E[H_0(\bT_\nu) f_{\bT_\nu}(1)] .
\end{equation}
Almost surely one is a Lebesgue point of the
density under either law. Under the law of
$\mathbf U_1$, $F_1=f_{\mathbf U_1}(1)$ is strictly
positive and finite almost surely, and
\begin{equation}\label{eq:invF}
       \E\frac{H_0(\mathbf U_1)}{F_1}
          =\frac{q_\nu}{b_\theta(1)}
                \E[H_0(\bT_\nu)\mid 1\in\suppsum(\bT_\nu)] .
\end{equation}
In particular $0<q_\nu<1-2^{-\nu}$.
\end{lem}
\begin{proof}
Start with independent lists $\bD,\bR$ in the
original order and first proportion $w$ of law
$\operatorname{Beta}(\theta,\theta)$ independent of
them. Interleave the breaks, choosing the next
colour with probabilities the current proportions
of the remaining masses. Given a choice of the
first colour, the fraction $x$ of the whole
remaining mass taken has density
$\theta(1-x/w)^{\theta-1}/w$ on $(0,w)$.
Changing to $w'=(w-x)/(1-x)$, the measure of
this choice and $x,w'$ is
\[
        \theta(1-x)^{2\theta-1}\dd x\
           \frac{(w'(1-w'))^{\theta-1}}{\mathrm B(\theta,\theta)}
                 \dd w' .
\]
The second colour gives the same measure. Hence
the new proportion is independent of the history
of sizes and colours, and has the original beta
law. Iteration gives independent fair colours,
also after ranking, and the remaining mass tends
to zero. Thus $(\mathbf U_{2w},2w)$ has the law of
$(\bT_\nu,\sum_i B_i(\bT_\nu)_i)$.

For bounded continuous $H_0$ this gives
\[
      b_\theta(s)\E H_0(\mathbf U_s)
                 =\E[H_0(\bT_\nu) f_{\bT_\nu}(s)]
                       \quad\text{for almost every }s\in(0,2).
\]
The left hand side is continuous. For the other
one write $T(v,\mathbf t)=\{2(1-v)\}\sqcup v\mathbf t$
and $\bT_\nu=T(V_1,\bT')$ with an independent copy
$\bT'$ of $\bT_\nu$. For each fixed $0<s<2$,
almost surely
\[
   f_{\bT_\nu}(s)=
           \{ f_{\bT'}(s/V_1)+f_{\bT'}((2-s)/V_1)\}/(2V_1).
\]
Indeed the two arguments are almost surely
Lebesgue points given the tail, by the density of
$V_1$. Use the exact measure identity for the first
bit and symmetry. It follows also that $s$ itself
is a Lebesgue point. Upon changing variable to
$x=t/V_1$, the right hand side of the preceding
expectation identity is the sum, for $t=s,2-s$,
of
\[
       \E\int_t^2 H_0(T(t/x,\bT')) f_{\bT'}(x)
                              \frac{\nu t^{\nu-1}}{2x^\nu}\dd x .
\]
Both terms are continuous locally in $(0,2)$ by
dominated convergence. This gives \eqref{eq:central}
for continuous tests, hence as an identity of
measures.

In particular the density at one is positive and
finite almost surely under the law of $\mathbf U_1$.
Under the other law, by symmetry of the tail
support, $1\in\suppsum(\bT_\nu)$ is equivalent to
$1/V_1\in\suppsum(\bT')$. This in turn agrees with
positivity of $f_{\bT_\nu}(1)$ almost surely by
\eqref{eq:kpos} and absolute continuity of $1/V_1$.
Now \eqref{eq:invF} follows by weighting
\eqref{eq:central} by the reciprocal on the set of
positivity. Taking $H_0=1$ in \eqref{eq:central}
gives $q_\nu>0$. We need $1/V_1\le2$, of probability
$1-2^{-\nu}$. The inequality is strict since with
positive probability the first piece of $\bT'$
exceeds $3/2$, excluding all sums in $(1,3/2)$.
\end{proof}

%% file: positions.tex
\section{The finite lists of positions}\label{sec:positions}

Keep $B_2$ large and fixed. In this and the next
two sections use $b=L/B_2$, $a=H_s$, $R'=\log(b/a)$.
Let $\mathbf t_X$ be the ranked list of $(\log p)/b$
for $a<\log p\le b$, selected independently at
split primes with probabilities $4\theta/p+O(1/p^2)$
and absent at inert primes. Condition this list
to have $j$ entries with
\begin{equation}\label{eq:jrange}
                     |j-\nu R'|\le C'\sqrt\ell,\qquad
                   0\le m-j\le3B_2.
\end{equation}
Use $\mu_X^\circ=\mu_{\mathbf t_X}$ for the conditional
law of the subset sum given the list. For a test
density $f$ write $f_u(x)=f(x/u)/u$.

\begin{lem}\label{lem:finite}
Let $W'$ be as in \eqref{eq:newwindow} and
$f=\ind_{-I'}/|I'|$. There is a coupling in which
\begin{equation}\label{eq:finite}
      \mathbf t_X\longrightarrow\bT_{0,\nu}\quad\text{in }\ell^1,
    \qquad
      g_X=\mu_X^\circ*f_{W'/b}\longrightarrow f_{\bT_{0,\nu}}
                                       \quad\text{in }L^1,
\end{equation}
both in probability. For every smooth compactly
supported probability density $\psi$ and every
positive $d_X=o(1)$,
\begin{align}
  \lim_{u\downarrow0}\limsup_X
       \E\norm{g_X-\mu_X^\circ*\psi_u}_1&=0,\label{eq:finite1}\\
  \lim_{\epsilon'\downarrow0}\limsup_X
       \E|\{x:0<g_X(x)\le\epsilon'\}|&=0,\label{eq:finite2}\\
  \E|\{x:\dist(x,\suppsum(\mathbf t_X))\le d_X,\ g_X(x)=0\}|
                                            &\longrightarrow0 .
                                                      \label{eq:finite3}
\end{align}
The limits are uniform under \eqref{eq:jrange}.
\end{lem}
\begin{proof}
\subsect{Conditioning the process}
First couple the unconditioned positions to a
Poisson process of intensity $\nu\dd x/x$ on
$(a/b,1]$. Divide the original logarithms into
cells of width at most $L^{-C_1}$ for fixed large
$C_1$. By \eqref{eq:mertens}, summing the errors
in the parameters on these polynomially many cells
and the squares of all activation probabilities
gives $O_N(L^{-N})$ for each $N$. The Poisson
probability of $j$ points is $\asymp_{C'}1/\sqrt\ell$.
Thus we can couple the \emph{conditioned} lists with
the same orders of error, up to discrepancies
$O(L^{-C_1}/b)$ per point. For the convolution $g_X$
the $L^1$ error from this displacement on success
is $O(jL^{-C_1}/W')=o(1)$ by translation.

The continuous model consists of $j$ independent
positions whose logs are uniform on $[-R',0]$.
For a coupling let $S_i$ be the successive sums
of independent exponential variables of mean one.
The ranked positions have the law of
$\exp(-R'S_i/S_{j+1})$, $1\le i\le j$, by the
uniform spacings density obtained on normalizing
the exponentials by their sum. Since $j/R'\to\nu$,
these converge almost surely in $\ell^1$ to the
points $\exp(-S_i/\nu)$ of $\bT_{0,\nu}$. For
the tails use $S_i/i\to1$ and an eventual geometric
majorant. The total length has bounded second
moment uniformly, by independence in the original
sampling and $j/R'=O(1)$. This holds also for the
prime lists, using the bound $j$ on coupling failure.

\subsect{Smoothing with the count fixed}
In the continuous model take $1/\log2<\kappa<\nu$.
By \eqref{eq:newwindow} and \eqref{eq:jrange},
\begin{equation}\label{eq:narrow}
                       2^{-j}b/W'=o(1).
\end{equation}
With
probability $1-O(e^{-c_{10}'D_1})$ the counts
$N_l$ in $(e^{-l},1]$ satisfy $N_l\ge\kappa l-D_1$
for all integer $0\le l\le R'$. Indeed for fixed
$l$ use the binomial exponential moment with
parameters $j,l/R'$ and sum a geometric series.
Denote the simultaneous event by $\cG$.

For $1\le|\xi|\le b/a$ put
$l=\lfloor\log|\xi|\rfloor$. Retain
only these $N_l$ points in the product for
$|\hs\mu_X^\circ(\xi)|^2$, which increases it.
After multiplication by $2^{N_l}$ the expectation
of the resulting product is
\[
        \left(1+\frac1{R'}\int_{e^{-l}}^1
                   \cos(\xi x)\frac{\dd x}{x}\right)^j\ll1
\]
since $|\xi| e^{-l}\ge1$. Thus
\[
     \E\ind_\cG|\hs\mu_X^\circ(\xi)|^2
             \ll2^{D_1}|\xi|^{-\kappa\log2}.
\]
Above $b/a$ use all $j$ positions. Without any
restriction we have for $|\xi|\ge b/a$
\begin{equation}\label{eq:alltop}
    \E|\hs\mu_X^\circ(\xi)|^2
       =2^{-j}\left(1+\frac1{R'}\int_{a/b}^1
                  \cos(\xi x)\frac{\dd x}{x}\right)^j\ll2^{-j}.
\end{equation}
Indeed $j/R'$ is bounded and integration by parts
gives a bounded integral. Retaining $j$ itself in
this last bound will allow any divergence in
\eqref{eq:newwindow}.

For $W'/b<u\le1$ compare with the smooth convolution
in \eqref{eq:finite1}. The transform difference
of the two windows is $O(\min(1,u|\xi|))$.
Below frequency one its square integrates to
$O(u^2)$. Up to $b/a$ we obtain
$O(2^{D_1}u^{\kappa\log2-1})$. Above $b/a$ use
the squared norms of the two windows, obtaining
$O(2^{-j}(b/W'+1/u))$.
By \eqref{eq:narrow}, Plancherel and Cauchy with
the length of the supporting interval this proves
\eqref{eq:finite1}, letting $X$ grow, $u$ decrease
and then $D_1$ grow. The coupling errors are
negligible for both convolutions.

At fixed $u$ the smooth convolutions converge in
$L^1$ in probability in our coupling, by using
the same bits on both lists. The limiting process
has an absolutely continuous subset sum law almost
surely. Its convolution with $\psi_u$ tends in
$L^1$ to its density as $u\downarrow0$. This gives
\eqref{eq:finite}.

\subsect{Detecting the support}
In the same coupling the supports of the subset
sums converge in Hausdorff distance, bounded by
the $\ell^1$ distance of the lists. The support
of $g_X$ is contained in an $O(W'/b)$ neighbourhood
of $\suppsum(\mathbf t_X)$. Thus in both
\eqref{eq:finite2} and \eqref{eq:finite3} the length
outside the limiting compact tends to zero in
probability, by continuity of length under decreasing
compact neighbourhoods. On the compact the limiting
density is positive almost everywhere by
\eqref{eq:kpos}. Where it exceeds $2\epsilon'$,
the length on which $g_X\le\epsilon'$ is bounded
by the $L^1$ error divided by $\epsilon'$. Let
$\epsilon'\downarrow0$ after taking limits.
Bounded second moments of the supporting lengths
justify taking expectations. This proves both
claims along every sequence in \eqref{eq:jrange}.
Endpoints of the interval densities can be included
or excluded separately.
\end{proof}

%% file: multiplicity.tex
\section{Removing the multiplicity}\label{sec:multiplicity}

Write
\begin{equation}\label{eq:aX}
   a_X(n)=2^{k_n}U/L,\qquad
   R_X(n)=\frac{M_n}{|I|a_X(n)},\qquad
   \mu_{X,m}=\frac{\sqrt\ell}X
          \sum_{\substack{n\in XJ\\k_n=m}}a_X(n)\wwt(n)\delta_n .
\end{equation}
This measure on arguments includes $n$ with no
factorization in the interval. A small $R_X$
on the represented arguments could have negligible
probability on triples but still contribute to
\eqref{eq:count}. We will estimate its mass under
$\mu_{X,m}$ directly.

\subsect{Large total displacements}
Write $S_n$ for the primes dividing $P(n)$ with
$a<\log p\le b$, where $a=H_s$, $b=L/B_2$, and
put $H_n=\sum_{p\in S_n}\log p$. We have
\begin{align}
  \sup_m\mu_{X,m}(\R)&\ll1,\label{eq:uniform}\\
  \lim_{B_2\to\infty}\limsup_X\sup_m
         \mu_{X,m}\{H_n>L/300\}&=0.\label{eq:displ}
\end{align}
Both suprema are over all nonnegative integers.

Indeed take all $2^{k_n}$ divisors $r$ of the
radical of $P(n)_{>y}$. At least half are at most
$C X$ for a fixed sufficiently large $C$, by
pairing each divisor with its complement. For
\eqref{eq:displ} we can require also
\[
             H(r)=\sum_{p\in S_n,\ p\mid r}\log p>L/1200
\]
while retaining at least one quarter of all choices,
for $B_2\ge4800$. Under fair assignment $H(r)$ has
mean $H_n/2$ and variance at most $bH_n/4$, so
the probability of $H(r)\le H_n/4$ is at most
$4b/H_n\le1/4$. We thus majorize $a_X(n)$ by
$4U/L$ times the count with the required conditions.

For squarefree $r\le X^{0.99}$ with $P^-(r)>y$
we use
\begin{equation}\label{eq:rsmall}
  \sum_{\substack{n\in XJ\\r\mid P(n),\ k_n=m}}\theta^{k_n}
     \ll \frac{X\rho(r)}{r\sqrt\ell}\,
                      \theta^{\omega(r)}(L/H_s)^{\theta-1}.
\end{equation}
On each progression $n=n_0+rt$ count the primes
in $(y,X^{1/B_0}]$ not dividing $r$, with $B_0$
a sufficiently large absolute constant. The local
probabilities are $\rho(p)/p$. The omitted primes
of $r$ have sum of reciprocals $O(L/y)$ and we
have already accounted for them by $\theta^{\omega(r)}$.
After subtracting $\omega(r)$, at most $3B_0$
further prime factors are unobserved, and we can
drop their weights for an upper bound. Use
Lemma~\ref{lem:fixed} at this cutoff with one
constraint, normalizing the tilt on the range
as in \eqref{eq:tilt}. The sum of reciprocals
just estimated makes a negligible change to the
normalization and to \eqref{eq:freerange}. For
clarity, on this progression each prescribed
residue of $t$ has counting error $O(1)$. The
initial inversion costs $X^{o(1)}$, and $c_1$
in Lemma~\ref{lem:fixed} may be chosen so small
and $B_0$ so large that all terms, products and
residues together cost $O(X^{1/200})$. The range
of $t$ has length $\gg X^{1/100}$. This proves
\eqref{eq:rsmall} uniformly.

The Euler product on $y<p\le C X$ gives
\[
  \sum_{\substack{r\le C X,\ P^-(r)>y\\r\ \mathrm{squarefree}}}
      \frac{\theta^{\omega(r)}\rho(r)}r\left(1+\frac{H(r)}b\right)
                                \ll (L/H_s)^\theta
\]
by summing $(\log p)/p$ up to $e^b$ for the moment.
The normalizations combine to
\[
   \frac UL(L/H_s)^{2(1-\theta)}(L/H_s)^{\theta-1}
                                           (L/H_s)^\theta=1/\delta .
\]
This gives a bounded contribution to \eqref{eq:uniform}
and $O(1/B_2)$ to \eqref{eq:displ} from this range.

For $X^{0.99}<r\le C X$ use \eqref{eq:vol} in
the extended range of Lemma~\ref{lem:fixed}. Drop
squarefreeness of $r$ in the upper bound. Here
and in the rest of the proof repetitions above
$y$ in the product have negligible cost by
\eqref{eq:div}--\eqref{eq:square}, including the
weights since $2^{k_n}\le\tau_2(P(n))$. Fix
$B_0$ large with $B_2>B_0$. Use the cutoff $X^{1/B_0}$
on both columns, so the two truncated weights
majorize $\wwt(n)$ up to $B_0^{2(1-\theta)}$.
The union count up to this cutoff has $O(B_0)$
possible values. Impose each separately, with the
sieve on $r$ in the initial weight of mass $O(1/U)$.
The model separates the two columns above $y$
up to negligible errors. Condition on the column
$r$ for the point mass bound $O(1/\sqrt\ell)$
from the other one. In the tilted model
$\E H(r)^2\ll b^2$ by summing $(\log p)^i/p$
for $i=1,2$. Hence the bound for $H(r)>L/1200$
has the extra factor $O(B_2^{-2})$. Summing
over $O(L)$ dyadic intervals, multiplying by
$4U/L$ and normalizing, the cost in
\eqref{eq:displ} is at most
\[
      \ll B_0^{1+2(1-\theta)}
             (B_2^{-2}+e^{-c_2 B_0\log B_0})+o(1).
\]
Take $B_2\to\infty$ and then $B_0\to\infty$.
Without the condition on $H(r)$ use one fixed
$B_0$ and omit the extra saving. This proves both
assertions.

\subsect{Counting assignments outside the interval}
From here until the proof of \eqref{eq:count} take
$|m-\nu\Lambda|\le C_0\sqrt\ell$. We claim
\begin{equation}\label{eq:smallR}
 \lim_{\epsilon'\downarrow0}\limsup_X\sup_m
             \mu_{X,m}\{0<R_X\le\epsilon'\}=0 .
\end{equation}
Discard the tail in \eqref{eq:displ} and repetitions.
For a remaining $n$ in this event choose a
factorization counted by $M_n$. Keep $r_{>e^b}$
and vary the assignment of the $j=|S_n|$ primes
in $S_n$. All $2^j$ factorizations have $P^-(r)>y$
and $|\log(r/X)|\le L/100$ for large $X$ since
the displacement is at most $H_n$. Write $D'$ for
the primes of $S_n$ allocated to $r$, $t_{D'}$
for the sum of their logs. The quantity
\[
              x=(t_{D'}-w)/b,\qquad w=\log(X/d)
\]
is constant in the group. With $\mathbf t_X$ the
positions in $S_n$ divided in logs by $b$,
take $g_X$ in Lemma~\ref{lem:finite} with $W'=U$,
$I'=I$. This width is permitted since $\nu\log2>1$.
If $M'$ members of the group meet the interval,
\[
     0<g_X(x)=\frac{b M'}{|I| U 2^j}
              \le \frac bL 2^{m-j}\epsilon'\le2^{3B_2}\epsilon'.
\]
Here $M'\le M_n$ and $0\le m-j\le3B_2$.
Thus for this $n$ we can bound $a_X(n)$ by
\begin{equation}\label{eq:miss}
 \frac UL\,2^{3B_2}
    \sum_{\substack{dr=P(n),\ P^-(r)>y\\|\log(r/X)|\le L/100}}
               \ind_{0<g_X(x)\le 2^{3B_2}\epsilon'} .
\end{equation}
In particular the sum includes the assignments
missing the interval. This avoids dividing by a
small value of $g_X$.

Multiply \eqref{eq:miss} by $\wwt(n)$. On the
remaining integers we have
\[
        \wwt(n)\le B_2^{2(1-\theta)}\cQ(a,b;d)\cQ(a,b;r).
\] Retain the $O(B_2)$ possibilities
$m-3B_2\le j\le m$ in place of the exact count $m$.
Require appearances on the list to be simple.
Apply Lemma~\ref{lem:fixed} at each $j$ with one
constraint on the union of the two lists. A bound
$3L/a$ on the number of entries is automatic on
the actual integers and may be imposed on every
test in the expansion. Thus there are $X^{o(1)}$
cuts in $w$ per list, counting the endpoints of
all translated intervals. The sieve contributes
mass $O(1/U)$ on each of $O(L)$ dyadic intervals.
After normalization the comparison error is
\begin{equation}\label{eq:factorial}
       \ll B_2^{1+2(1-\theta)}2^{3B_2}
                           e^{-c_2 B_2\log B_2}+o(1).
\end{equation}
In the model, for each fixed $n/X$ and assignment,
the integral in $\log r$ has length at most
\[
                    b|\{x:0<g_X(x)\le 2^{3B_2}\epsilon'\}|.
\]
Under the two tilts, positions have the law of
Section~\ref{sec:positions} up to negligible errors
by \eqref{eq:pairlaw}. The probability of $j$ entries
is $O(1/\sqrt\ell)$, and each $j$ is as in
\eqref{eq:jrange} at fixed $B_2$. Thus the model
contribution has vanishing limsup as $\epsilon'$
decreases, by \eqref{eq:finite2}. Now take
$B_2\to\infty$ in \eqref{eq:factorial} and
\eqref{eq:displ}. This proves \eqref{eq:smallR}.

\subsect{Approximating the multiplicity}
Choose an even smooth compactly supported probability
density $\psi$. Write
\[
  F_\epsilon(\mathbf t)=(\mu_{\mathbf t}*\psi_\epsilon)(1),
       \qquad F_\epsilon^>(n)=F_\epsilon(\parts(P(n)_{>y})).
\]
We have
\begin{equation}\label{eq:smoothM}
     \lim_{\epsilon\downarrow0}\limsup_X\sup_m
         \int |R_X-F_\epsilon^>|\dd\mu_{X,m}=0 .
\end{equation}
To see this take $V'=\epsilon L$, with $\epsilon$
small enough for the following supports to be
in $|\log(r/X)|\le L/100$. Outside repetitions
the expression $a_X(n)(R_X(n)-F_\epsilon^>(n))$
is exactly
\[
   U\sum_{\substack{dr=P(n)\\P^-(r)>y}}
       \left\{\frac{\ind_{w\in UI}}{|I| U}
                           -\psi_{V'}(\log(r/X))\right\}.
\]
Indeed every subset of the $k_n$ primes gives
one such $r$. We may replace $\log(r/X)$ by $w$
in the last term since they differ by $O_P(1)$.
For fixed $\epsilon$ the error after normalization
is $O_P(1/V')$ by the derivative bound on the window
and the positive estimate per dyadic interval of
Section~\ref{sec:precision} with the count and sieve.
Repetitions remain negligible, using boundedness
of $F_\epsilon^>$ at fixed $\epsilon$.

Group these assignments by $r_{>e^b}$, and apply
\eqref{eq:charge} to the difference with the sum
of the two positive terms as majorant. Here use
the variable $t_{D'}-w$ for the invariant position.
The absolute value of the sum over groups is at
most the sum of their absolute values. In using
\eqref{eq:charge} remove only invariant factors from
each group sum. Both the majorant and the ratio
use all assignments, even those outside the original
interval. The majorant on individual assignments
is supported on the union of the two windows.
The replacements of $\wwt(n)$ and the count condition
in \eqref{eq:miss} are allowed because these factors
are invariant. To transfer the tests, approximate
the smooth window by steps at error $O(L^{-10}/V')$
before forming the ratios, with a polynomial number
of steps. As in Section~\ref{sec:unsigned} the
error is paid on the sums and integrals before
taking ratios. There are again only $X^{o(1)}$
cuts. The support of the bound for an individual
assignment consists of $O(U)$ dyadic intervals at
weight $O(1)$ and $O(V')$ at weight $O(U/V')$.
Use Lemma~\ref{lem:fixed} on these two bounds.
The normalized comparison error is as in
\eqref{eq:factorial}, even without $2^{3B_2}$.

In the model, integrate the positive weights first
in $w$ and sum over the equiprobable assignments.
The denominator in \eqref{eq:charge} cancels.
Changing variables to $x=(t_{D'}-w)/b$, we obtain
the upper bound, up to a constant depending on $B_2$,
\[
   \sqrt\ell\sum_{m-3B_2\le j\le m}
        \Prob(|S_n|=j)
        \E\left[\norm{\mu_X^\circ*f_{U/b}
                    -\mu_X^\circ*\psi_{\epsilon B_2}}_1
                         \ \middle|\ |S_n|=j\right],
       \qquad f=\ind_{-I}/|I|.
\]
Here the probabilities and expectations refer to the
tilted model, and $U$ is cancelled up to a constant
by the sieve. For fixed $B_2$ the contribution tends
to zero in the two limits by \eqref{eq:finite1}.
Then let $B_2$ grow. This proves \eqref{eq:smoothM}.

\subsect{The limit under the two measures}
Under the law of triples at $k_n=m$ the marginal
on $n$ is proportional to $R_X\dd\mu_{X,m}$, the
normalizing integral being bounded above and below
by positive constants by \eqref{eq:mass} and
\eqref{eq:locallaw}. Thus \eqref{eq:smallR} gives
uniform integrability of $1/R_X$ in this law, in
the limit $X\to\infty$. Also $R_X$ is tight under
this law. Indeed on $R_X>2\norm{\psi}_\infty/\epsilon$
we have $R_X\le2|R_X-F_\epsilon^>|$ and can use
\eqref{eq:smoothM}. On $R_X$ bounded the same
estimate and Markov's inequality give approximation
in probability by $F_\epsilon^>$ in the two limits.

For fixed $\epsilon$, $F_\epsilon$ is bounded
and Lipschitz on the lists in $\ell^1$, by using
the same bits. The sum of the positions at primes
up to $y$ tends to zero in probability on the
conditioned triples. In fact its expectation is
$O(\sqrt\ell\,\ell^{8(1-\theta)}U/L)+o(1)$
by bounding the tilt above $T$ at its maximum,
using the initial observations with first moment
$O_P(U)$ for the small log and dividing by the
weighted mass at $m$. Thus we can restore these
positions. By Proposition~\ref{prop:local}, for
fixed $\epsilon$ we have the joint comparison
with $F_\epsilon(\bD\sqcup\bR)$, and this last
quantity converges almost surely to $F_1$ by
Lemma~\ref{lem:central}. In particular on triples
at $m$ we have
\begin{equation}\label{eq:RM}
  (\parts(d),\parts(r),R_X)
              \ \Longrightarrow\  (\bD,\bR,F_1).
\end{equation}
For each bounded continuous test of these variables
we can include any test of modulus at most one
of $(s(P(n)),\lambda(d),\lambda(r))$ as a factor.
The expectation on the right is multiplied by
the mean of that test on
$(S_{m,\zeta},\epsilon_m\tau,\tau)$, independent
of $(\bD,\bR)$, up to $o(1)$. Indeed the approximation
errors in probability do not depend on the test
of the discrete variables.

We can now insert $1/R_X$ with limit $1/F_1$
by uniform integrability. This counts every represented
argument with the same weight $|I|2^m U/L$.
By \eqref{eq:invF}, the limiting law of the ranked
union becomes that of $\bT_\nu$ conditional on
$1\in\suppsum(\bT_\nu)$. The product sign
in the reference law is $\epsilon_m$. The joint
model for both signs still applies if after
choosing the argument uniformly in $\cE_m$ we
choose one of its $M_n$ factorizations uniformly.

For the mass, by \eqref{eq:mass} and \eqref{eq:locallaw}
the number of triples at $m$ is asymptotic to
\[
    X|I||J|\frac{e^{-\eul}}\delta\,c_\theta^2
               (L/H_s)^{\nu-2}\theta^{-m}p_m(\nu\Lambda).
\]
Multiply by $q_\nu/b_\theta(1)$ and divide by
$|I|2^m U/L$. Use
\[
 \nu^{-m}p_m(\nu\Lambda)=e^{-(\nu-1)\Lambda}p_m(\Lambda),
        \qquad
 \frac{c_\theta^2}{b_\theta(1)}
       =\frac{e^{\eul(2-\nu)}2^{\nu-1}}{\Gamma(\nu)} .
\]
This gives precisely \eqref{eq:count}. Together
with \eqref{eq:RM} and \eqref{eq:invF} it also gives
\eqref{eq:disttest}, uniformly in the stated levels.

%% file: windows.tex
\section{Changing the divisor condition}\label{sec:windows}

We finish the proof of Theorem~\ref{th:distinct}.
Call each interval in \eqref{eq:newwindow} a
window. The original interval $UI$ is allowed.
Fix $m$ in the central range of that theorem.

\subsect{Comparing two windows}
Take any two windows. We show that the set of
$n\in XJ$ at level $m$ with a divisor in the
first window, but no divisor in the second with
$P^-(P(n)/d)>y$, has size $o(X p_m(\Lambda))$.
It suffices to show that its $\mu_{X,m}$ mass
tends to zero, since
\begin{equation}\label{eq:levelmass}
      a_X(n)\wwt(n)p_m(\Lambda)
        =\delta^{-1} p_m(\nu\Lambda)\asymp_{C_0}1/\sqrt\ell
                                         \qquad(k_n=m).
\end{equation}

As in \eqref{eq:smallR} discard large displacements
and repetitions above $y$. We may further require
$\log(P(n)_{\le y})\le\sqrt{LU}$. Otherwise by
successive multiplication there is a divisor $t$
with $P^+(t)\le y$ and log in
$[\sqrt{LU}-H_s,\sqrt{LU}]$. Counting roots modulo
$t$ and using Rankin's bound at $1-1/H_s$ gives
\[
   \ll_P X \exp(-\sqrt{LU}/H_s+1)L^{O(1)}
\]
arguments, since the Euler product of $\rho$ up
to $y$ at that point costs $L^{O(1)}$. This is
negligible also for $\mu_{X,m}$ by \eqref{eq:div}.

In a factorization in the first window move to
$d$ all prime factors at most $y$ of its partner,
with multiplicity. This changes $w=\log(X/d)$
by at most $\sqrt{LU}$. Keep the part of the partner
above $e^b$ and vary the assignment of the primes
in $S_n$ as in \eqref{eq:miss}. All assignments
remain in $|\log(r/X)|\le L/100$. For the data
$z_X,g,W',I'$ of the second window write
\[
          x=(t_{D'}-w+z_X+g(n/X))/b .
\]
This point is invariant in the group. By the
modified first assignment its distance from
$\suppsum(\mathbf t_X)$ is at most $d_X=o(1)$
uniformly, since both shifts and widths and
$\sqrt{LU}$ are $o(L)$ at fixed $B_2$. The
absence in the second window implies $g_X(x)=0$
for the corresponding $g_X$ in Lemma~\ref{lem:finite},
since every assignment satisfies the sieve.

Use \eqref{eq:miss} with the test of
\eqref{eq:finite3} in place of its indicator,
counting again every assignment of the group.
There are still $X^{o(1)}$ cuts, from endpoints
of the translated intervals and of the $d_X$
neighbourhoods. The shift $g(n/X)$ has bounded
derivative in the scaled variables of \eqref{eq:vol}.
For each fixed $n/X$ the integral in $\log r$
is at most $b$ times the length in \eqref{eq:finite3}.
The comparison error is \eqref{eq:factorial}
and the model contribution tends to zero for
fixed $B_2$. Letting $B_2$ tend to infinity proves
the assertion. Interchange the windows. The resulting
symmetric difference bounds give the same conclusion
for any fixed finite intersection, with the sieve
imposed or omitted in each condition separately.

\subsect{An upper tail of counts}
By \eqref{eq:uniform} and \eqref{eq:levelmass},
for every integer $l\ge0$,
\[
            \#\{n\in XJ:k_n=m+l\}
                   \ll_{C_0} Xp_m(\Lambda)\nu^{-l}.
\]
Indeed the weight $a_X(n)\wwt(n)$ at $m+l$ is
$\nu^l$ times its value at $m$. For each fixed
$l$, $p_{m+l}(\Lambda)/p_m(\Lambda)\to\nu^{-l}$.
Sum first over bounded $l$ and use the geometric
majorant for the rest. The mass in \eqref{eq:count}
is multiplied by $\nu/(\nu-1)$ and
the excess count has the stated geometric limit
in total variation.

For fixed $l$ we may replace $S_{m+l,\zeta}$ by
$S_{m,\zeta}$ in the model with $o(1)$ error in
variation. Indeed, the number of retained draws
in \eqref{eq:mtrial} is binomial with parameter
\[
  \frac1{\Psi_X}\sum_{y<p\le Z_\zeta}\frac{\rho(p)}p
                   \longrightarrow\frac{\zeta-\eta}{1-\eta}\in(0,1).
\]
Given this number, the law of the retained primes
is unchanged. The distance in variation of the
binomial law at $m$ trials to its translate by one
is its maximum point mass by unimodality, hence
$O(1/\sqrt\ell)$. A sum of $l$ independent further
trials thus costs $O(l/\sqrt\ell)$. The sign at
level $m+l$ in the model is $(-1)^l\epsilon_m$.
Summing with the same tail bound gives the model
with independent $H$ and $S_{m,\zeta}$ used in
Theorem~\ref{th:distinct}, including if $H$ itself
is observed. This completes the proof.

%% file: resolution.tex
\section{Using the small primes in a partition}\label{sec:resolution}

To prove Theorem~\ref{th:distance} we first allow the
small primes to move to either factor. In the list
of Section~\ref{sec:positions} we had $j$ positions
and a bound $O(2^{-j})$ at the highest frequencies.
A first idea for exploiting $l$ additional small
primes is to seek the same bound with $j+l$ in
place of $j$. For small primes one cannot expect
the cosine integral in \eqref{eq:alltop} to estimate
a sum on the entire frequency range. Instead we
bound the average of an Euler product on that range.
In doing so we keep a factor $1/\sqrt\ell$ for
each prescribed value of $l$.

\subsect{A second list of positions}
Continue to write $b=L/B_2$, $a=H_s$, $R'=\log(b/a)$.
Take the high list $\mathbf t_X$ of
Section~\ref{sec:positions} with $j$ as in
\eqref{eq:jrange}, independently of a low list
$\mathbf v_X$. In the latter include $\log p/b$
once with probability $h_p=\rho(p)/p$ at each
$p\le y$, with independent draws. Let $l$ be the
length of this low list. Let $\mu_X^\dagger$ be the law
of a uniform subset sum of the combined list,
conditional on both lists. Thus even if $p^2$
divides a polynomial value in the application, we
will need to move at most one copy of $p$.
Put
\[
           V_l=H L2^{-m-l},\qquad H\to\infty,\qquad
                                1\le H\le\ell .
\]

\begin{lem}\label{lem:lowparts}
Let $f$ be the indicator of a fixed bounded interval
of positive length divided by its length. In the
coupling of Lemma~\ref{lem:finite}, with $m$ in the
range of Theorem~\ref{th:distinct}, we have
\[
     g_X^*=\mu_X^\dagger*f_{V_l/b}
                   \longrightarrow f_{\bT_{0,\nu}}
                          \quad\text{in }L^1\text{ in probability}.
\]
For every positive $d_X=o(1)$,
\begin{equation}\label{eq:star}
    \E|\{x:\dist(x,\suppsum(\mathbf t_X\sqcup\mathbf v_X))
                       \le d_X,\ g_X^*(x)=0\}|\longrightarrow0 .
\end{equation}
\end{lem}
\begin{proof}
The mean and variance of $l$ are both
$\eta\ell+O_P(1)$ by Mertens' theorem. We first keep
\begin{equation}\label{eq:lrange}
                   |l-\eta\ell|\le C'\sqrt\ell ,
\end{equation}
then let $C'$ grow. Since $D_\nu\log2>1$ by
\eqref{eq:admissible}, in this range
\[
        V_l+b2^{-j-l}=L^{1-D_\nu\log2+o(1)}=o(1).
\]
In particular $V_l^{-1}\le L^{O(1)}$. As in
Lemma~\ref{lem:finite} we can replace the high
positions by the continuous ones with a negligible
$L^1$ error on this range. The low positions have
total sum tending to zero in mean square by
$\sum_{p\le y}(\log p)^i/p\ll a^i$ for $i=1,2$.

Let $A(\xi)$ be the squared modulus of the
characteristic function for a uniform subset sum
given the continuous high positions. Put $t=\xi/b$.
For the low positions the corresponding quantity is
\[
       C(t)=\prod_{\substack{p\le y\\p\ {\rm selected}}}
                         \frac{1+\cos(t\log p)}{2}.
\]
Thus we use $A(\xi)C(t)$ in Plancherel when comparing
the two smoothings by $f_{V_l/b}$ and $\psi_u$, with
$\psi$ as in Lemma~\ref{lem:finite} and $0<u<1$
fixed. Up to $|\xi|=b/a$ we can use $C(t)\le1$.
Apart from an event of probability $O(e^{-cD_1})$,
the contribution in expectation to the squared
$L^2$ norm is $O(u^2+2^{D_1}u^{\kappa\log2-1})$
as there. Beyond this range $\E A(\xi)\ll2^{-j}$
by \eqref{eq:alltop}.

\subsect{Intermediate frequencies}
Fix $1<\alpha<1/\log2$. Outside another event
of probability $O(e^{-c'D_1})$ we have
\[
   \#\{p\text{ selected in the low list}:\log p\le v\}
                \le D_1+\alpha\log v\qquad (1\le v\le a).
\]
Indeed use the exponential moment on the grid
$v=e^h$ and the mean $\log v+O_P(1)$, increasing
$D_1$ by a constant for interpolation.
For $1/a\le |t|\le1$, on this event of good counts
at $l=l_0$ we have
\[
 C(t)\le 2^{D_1-l_0}|t|^{-\alpha\log2}
     \prod_{\substack{1/|t|<\log p\le a\\p\ {\rm selected}}}
                              (1+\cos(t\log p)).
\]
The product has bounded expectation after dropping
all restrictions on the low list. Indeed that
expectation is at most the exponential of
$\sum_{1/|t|<\log p\le a}h_p\cos(t\log p)$.
This sum is bounded by \eqref{eq:mertens} and
integration by parts, with the finitely many
exceptional primes costing $O_P(1)$. Integrating
in $t$ gives an upper bound $O(2^{D_1} b2^{-j-l_0})$
at each level, since $\alpha\log2<1$. Summing
over \eqref{eq:lrange} gives $o(1)$.

\subsect{The final frequencies}
Write $L(s,\chi)$ for the Dirichlet function of
the fixed quadratic character. For any fixed
$C_2>0$ we claim, uniformly in $l_0$, that
\begin{equation}\label{eq:prodcut}
 \E[\ind_{l=l_0}C(t)]
    \ll_{C_2,P} \frac{2^{-l_0}}{\sqrt\ell}
              |\zeta(s)L(s,\chi)|,\quad
          s=1+1/a+\ii t,\quad 1\le |t|\le L^{C_2}.
\end{equation}
Multiply the left hand side by $2^{l_0}$. This
gives the coefficient at $z^{l_0}$ of
\[
           \prod_{p\le y}
                 (1-h_p+z h_p(1+\cos(t\log p))).
\]
If its value at one vanishes the claim holds.
Otherwise normalize by that value. We obtain a
sum of independent Bernoulli variables of variance
$\gg\ell$, already on $L^{\eta/2}<\log p\le a$.
On this range the variance is the sum of
$h_p(1+\cos(t\log p))$ up to $O(\sum h_p^2)$.
The constant contribution is $(\eta/2)\ell+O_P(1)$
and the other is bounded by \eqref{eq:mertens},
using the full allowed fixed power of the lower
endpoint. Thus a single probability is $O(1/\sqrt\ell)$
by Fourier inversion, since a Bernoulli characteristic
function at angle $v$ is at most
$\exp(-2v_0\sin^2(v/2))$ in modulus for variance $v_0$.

The value at one is bounded by
$\exp(\sum_{p\le y}h_p\cos(t\log p))$. In this
exponent replace $h_p$ by $(1+\chi(p))p^{-1-1/a}$
and sum over all primes at cost $O_P(1)$, by the
bound for $\sum_{p\le y}\log p/p$ and
$\sum_{p>y}p^{-1-1/a}\ll1$. The higher powers in
both Euler products cost $O(1)$ too. This proves
\eqref{eq:prodcut}.

For $F=\zeta$ or $L(\cdot,\chi)$, $\sigma=1+1/a$
and $T_0\ge1$ we have
\[
           \int_{T_0}^{2T_0}|F(\sigma+\ii t)|^2\dd t
                                  \ll_P T_0.
\]
Truncate at $\lceil 2T_0\rceil$. Partial summation
gives remainder $O_P(1)$ by the bounded character
sums, or for $\zeta$ after including the integral
of the main term which itself is $O(1)$. For the
polynomial the diagonal costs $O(T_0)$ and the
other terms cost at most a constant times
$\sum_{m'<n'\le2T_0+1}1/(m'(n'-m'))\ll\log^2(2T_0)$.
By Cauchy the product in \eqref{eq:prodcut} has
bounded mean on these intervals.

For $|t|\ge1$ the squared transforms of both
windows in the comparison are
$O((1+|t|V_{l_0})^{-2})$ for large $X$ at fixed $u$.
Integrate \eqref{eq:prodcut} dyadically, multiply
by $b2^{-j}$ and sum over \eqref{eq:lrange}. This
costs at most a constant times
\[
  \sum_{|l_0-\eta\ell|\le C'\sqrt\ell}
               \frac{b2^{-j-l_0}}{V_{l_0}\sqrt\ell}
                           \ll_{B_2,C'} H^{-1}=o(1).
\]
For $|t|>L^{C_2}$ bound both characteristic functions
by one. This costs $O(bL^{-C_2}\max V_l^{-2})$
with the maximum over \eqref{eq:lrange}, negligible
for $C_2$ large.

By Plancherel and Cauchy with the supporting length,
we obtain the comparison of the two smoothings in
$L^1$ in probability, taking $X$ to infinity,
then $u$ to zero and $D_1,C'$ to infinity. For
fixed $u$ the low positions make a negligible change
in probability, so the limiting convolution is as
in Lemma~\ref{lem:finite}. The same proof as for
\eqref{eq:finite3} applies to \eqref{eq:star}.
For uniform integrability of supporting lengths,
$V_l/b\le H B_2 2^{-m}=o(1)$ even off
\eqref{eq:lrange}.
\end{proof}

%% file: nearest.tex
\section{The distance to a prescribed point}\label{sec:nearest}

We now work on $\cE_m$ with equal mass on the arguments
and prove \eqref{eq:distance}, \eqref{eq:gaussD} and
\eqref{eq:dwin}. The remaining assertions will follow
in Section~\ref{sec:marks}.

\subsect{The count in the low list}
We can now read the entire low list in
\eqref{eq:disttest}. The mean and variance of the
number of distinct primes of $S_y$ are both
$\eta\ell+O_P(1)$, by \eqref{eq:mertens}. For joint
convergence with the sign, take
$Y_1=\exp(H_s/\ell^2)$. Up to $Y_1$ the mean and
variance are $\eta\ell+O_P(\log\ell)$, and we have
the central limit theorem for bounded independent
summands. The further primes up to $y$ contribute
$O_P(\log\ell)$ in expectation, negligible on the
scale $\sqrt\ell$. Their mean sign tends to zero
by the proof of Corollary~\ref{cor:predict}. Thus
$(l_n-\eta\ell)/\sqrt{\eta\ell}$ is asymptotically
standard normal on $\cE_m$, independently of the
sign and the ranked list, by \eqref{eq:disttest}.

Also the factor
\begin{equation}\label{eq:repeatK}
               \tau_2(P(n)_{\le y})\,2^{-l_n}
\end{equation}
is tight. Its log in the model has bounded
expectation by the convergence of
$\sum_p\sum_{j\ge2}\rho(p^j)/p^j$, and we transfer
the probability of exceeding any bound by
\eqref{eq:disttest}. Repetitions above $y$ cost
$o(Xp_m(\Lambda))$ by \eqref{eq:square}. This also
gives the second equality in \eqref{eq:distance}
from the first.

\subsect{Finding a divisor}
Take $H\to\infty$ arbitrarily slowly with $H\le\ell$.
We claim that with probability tending to one
\[
                        D^\epsilon(n)\le V_{l_n}
                           = H L2^{-m-l_n}.
\]
Discard the exceptions in \eqref{eq:displ} and
repetitions above $y$ as in Section~\ref{sec:windows}.
Work first on \eqref{eq:lrange}. In a group counted
as in \eqref{eq:miss}, start with all low primes
in $d$. For the high positions up to $b=L/B_2$
use $D'$ as there. The point
\[
                     x=(t_{D'}-w_d+s_X(n))/b
\]
is invariant as $D'$ changes. By a representation
counted by $M_n$, it is within $o(1)$ of the compact
in \eqref{eq:star}. On the other hand, we may now
also move to $r$ one copy of each selected low
prime. Thus $D^\epsilon(n)>V_{l_n}$ implies
$g_X^*(x)=0$ with $f$ the indicator of the reflection
of $\epsilon(0,1]$ in the origin.

Use \eqref{eq:miss} with this test and with the
original $2^j$ assignments, all with $P^-(r)>y$.
This last restriction in the majorant gives exactly
the low list law of Section~\ref{sec:resolution}
by \eqref{eq:pairlaw}. The upper tilts leave this
law unchanged. There are still $X^{o(1)}$ cuts per
record on \eqref{eq:lrange}. We can include the
restriction on $l_n$ in a single test and retain
the free range \eqref{eq:freerange} for comparison
at the prescribed $j$. Thus we pay
\eqref{eq:factorial} once, without a factor for
the number of possible $l_n$. At fixed $n/X$ the
length in $\log r$ is bounded by $b$ times the
length in \eqref{eq:star}. Its expected contribution
after normalization tends to zero at fixed $B_2$.
Now take $B_2$ large and then release \eqref{eq:lrange}.
This proves the claim and hence the upper tightness
bound by considering an arbitrarily slow divergence.

\subsect{The volume of a narrow window}
We record the positive estimate for the reverse
inequality, keeping track of the error for later use.
Take an interval $|w_d-s_X(n)|\le V$ with
$V=o(L)$ and $V^{-1}\le L^{O(1)}$. Consider
the sum over all factorizations there with $n\in XJ$
and with the weight
\begin{equation}\label{eq:calweight}
               \cQ(a,b;d)\cQ(a,b;r),\qquad a=H_s,\quad b=L/B_2.
\end{equation}
Require $j$ distinct primes between $y$ and $e^b$
on the product, all simple there. Allow a test
$0\le G\le1$ of this list and its assignments.
Write $\pi_j(G)$ for its expectation for the list
$\mathbf t_X$ with $j$ entries and fair independent
assignments. Use one of the following low weights
$V_0'$, with scale $d_0'$,
\[
 \begin{array}{c|c}
          V_0' & d_0'\\ \hline
        \ind_{P^-(r)>y} &1\\[2pt]
        \ind_{l_n=l}/\tau_2(P(n)_{\le y}) & 1/\sqrt\ell .
 \end{array}
\]

\begin{lem}\label{lem:windowupper}
For $j$ in \eqref{eq:jrange}, the sum just described
with the additional factors $V_0'G$ is at most
\begin{equation}\label{eq:windowupper}
    \ll \frac{XV d_0'}{U\sqrt\ell}
            \big\{\pi_j(G)+\exp(-c_2'B_2\log B_2)+o(1)\big\}.
\end{equation}
The implied constant and $c_2'>0$ are independent
of $B_2$, $l$ and $G$. The $o(1)$ is at fixed $B_2$.
\end{lem}
\begin{proof}
On the second row, at a prime $p\le y$ with total
valuation $i$, the $i+1$ possible allocations in
\eqref{eq:pairlaw} have the same weight. Division
by $i+1$ followed by summation thus gives
$q_{p,i}/H_p$. On both rows the low mass before
the restriction $l_n=l$ is $\ll1/U$. The count
of low primes after normalization has maximum
point probability $O(1/\sqrt\ell)$ by Fourier
inversion as in \eqref{eq:prodcut}. These estimates
also hold as upper bounds before summing over the
finitely many fixed classes, by using all good
primes outside the exceptional set. Read the
valuations at the initial depth as in
Section~\ref{sec:unsigned}.

Keep the indicator of the real interval in the
initial weight in Lemma~\ref{lem:fixed}. At fixed
$n/X$ the length in $\log r$ per dyadic interval
is $O(\min(1,V))$. There are $O(1+V)$ intervals,
since $g$ and $\log(P(n)/X^2)$ are bounded.
They lie in the extended range of that lemma, and
the cuts have bounded slope in the scaled variables.
The initial weight thus supplies both the volume
factor and the low mass bound in \eqref{eq:suffix}.
The count $j$ uses just one free range above $y$.
In the model its probability is $O(1/\sqrt\ell)$,
and given this count the list and assignments have
the stated law up to negligible errors by
\eqref{eq:pairlaw} and the two tilts. Indeed the
probability of the count under these tilts is
$\asymp1/\sqrt\ell$ at fixed $B_2$ and the
unconditioned errors are smaller than every power
of $1/L$. The absolute remainder $O_N(X L^{-N})$
per interval is negligible even for $V<1$.
This proves \eqref{eq:windowupper}.
\end{proof}

\subsect{Excluding a still closer divisor}
In addition to \eqref{eq:lrange}, bound
\eqref{eq:repeatK} by a large fixed $K_1$.
At $l_n=l$, take $V=\epsilon' L2^{-m-l}$, with
$\epsilon'>0$ fixed. Bound the existence of
a factorization in the window by its number of
representations. We can insert
$K_1 2^l/\tau_2(P(n)_{\le y})\ge1$ in this bound.
On the prescribed level $m$ we may use the constant
weight $\mathcal W_{X,m}$ given by \eqref{eq:whole}. Outside
repetitions above $y$, this weight is at most
$B_2^{2-\nu}$ times \eqref{eq:calweight}.

Fix one large $B_2$, sum over $m-3B_2\le j\le m$
and apply the second row in Lemma~\ref{lem:windowupper}
with $G=1$. The sum including $\mathcal W_{X,m}$, before
the factor $K_1 2^l$, is $O_{B_2}(XV/(U\ell))$.
Multiply by $K_1 2^l$, divide by
$X p_m(\Lambda)\mathcal W_{X,m}$ and sum over the
$O_{C'}(\sqrt\ell)$ possible $l$. By
\eqref{eq:levelmass} the proportion is
$O_{B_2,C'}(K_1\epsilon')+o(1)$. Now take $\epsilon'$
to zero and release the two restrictions.
This completes the proof of \eqref{eq:distance},
also showing that an exact hit at the centre has
probability tending to zero.

\subsect{The normal law}
The first part of this section now gives
\eqref{eq:gaussD}, including the joint assertion
since the same $l_n$ occurs for every centre.
To test $w_d\in s_X(n)+W'I'$, take an inner and
an outer interval with the same centre at a fixed
interior point of $I'$. Their half-lengths are
positive constants times $W'$ and this new centre
adds a constant times $W'=o(L)$ to $z_X$.
Thus on $\cE_m$ the test differs with probability
$o(1)$ from
\[
                        \frac{l_n-\eta\ell}{\sqrt{\eta\ell}}>-t_X.
\]
Indeed the error in \eqref{eq:gaussD} tends to zero
in probability, and convergence to a continuous
distribution gives uniformly vanishing mass in
intervals of length tending to zero. Outside
$\cE_m$ enlarge $W'$ if necessary to at least $U$,
using an enclosing interval about zero. Theorem~\ref{th:distinct}
then gives mass $o(|\cE_m|)$ for the excess,
by the symmetric difference estimate of
Section~\ref{sec:windows}. This proves \eqref{eq:dwin},
including the rule for intersections.

For $k_n\ge m$ each fixed increase of the count changes
$t_X$ by $o(1)$. Sum by the same geometric bound as
in Section~\ref{sec:windows}. The excess $k_n-m$ is
tight under the corresponding conditional law. The
assertions on tightness and convergence in law follow
by restricting this excess first to any bounded range,
then letting the bound increase.

%% file: marks.tex
\section{Two large primes and a missed interval}\label{sec:marks}

We prove the necessity in Theorem~\ref{th:distance}
and the lower bound \eqref{eq:disttail}. It will
suffice to consider, for fixed $C_1>0$, the two
windows $|w_d-s_X(n)|\le V$ with
\begin{equation}\label{eq:widthpair}
 \begin{array}{c|c|c}
       & V & \text{condition on }r\\ \hline
   1 & C_1 L2^{-m}     &P^-(r)>y\\
   2 & C_1 L2^{-m-l_n} &\text{none}.
 \end{array}
\end{equation}
We will find a positive proportion of arguments
of each sign in $\cE_m$ with no hit. Both windows
have width $o(U)$ and the number of hits on
arguments outside $\cE_m$, counting each such
argument once, is $o(|\cE_m|)$ by enlargement to
width $U$ and Section~\ref{sec:windows}.

\subsect{Marking some of the positions}
Keep $b=L/B_2$, with $B_2$ large, and choose a
fixed integer $k\ge1$. We only give weight to
arguments with two distinct primes above $e^b$,
no repetitions above $y$ and
$\log(P(n)_{\le y})\le\sqrt{LU}$. For the
$j=m-2$ primes between $y$ and $e^b$, write
$\mathbf t$ for the list of $\log p/b$ and $s$
for its sum. Require $1/4<s<1/2$.
Mark $k$ distinct positions in this list successively,
each time choosing an entry with probability
proportional to its length among the remaining
entries. Let $V_i$ denote the proportion of remaining
mass left after the $i$th choice, relative to the
mass just before it. We require
\[
        7/10<V_i<4/5\quad(1\le i\le k),\qquad
                        R'=s\prod_{i=1}^k V_i ,
\]
where $R'$ denotes the residual mass in this section.
For one of the two largest primes $p_*$ require
\begin{equation}\label{eq:smallx}
          0<x=B_2(1-\log p_*/L)<R'/8.
\end{equation}
Use as weight $G_*(n)$ the probability over the
marks of meeting all these requirements, giving
weight zero if there are too few positions.

Each marked entry exceeds $R'/5$. On the other hand
a representation in either window has
$\log r=L+o(L)$. It must use exactly one of the
two largest primes in $r$. The deficit of the
other prime in the units of \eqref{eq:smallx}
is $s-x+o(1)$, since $\log P(n)=2L+O(1)$ and the
small primes have total log $o(b)$. Thus the sum
of positions from $\mathbf t$ assigned to $r$
is $x+o(1)$ or $s-x+o(1)$. Since
$R'\ge (7/10)^k/4$, in the first case none of the
marked positions can occur in $r$, and in the
second all must occur there. This is the restriction
we will count.

\subsect{Mass available before the restriction}
Retain \eqref{eq:lrange} for $l_n$ and the cutoff
$K_1$ on \eqref{eq:repeatK}, with $C',K_1$
sufficiently large independently of $B_2,k$.
Denote by $\cE_m'$ this restricted set. Write
$p_0=(4/5)^\nu-(7/10)^\nu$. For each sign
$\varsigma$ we have
\begin{equation}\label{eq:massmarks}
 \liminf_X\frac1{Xp_m(\Lambda)}
      \sum_{\substack{n\in\cE_m'\\\lambda(P(n))=\varsigma}}G_*(n)
               \gg B_2^{-\nu-1}\big((7/10)p_0\big)^k .
\end{equation}
All constants in this bound are independent of
$B_2,k$. To use \eqref{eq:disttest}, impose the two
cutoffs directly on the low list. In the model
the chance of the prescribed sign tends to $1/2$.
The probability that at least one cutoff fails
is at most $1/4$ for large enough $C',K_1$ by
Section~\ref{sec:nearest}. This leaves probability
at least $1/5$ for each sign with both cutoffs.
The omitted mass of low positions
in units of $b$ tends to zero, by the exceptional
set bound in Section~\ref{sec:windows}.

Thus we may lower bound by a fixed positive multiple
of the limiting weight for $\bT_\nu$, retaining the
event $1\in\suppsum(\bT_\nu)$ in the expectation.
Indeed there is almost surely no entry at $1/B_2$.
After cutting there and scaling the lower list by
$B_2$, the marked probabilities can be bounded from
below by using finite sums over tuples of indices
and the open conditions on the lengths and ratios.
For each such tuple the sampling probability is
continuous wherever all the denominators are positive.
Approximation from below by bounded continuous
tests and \eqref{eq:disttest} give the stated lower
bound procedure. We take $X$ to infinity at fixed
$B_2,k$ before comparing any small constants.

Use the first two breaks in the original construction
of $\bT_\nu$, before ranking. Write them as
\[
                1-x/B_2,\qquad 1-(s-x)/B_2,
                          \qquad 0<x<s,\quad 1/4<s<1/2.
\]
Their joint density in $\dd x\dd s$ is
\[
                 \frac{\nu^2}{2^\nu}B_2^{-\nu-1}
                           \frac{s^{\nu-1}}{1+x/B_2}.
\]
This follows by multiplying the two successive
densities for a piece of a given residual mass.
The rest, scaled by $B_2$, has law $s\PD(\nu)$.
These are exactly the positions from which to draw
the marks. By the size-proportional sampling
calculation preceding \eqref{eq:insert}, with
$\nu$ in place of $\theta$, the $V_i$ are independent
with density $\nu v^{\nu-1}$, and the final remainder
is $R'\mathbf D'$ for an independent list
$\mathbf D'$ of law $\PD(\nu)$.

Now integrate $x$ only over
$\suppsum(R'\mathbf D')\cap(0,R'/8)$. This ensures
\eqref{eq:smallx} and allows the first piece to be
completed to one. The mean length given $R'$ is a
positive constant times $R'$. Indeed for $\mathbf D'$
the subset sum law has a density by
Section~\ref{sec:halves}, and gives positive mass to
$(0,1/8)$ by taking sufficiently many initial bits
zero. Using $R'\ge(7/10)^k/4$ on the event of the
$k$ ratio tests gives \eqref{eq:massmarks}.

\subsect{Mass with a hit}
For either row of \eqref{eq:widthpair} write $\cF_m$
for the arguments at level $m$ admitting a hit.
We claim that
\begin{equation}\label{eq:hitmarks}
 \limsup_X\frac1{Xp_m(\Lambda)}
          \sum_{n\in\cF_m\cap\cE_m'}G_*(n)
    \ll_{C_1,K_1,C'} B_2^{2-\nu}
          \big(2^{1-k}p_0^k+\exp(-c_2'B_2\log B_2)\big).
\end{equation}
Bound the indicator of a hit by the number of
representations. In each keep only $j=m-2$, the
test of $s$, the $k$ ratio tests and the restriction
that all marks must go to the same side. Thus the
two large primes no longer need to be observed.
Take as $G$ in Lemma~\ref{lem:windowupper} the
probability of these conditions over the marks.

In the model of that lemma, given the combined
list of $j$ positions the assignment is by independent
fair bits. Thus all the marked positions go to the
same side with probability $2^{1-k}$. In the limit
the list is $\bT_{0,\nu}$ by Lemma~\ref{lem:finite}.
Conditional on its sum $1/4<s<1/2$ it has the law
$s\PD(\nu)$ for almost every such $s$, by the same
calculation as for \eqref{eq:insert}. Hence
$\pi_j(G)\le 2^{1-k}p_0^k+o(1)$. To justify convergence
of the marked tests, one can sample from consecutive
intervals of the normalized lengths using independent
uniform variables. Almost surely each draw avoids the
countably many endpoints. For fixed $k$ the selected
lengths therefore converge in the coupling, and the
sum and the limiting ratios have no atoms at the
cutoffs.

Multiply the count by $\mathcal W_{X,m}$ as before. On the first
row of \eqref{eq:widthpair} Lemma~\ref{lem:windowupper}
gives
\[
           \ll \frac{XV B_2^{2-\nu}}{U\sqrt\ell}
              \big(2^{1-k}p_0^k+
                    \exp(-c_2'B_2\log B_2)+o(1)\big).
\]
Divide by $X p_m(\Lambda)\mathcal W_{X,m}$ and use
\eqref{eq:levelmass}. This gives \eqref{eq:hitmarks}.
On the second row, at $l_n=l$, the same argument
and the insertion of $K_1 2^l/\tau_2(P(n)_{\le y})$
give the displayed bound with the extra factor
$K_1 2^l/\sqrt\ell$. The $2^l$ cancels the change
in $V$ and the remaining loss is bounded after
summation over \eqref{eq:lrange}. This proves
\eqref{eq:hitmarks} in full.

Take $k=\lceil12\log B_2\rceil$. For the term
containing $p_0^k$ the ratio of \eqref{eq:hitmarks}
to the lower bound in \eqref{eq:massmarks} is
$O_{C_1,K_1,C'}(B_2^3(7/5)^{-k})=o(1)$ as
$B_2\to\infty$, since $12\log(7/5)>3$.
The exponential error has the same property since
the lower bound is at worst a fixed inverse power
of $B_2$. Fix $B_2$ large enough and recall
$G_*\le1$. This gives the claimed positive proportion
of misses for each sign, including \eqref{eq:disttail}.

If $2^m W'/L\to0$, enlarge the interval to the first
row of \eqref{eq:widthpair} with arbitrarily small
fixed $C_1>0$. Use Lemma~\ref{lem:windowupper} with
$G=1$ and one fixed large $B_2$, summing over the
$O(B_2)$ possibilities for $j$. Outside negligible
repetitions this gives $O(C_1 Xp_m(\Lambda))$ for
the count, with implied constant independent of
$C_1$. Let $C_1$ tend to zero. Together with
Theorem~\ref{th:distinct} this proves all assertions
on the first row at level $m$.

For $k_n\ge m$ the excess outside the original set
is negligible at every fixed shift of $m$ and the
tail is controlled by Section~\ref{sec:windows}.
The level $m$ itself retains a limiting fraction
$(\nu-1)/\nu$ of the total mass. Thus its positive
proportion of misses still gives a strict loss.
If $2^m W'/L\to0$ the same holds with $m$ increased
by any fixed integer, so we may sum the vanishing
bounds by the geometric estimate. This completes
the proof of Theorem~\ref{th:distance}.

%% file: references.tex
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches, code
and internal reviews. The proofs are proposed arguments.
No part is claimed to have been verified and understood by
a human.

The accompanying file \texttt{Ends.lean} checks
19 statements with Lean~4.35.0 and Mathlib. They
include the finite block estimate behind
Lemma~\ref{lem:inv} (by induction on real tests),
identities for residues and weights, the generating
function used in \eqref{eq:prodcut} and the restriction
on marks in Section~\ref{sec:marks}. It also proves
the local comparison by averaging in Section~\ref{sec:incidences}
for real errors given the two uniform bounds on
cumulative sums and short shifts. The file
\texttt{ends\_checks.py} checks numerical inequalities
using rational bounds and tests finite examples.
The distribution estimates and asymptotic theorems
have no formal verification here.